\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype,xcolor,booktabs,array,needspace}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Min-plus products via sparse modular listing},pdfauthor={Yilin Liu},pdfkeywords={min-plus product, all-pairs shortest paths, deterministic algorithms, real computation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\step}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textbf{#1}\enspace}
\newcommand{\Oh}{\widetilde O}
\newcommand{\eps}{\varepsilon}

\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathbb F}
\newcommand{\bI}{2.8543}
\newcommand{\bR}{2.8549}
\newcommand{\sigI}{2.85429}
\newcommand{\sigR}{2.85485}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\allowdisplaybreaks[1]
\title{Min-plus products via sparse modular listing}
\author{Yilin Liu}
\date{13 December 2026}
\usepackage{longtable}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}\setlength{\emergencystretch}{2em}
\setlength{\parskip}{.12em}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\makeatletter
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries\@title\par}
\vspace{.8em}
{\large\@author\par}
\vspace{.4em}
{\small\@date\par}
\end{center}
\makeatother

\begin{abstract}
We compute the min-plus product of two square matrices and return a minimizing index for each entry. For polynomially bounded integers, the deterministic running time is $O(n^{\bI})$ on a word RAM. For arbitrary real entries, we obtain the same expected time with a Las Vegas algorithm and $O(n^{\bR})$ time deterministically. The real algorithms use copying, addition and comparison on input values. The key step is to count modular matches and list the spurious ones. Sharing rows of ordinary matrix products reduces the cost of recovering these sparse lists. For real inputs, a weighted integer representation preserves comparisons with a reference value at each entry. The same bounds hold for directed all-pairs shortest paths without negative cycles.
\end{abstract}

\section{Introduction}
Write $s_k(i,j)=A_{ik}+B_{kj}$ for $0\le i,j,k<n$. The min-plus product and its witnesses satisfy
\[
 (A\star B)_{ij}=\min_k s_k(i,j)=s_{k_{ij}}(i,j).
\]
We allow negative entries and ties. Recent truly subcubic shortest-path algorithms compare many such sums at once~\cite{AW,CIMY,EZ}. We reduce the search for an attaining index to listing the solutions of sparse congruences.

\begin{theorem}[Min-plus product]\label{main}
For two $n\times n$ matrices the following bounds include a witness $k_{ij}$ for every entry.
\begin{center}
\normalfont\begin{tabular}{@{}lll@{}}
\toprule
Input & Algorithm & Time\\ \midrule
Integers in $[-V,V]$, $V=n^{O(1)}$ & Deterministic & $O(n^{\bI})$\\
Finite real numbers & Las Vegas & $O(n^{\bI})$ expected\\
Finite real numbers & Deterministic & $O(n^{\bR})$\\
\bottomrule
\end{tabular}
\end{center}
The integer algorithm uses a word RAM with $\Theta(\log n)$-bit words. The real algorithms use the same word RAM with exact copying, addition and comparison on real registers, as specified in Appendix~\ref{model}.
\end{theorem}

\step{Sparse listing.}
Three moments per bucket suffice to recover a small set of indices. We place many row--bucket pairs on one product row. At each requested position we must then subtract the contributions of other pairs. Permuting the bits of row and bucket addresses lets us count these corrections by the number of exchanged bits. Appendix~\ref{construction} bounds the cost of computing and correcting all the products.

\step{Finding a minimum.}
For integers we read one bit at a time, retaining only the current minimum matrix. The next minimum is determined by the indices attaining the current one. Section~\ref{integer} finds that increment by counting modular matches and listing their errors. For reals we first choose reference indices as in~\cite{Liu}. Sections~\ref{pilots}--\ref{rr} either fit integer coordinates to comparisons with a reference or obtain widely separated real forms that let us pack several product entries together.

\step{Conventions.}
A rate $r$ means a time bound $O(n^{r+\eps})$ for every fixed $\eps>0$. For an axis it means length $n^r$ up to rounding and logarithmic factors. We use binary logarithms and write $\Oh$ to suppress logarithmic factors. Parameter decimals are rational. Strict margins absorb these factors and the implementation allowance. Round bit lengths by bounded amounts, pad with inactive positions and round variable rates on a sufficiently fine fixed mesh. This leaves finitely many implementations for each $\eps$. Bounded input sizes can use direct enumeration.

\section{Complete products and recovery}\label{products}
We use the upper bound for ordinary rectangular multiplication over $\mathbb Q$ in \cite{MM}. For $x\ge y\ge z>0$ the bound is
\begin{equation}\label{mm}
 \M(x,y,z)=x+y+\frac{((x+y)z-xy)_+^2}{4xyz},\qquad t_+=\max(t,0).
\end{equation}
We extend it symmetrically and use $x+y$ at $z=0$. The statement of \cite{MM} supplies the existence of division-free arithmetic programs over $\mathbb Q$ with this rate for the full product. For the sparse products we use spectral duality and its CAT(0) realization over $\mathbb Q$~\cite[Theorems 2.15 and 3.15]{Zhou}. Appendix~\ref{geo} states the required price properties and proves the geometric estimates.

\begin{lemma}[Implementation]\label{impl}
A complete product on axes $l,w,c$ with polynomially bounded integer entries costs rate $\M(l,w,c)$. Coefficients in a product of a fixed number of cyclic groups of total order $n^p$ add $p$ to the rate. Auxiliary coefficients of $\Oh(n^a)$ bits add at most $a$. With short entries one operand can instead consist of signed real sums. This last computation returns a known positive integral multiple of each entry, using only polynomial formal coefficient mass.
\end{lemma}
\begin{proof}
Keep the components of degrees $(0,0),(1,0),(0,1),(1,1)$ in the two operands of a division-free program. A multiplication introduces at most two new products of linear forms into the last component. The remaining operations there are linear combinations with rational constants. Thus a fixed large block has a bilinear decomposition within any prescribed rate allowance. For rounded rational dimensions we can find one by enumerating block sizes and rational decompositions in parallel and checking all coefficients. The factor two is absorbed by the block size.

Recurse on tensor powers of this fixed decomposition. At each node the linear maps use a constant number of operations per block entry. Summing over levels costs the larger of the rank and the three pair areas in the exponent, up to a logarithm. Clear the denominators of each of the three maps. Each level introduces a known common multiplier and increases the absolute row sums of the maps by at most a fixed factor. The depth is logarithmic. Integer outputs can be divided exactly by the total multiplier. For a real operand, only the opposite integral factor multiplies it at a leaf. Doubling and signed addition suffice.

For polynomials of length $N$, split into $b$ blocks and evaluate the block variable at $2b-1$ distinct small integers. Interpolate the product, add overlapping terms and reduce the exponents cyclically. The resulting bilinear recursion has exponent $\log_b(2b-1)$, arbitrarily close to one, with the same denominator and norm bounds. Tensor these maps with the matrix maps. For auxiliary integers use the same polynomial construction on word digits and propagate carries after exact division. All coefficient bit lengths before carrying are logarithmic for word digits. This proves all the cost assertions.
\end{proof}

Call a list of positive real forms $\mu_0<\cdots<\mu_{b-1}$ \emph{separated} if $\mu_{r+1}>n^{200}\mu_r$. We use only forms with polynomial coefficient mass.
\begin{lemma}[Reading a sum]\label{pack}
In a product with short integral data, group $b$ columns of the right operand into the single column $\sum_r\mu_r Y_r$. If the desired ungrouped coefficients have absolute value at most $n^{50}$, an individual grouped coefficient can be decoded in $\Oh(b)$ time. The same holds for grouping rows of the left operand.
\end{lemma}
\begin{proof}
Write $D>0$ for the known multiplier in Lemma~\ref{impl}. In $D\sum_r t_r\mu_r$ the terms below the last contribute less than $D\mu_{b-1}/4$ in absolute value. Compare twice the sum with odd multiples of $D\mu_{b-1}$ to find the integral digit by binary search. Subtract it and continue downwards. We charge every digit read, including zeros, and the construction of the grouped input. The polynomial bound concerns the digits before multiplying by $D$.
\end{proof}

\begin{lemma}[Buckets]\label{bucket}
For a universe of size $n$ and a cap $1\le K\le n$, one can deterministically prepare $\Oh(n^\eps)$ batches of $K$ buckets of width $\ceil{n/K}$. From the three sums $\sum c_k,\sum c_k u_k,\sum c_k u_k^2$ in each bucket, where $u_k=k+1$ is the positive identifier and the unknown polynomially bounded nonnegative integral weights have support of size at most $K$, that support and its weights can be recovered in $\Oh(n^\eps K)$ time. Preparation takes $\Oh(n^{1+\eps})$ time.
\end{lemma}
\begin{proof}
We give the polynomial construction behind lossless expanders \cite{GUV}. Choose a power of two $q=(\log n)^{C+o(1)}$ with $C$ large, and let $d$ be least with $q^d\ge n$. Encode names as distinct polynomials $f$ of degree below $d$ over $\F_q$. Fix an irreducible polynomial $E$ of degree $d$. One can enumerate the $q^d$ monic candidates and test irreducibility by repeated Frobenius powering and polynomial gcds. Indeed a reducible polynomial has a factor of degree at most $d/2$, detected by a gcd with $X^{q^i}-X$ for some $1\le i\le d/2$. For existence, the roots of $X^{q^d}-X$ in a splitting field form a field with $q^d$ elements by the Frobenius identity and the nonzero derivative. The union of proper subfields containing $\F_q$ has size at most $\sum_{i=1}^{\floor{d/2}}q^i<q^d$. An element outside it has degree $d$. The same construction over $\F_2$ supplies the base field.

Take $h=\floor{q/(10(1+\ceil{\log n})^2)}$ and $m$ least positive with $h^m\ge K$. At seed $\alpha\in\F_q$ the bucket is indexed by
\[
  (f_0(\alpha),\ldots,f_{m-1}(\alpha)),\qquad f_j=f^{h^j}\bmod E .
\]
For any $s\le K$ distinct names more than $qs/2$ seed--bucket pairs are occupied. Otherwise choose a nonzero polynomial in $X,Y_0,\ldots,Y_{m-1}$ vanishing on these pairs. Allow degree below $\ceil{3q/4}$ in $X$ and the $s$ monomials in the $Y$'s whose exponent vectors are the base-$h$ digits of $0,\ldots,s-1$. There are more coefficients than constraints. For each name substitution of $f_j(X)$ gives a polynomial of degree below $q$, since $mhd<q/5$ for large $n$. It vanishes at all $q$ seeds. Divide out the common power of $E$ from the coefficients in $X$ while preserving these polynomial identities. Modulo $E$ the result is a nonzero polynomial of degree below $s$ in one argument, vanishing at the $s$ distinct residues $f$. This is impossible.

There are $q^m\le qK^{1+\eps}$ buckets per seed if $C$ is sufficiently large. Split long buckets, keep seeds separate and pad batches. Splitting preserves the strict expansion above. Every nonempty remaining set has a singleton since otherwise each occupied position would use at least two of the $qs$ incidences. For moments $M_0,M_1,M_2$ recognize a singleton by $M_0>0$ and
\[
 M_0M_2-M_1^2=\sum_{k<\ell}c_kc_\ell(u_k-u_\ell)^2=0.
\]
Recover the positive identifier $u_k=M_1/M_0$ and its full weight $c_k=M_0$, then subtract that weight from every reverse address. A queue of changed buckets, with the singleton test repeated at removal, gives the claimed bound.
\end{proof}

\section{Listing a sparse congruence}\label{list}
Fix a power of two $q=\Theta(n^p)$. A query consists of residues $X_{ik},Y_{kj},Z_{ij}$ modulo $q$, optional Boolean masks on the two input arrays and a list of requested pairs $(i,j)$. Simultaneous queries use the same modulus. The output at a requested pair consists of every enabled $k$ with
\begin{equation}\label{mod}
                 X_{ik}+Y_{kj}=Z_{ij}\pmod q.
\end{equation}
We assume a cap $K=\Oh(n^{1-p})$ at each requested pair. Different instances, called charts, may have unrelated data. For $0\le a<1$ we allow $\Oh(n^a)$ charts and $\Oh(n^2)$ requests in total, with at most $\Oh(n)$ requests at any one row across the charts. When $a>0$ we are given $\floor{n^a}$ separated forms. At $a=0$ we use ordinary integers.

\begin{theorem}[Listing]\label{listing}
Take $p=.31801111$. A single chart can be solved deterministically with rate $\sigma=\sigI$. For $.00045\le a\le .095$, the collection of charts with the stated forms and total requests can be solved deterministically with rate $\tau=\sigR$.
\end{theorem}

\step{Shared rows and exact correction.}
For one bucket and one moment, put the monomial of each enabled name at its left residue and multiply by its right monomial. The coefficient at the target residue is the bucket sum. We share a product row among several row--bucket pairs. A pair translates both its exponents and its read position by one phase, preserving its own answer. Every other contribution satisfies a translated congruence. We subtract all of them before recovering the bucket from its three moments.

The construction has four levels. The first shares the original rows; the next two group correction requests by measured degree; the last uses a direct dictionary. Every inverse stores original names and all preimages of a merged key. Correction finishes before recovery at the preceding level. Appendix~\ref{construction} gives the addresses and the full cost analysis. Two ordinary moment estimates and one barycenter polynomial bound certify all fifteen local constructions. Appendix~\ref{multi} extends the argument to simultaneous charts. Appendix~\ref{arith} explains how to reproduce both rate bounds with the accompanying verifier.

\section{Filtering and integer products}\label{integer}
\begin{lemma}[Short tests]\label{filter}
Let $X_{ik},Y_{kj},Z_{ij}$ be signed integers of at most $H$ bits, $1\le H\le n$. For fixed $t\ge1$ one can replace $X+Y=Z$ by a test containing all solutions and at most $\Oh(n^{1-p})$ extra names at each output. It uses $t$ cyclic coordinates of total order $\Theta(n^p)$, constantly many offsets and only polylogarithmically many choices of data over the outputs. The total construction time is bounded by
\[
             O\bigl(H^2 n^{9/4+p/(1-2^{-t})+\eps}\bigr).
\]
\end{lemma}
\begin{proof}
Use successive rates $u_j=2^{-j}p/(1-2^{-t})$, and $g=2^{\ceil{u_j\log n}}$ at stage $j$. Suppose $F$ bounds the extra names before this stage, initially $n$. Within each existing class of outputs, try every prime $r$ with $g<r\le 2Q$, where $Q=\ceil{Hg\log^3(2n)}$. There are $\Omega(Q/\log Q)$ such primes. Indeed $\binom{2Q}{Q}\ge 2^{2Q}/(2Q+1)$ and each prime contributes a factor at most $2Q$, since at each prime power the difference of factorial valuations contributes at most one. Taking logarithms and deleting at most $g$ primes proves the assertion. Count solutions of the previous tests and the new congruence modulo $r$ by complete cyclic products. A nonzero residual has magnitude below $3\cdot 2^H$ and hence at most $H+2$ distinct prime divisors. Consequently the mean extra count is at most a known $E=O(1+F/g)$, obtained from the bit bound and the actual sieve count.

For each output accept primes with count at most the minimum plus $2E$. At least half qualify by averaging, and each qualifying count is within $3E$ of the true count. Greedily select a prime covering at least half the still uncovered outputs, assigning these outputs to it. Logarithmically many primes suffice. Next try all $b\bmod r$ for the selected prime and set
\[
 h(x)=\floor{g(bx\bmod r)/r},\qquad
 h(X)+h(Y)-h(Z)\in\{0,-1\}\pmod g .
\]
Every congruence passes. Otherwise the residue of $b(X+Y-Z)$ is uniform, and the two permitted offsets and rounding errors allow a fraction at most $6/g$ of multipliers. Compare the increase over the exact congruence count and cover greedily again. Thus the new bound is $O(1+F/g)$. At fixed depth the number of classes stays polylogarithmic. The offset choices are disjoint within each coordinate. Since $\sum_j u_j=p$, the final bound follows.

With $s_j=\sum_{\ell\le j}u_\ell$, there are $\Oh(Hn^{u_j})$ trials on groups of order at most $\Oh(Hn^{s_j})$. Group counting costs $9/4$ plus the group rate by Lemma~\ref{impl}. Reducing all entries by a linear scan of their bits costs $O(Hn^2)$ per trial, within the same bound. This proves the claimed rate because $s_j+u_j=p/(1-2^{-t})$ at every stage.
\end{proof}

\step{Packing the tests.}
Fix the offsets and write $z_j\in[0,g_j)$ for the target in coordinate $j$. A passing sum is either $z_j$ or $z_j+g_j$; try both lifts. Pack the inputs and chosen targets in mixed radices $2g_1,\ldots,2g_t$. Every digit sum is at most $2g_j-2$, so addition has no carries. The packed sum and target lie in $[0,q)$ for $q=\prod_j2g_j$. Thus equality is equivalent to one congruence modulo this power of two. Keep the original masks. Each passing index has a unique offset and lift in each coordinate, and the number of calls is constant.

\begin{proposition}[One prefix minimum]\label{prefix}
For integers in $[-V,V]$ with $V=n^{O(1)}$, each refinement uses polylogarithmically many single-chart listings and extra work of rate~$3-p$.
\end{proposition}
\begin{proof}
Use $nA_{ik}+k$ and $nB_{kj}$ and subtract the global minimum of each transformed matrix from its entries. All values are nonnegative and polynomially bounded. Pad to a common bit length. Let $X,Y$ be the prefixes read so far and $C=X\star Y$, initially zero. For the next bits $a_{ik},b_{kj}$ we have
\begin{equation}\label{transition}
 C'_{ij}=2C_{ij}+
 \min_{k:\, X_{ik}+Y_{kj}=C_{ij}}(a_{ik}+b_{kj}).
\end{equation}
Every larger prefix sum contributes at least $2C_{ij}+2$, and a current minimizer contributes at most this value. A larger prefix sum can tie at the next minimum. We retain only $C^\prime$ and test all indices afresh in the next round, so such ties are included.

Apply Lemma~\ref{filter} with $t=2$ to $X+Y=C$. For each of the four bit pairs, gate the two inputs by those bits and count all passes by complete cyclic products. Each passing index has one offset vector. To obtain exact counts we need only subtract the false passes, of which there are $\Oh(n^{1-p})$ per entry.

\step{A local witness for a false pass.}
Write $x=X_{ik},y=Y_{kj},z=C_{ij}$ on $m=O(\log n)$ bits, least significant bit first. Set $c_m=0$ and $c_i=x_i\oplus y_i\oplus z_i$ for $0\le i<m$. Then
\begin{equation}\label{carry}
 x+y=z
 \quad\Longleftrightarrow\quad
 c_0=0\ \text{ and }\ x_i+y_i+c_i=z_i+2c_{i+1}
 \quad(0\le i<m).
\end{equation}
Parity forces these carries. Conversely, multiplying the bit equations by $2^i$ and summing proves the equality. Each violation fixes one of constantly many patterns at one or two neighboring positions. A pattern gives separate masks on the two inputs and the requested outputs. Intersect each pattern with each packed filter choice. Every resulting list contains only false passes, so it meets the cap in Theorem~\ref{listing}. Their union contains every error. Sort by $(i,j,k)$ to remove duplicates and decrement the appropriate bit-pair count once per triple. The least sum with positive count now gives \eqref{transition}.

The two filter rates are $2p/3,p/3$. Here $H=O(\log n)$. Building the filter costs rate $9/4+4p/3<3-p$, and the complete counts cost $9/4+p$. Processing the error lists costs $\Oh(n^{3-p})$. The next step starts from $C'$ alone.
\end{proof}

\begin{proof}[Integer part of Theorem~\ref{main}]
There are $O(\log n)$ steps. Restore both shifts at the end. Euclidean division by $n$ gives the original minimum as quotient and its least attaining index as remainder, even for negative minima. The word RAM stores each prefix and each short code in $O(1)$ words. Since $3-p<\sigma<\bI$, Proposition~\ref{prefix} and Theorem~\ref{listing} suffice.
\end{proof}

\section{Reference indices for real matrices}\label{pilots}
For the real-input reductions put
\begin{equation}\label{pars}
 0<x\le .10,\qquad p=.31801111,\qquad y\le .85453,\qquad q_0=.15,\qquad M=\ceil{n^x}.
\end{equation}
The cutoff $x$ and the group rate $y$ depend on the attempt. Retain the longest list of separated forms seen in any survey. A successful survey ends the current attempt. An owner is the chosen reference index $h=h(i,j)$ of a cell. Its predecessors are the $k$ with $s_k(i,j)<s_h(i,j)$.

\subsection{A common halving argument}
Use the order of $(s_k,k)$ in each cell. Write $\|u\|_{[b]}=(n^{-2}\sum_{i,j}|u_{ij}|^b)^{1/b}$.
Pad to a power of two $N<2n$ with empty slots. At each step partition the slots into groups of $2H$, where $H$ is a power of two. Sign the genuine indices of each group, retain its smaller sign class, and pad to $H$ slots. Repeat until $H$ slots remain. If $E$ bounds the absolute difference of a retained prefix count from half its previous count, simultaneously for every prefix in one group, then
\begin{equation}\label{tel}
 \left|2^t F_t-F_0\right|\le \sum_{\ell=1}^t 2^\ell\sum_{\text{groups at }\ell} E_{\ell,g}=:U,\qquad 2^t=N/H .
\end{equation}
Here $F_\ell$ counts surviving indices of \emph{any} original prefix at that cell. The restriction of a prefix to a group is a prefix. Hence the identity follows by telescoping. If all group errors have norm at most $W$, then $\|U\|_{[b]}=\Oh(nW/H)$. Store only the final common list of surviving names. The quantity $U$ is used in the analysis; the covering algorithm reads the final list and need not compute $U$ entry by entry.

For a desired reference rate $r$ with $H\ge n^r$, sort the final genuine indices at each cell. Hit the first $\ceil{Hn^{-r}}$ whenever that many remain. Greedily taking the index hitting most unhit sets covers a fraction at least $n^{-r}$ each time. With incidence lists and a heap this takes $\Oh(n^2H)$ time. Add one arbitrary original index and take the best selected index at each cell. The predecessor count $R_{ij}$ then satisfies
\begin{equation}\label{rank}
 R_{ij}\le 4n^{1-r}+U_{ij}.
\end{equation}
Indeed the strict predecessors form an original prefix with fewer than $\ceil{Hn^{-r}}$ surviving members. This argument allows an empty final genuine list.

\begin{proposition}[Many scales and exceptional cells]\label{rich}
With $n^{.095}$ separated forms all minima can be found deterministically at rate at most $\tau$. With $n^{.100}$ forms the rate is at most $2.853000$. Suppose the final list from \eqref{tel} is available with $y=.85453$, $\|U\|_{[2]}\lesssim n^{1+a-y/2}$ and $n^a$ separated forms. If $.036\le a\le .095$, any $\Oh(n^{2+2p+2a-y})$ specified cells can be solved at rate at most $\tau$.
\end{proposition}
\begin{proof}
We use the five configurations in Appendix~\ref{marks}: two for the full input and three for exceptional cells. Write $r$ for the reference rate and $u$ for the reduction in the number of pieces.

In a full row the centered signs give a reference set of rate $r$ with total predecessor count $\Oh(n^{3-r})$. For an interval ending at $a_1$ put $\beta=y-2p-2a_1-.0007$. The specified set has size at most $n^{2-\beta}$. Apply the greedy covering of \eqref{rank} there with rate $r-u$. By Cauchy--Schwarz its predecessor total has rate at most
\[
 \max(3-\beta-r+u,\ 3+a_1-y/2-\beta/2)<3-r-u
\]
in all three exceptional configurations. Here $\beta>2u$. Give each owner shards of at most $n^{2-r}$ edges and split stars at $n^{1-r}$. This gives $\Oh(n^{r-u})$ shards and $O(n)$ clones on each side per shard. Interleaving the clones preserves every strict prefix. Hashing the first differing bit's prefix adds at most $\Oh(n^{3-\beta-r})$ incidences. Splitting columns again at mass $2\ceil{n^{1-r}}^2$ gives at most $\Oh(n^{1+r-u})$ ordinals, including the old columns. Thus the number of pieces and the total membership mass have respective rates $r-u$ and $2-u$. These are precisely the two savings used in the appendix. Check all returned indices on the original real input. A minimum is either the owner or a predecessor, proving correctness.

Appendix~\ref{marks} derives the costs for the five configurations, including setup and decoding.
\end{proof}

\section{Locating an improvement}\label{locate}
A survey of positive forms is sorted greedily into bands. Start a band at the least unused value $g$, and include all remaining values at most $n^{200}g$. The band starts form a longest separated sequence, by induction on its first element. At $M$ starts pass to the next attempt, or use Proposition~\ref{rich} at the final cutoff. Surveys used for different purposes may be separate.

\begin{lemma}[Simultaneous prefix control]\label{strong}
For $p\le y\le .85453$, at rate $2+y$ one can either obtain $M$ separated forms or choose $\Oh(n^p)$ references such that at most $\Oh(n^{2+2p+2x-y})$ cells have more than $8n^{1-p}$ predecessors.
\end{lemma}
\begin{proof}
Apply \eqref{tel} with $H\asymp n^y$. At a layer, jointly sort $A_{ig}-A_{ih}$ and $B_{hj}-B_{gj}$ for each pair of genuine indices in a common group. Let $\delta$ be the smallest positive adjacent gap over these lists. If all lists are constant, the names in each group are ordered by index at all cells and alternating signs suffice. Otherwise the values
$S_g=n^4s_g+g\delta$
realize the tagged order in each group. Rebuild the two joined lists as $n^4(A_{ig}-A_{ih})+(g-h)\delta$ and $n^4(B_{hj}-B_{gj})$. Survey their positive adjacent gaps. For each band start $b$ use all scales $2^j b$ for $0\le j\le\ceil{260\log n}+4$, sorting and deduplicating. There are $m=\Oh(n^x)$ scales. Every positive tagged distance $u$ lies between $b$ and $2n^{201}b$ for some start, by taking the largest intervening gap. Thus the sorted scales cover the interval from $u$ to $n^{40}u$ with successive ratios at most two. The first scale is at most~$u$.

\step{An energy bound for every prefix.}
At one cell and group define
\[
 E_\lambda=\sum_{g,h}\epsilon_g\epsilon_h(1-|S_g-S_h|/\lambda)_+,\qquad
 E=\Big(\sum_g\epsilon_g\Big)^2+\sum_\lambda E_\lambda .
\]
The summands are nonnegative because $E_\lambda=\lambda\|\sum_g\epsilon_g b_\lambda(\,\cdot-S_g)\|_2^2$, where $b_\lambda=\mathbf 1_{[0,\lambda]}/\lambda$. Put $J=\mathbf 1_{(0,\infty)}$ and $R_\lambda=b_\lambda*J$. For successive scales $\lambda<\mu\le2\lambda$,
\[
 R_\lambda-R_\mu=b_\lambda*(J-R_\mu)-b_\mu*(J-R_\lambda).
\]
Since $\|J-R_\mu\|_2\le\sqrt\mu$, the signed sum of this difference at any cutoff is bounded by $\sqrt{2E_\lambda}+\sqrt{2E_\mu}$. Sum just these consecutive differences. For a positive distance $u$ from a name to a tagged cutoff, the first ramp equals one and omitted decrements together with the terminal remainder are at most $n^{-40}$ by the scale coverage. Nonpositive distances contribute zero. Cauchy--Schwarz bounds the signed sum of any strict prefix by $2\sqrt{2mE}+n^{-39}$. The full prefix is covered by the first term in $E$. Integrals and scale division occur only in this proof.

\step{Computing the sum over cells.}
For each off-diagonal pair, split the sorted joined list recursively at a largest adjacent gap $w$ until equal runs remain. An opposite-side pair separated here has distance in $[w,2nw]$. Its kernel is zero below $w$ and within $n^{-40}$ of one above $2n^{41}w$. There are only $O(\log n)$ intervening scales, since their generating starts must lie within a fixed polynomial ratio of $w$ and are separated. At each split enumerate occurrences in the smaller child. For one occurrence the eligible opposite-side occurrences in the other child within distance $\lambda$ form an interval. By counts and prefix sums compute $V=\sum(\lambda-|a_i-b_j|)$ on this interval. Find $\floor{n^{40}V/\lambda}$ by comparisons with integer multiples of $\lambda$ up to $n^{42}$. Use the implicit denominator $n^{40}$.

Range maxima, binary search and the logarithmic number of smaller-child visits per occurrence give $\Oh(n)$ work per pair. The total error in one pair coefficient is below $n^{-20}$. The diagonal is known. Choose signs successively so that the cross term against earlier signs in this approximate matrix is nonpositive. Thus $\sum_{i,j}E\le 2H n^2(1+m)+O(H^2 n^{-20})$. The norm $\|\cdot\|_{[2]}$ of the maximum halving error in the group is $\Oh(n^x\sqrt H)$. Equations \eqref{tel} and \eqref{rank} give $\|U\|_{[2]}=\Oh(n^{1+x-y/2})$ and the asserted exception count. There are $O(nH)$ pairs over the layers, which proves the time bound.
\end{proof}

\section{A weighted integer representation}\label{fit}
The purpose of this section is local. We need to represent a comparison only at outputs where its two endpoints are active. An earlier direct scan handles smaller improvements. This permits a reduction in the number of free variables in a weighted least-squares problem.

\step{Comparison lists.}
Use $2n$ vertices with $X_{i,k}=A_{ik}$ and $X_{n+j,k}=-B_{kj}$, using one-based vertex numbering locally. Let $Z_{u,h}$ be a copy of $X_{u,h}$ and $Y_{u,k,h}=X_{u,k}-Z_{u,h}$. Then $s_h-s_k=Y_{n+j,k,h}-Y_{i,k,h}$. For each $k,h$ sort the $Y$'s. Survey the positive adjacent gaps over all lists. If there is no positive gap, every name ties its owner, so the owners suffice.

\subsection{Activation and the equations}
Write $g_t,G_t$ for the least and greatest gaps in band $t$ of Section~\ref{locate}.
Put $L_0=\ceil{n^{p-q_0}}$ and $P=\ceil{n^{1-q_0}}$. For each $h,u,t,k$ find the interval
\[
 I_{h,u,t,k}=\{w: |Y_{u,k,h}-Y_{w,k,h}|\le n^{-205}G_t\}.
\]
Call a name $k$ large at $(h,u,t)$ if this interval has at least $L_0$ vertices. Greedily hit each list of more than $P$ large names, using one common nonempty set $Q$ of $\Oh(n^{q_0})$ indices. Binary searches and the greedy cover cost rate $2+p+x$.

For each $h$ at epoch $t$ insert the consecutive edges of length at most $G_t$ in the lists at $k\in Q$, retaining all earlier edges. Activate a vertex when its component first has at least $L_0$ vertices. By the last epoch all vertices are active. At each cell use the later activation epoch of its two vertices and set $G=G_t$.
\begin{lemma}[Activation]\label{active}
All improvements at most $n^{-205}G$ can be covered by direct tests in rate at most $\max(3-q_0,2+2p-q_0)$. For each owner the active vertices admit rooted trees with at most $2n/L_0$ roots in total, whose paths to the roots use sampled edges assigned no later than the activation of the vertex.
\end{lemma}
\begin{proof}
At the first epoch no positive gap is this small. At a later activating endpoint $u$, there are at most $P$ large names. Otherwise a sampled name would have an interval through $u$ with at least $L_0$ vertices and every intervening gap below $g_t$, making $u$ active earlier. At each assigned cell check these large names. Enumerate the short intervals just once per $h,u,k$ at the activation of $u$ and check the corresponding cells with that owner and chosen endpoint.

The large-name scans cost $O(n^2P)$. The short-interval scans cost $\Oh(n^p n^2 L_0)$, since each endpoint is activated once for each owner and each of its $n$ candidate names contributes fewer than $L_0$ records in this case.

Keep provisional trees on small components. When a merger first makes a component large, root its tree and assign its edges to the current epoch. Attach small trees meeting a large component by their merging edge, assigning all new edges at that epoch. A large--large merger changes connectivity only. Each new root consumes at least $L_0$ previously inactive vertices. The stated path property follows at the instant of attachment.
\end{proof}

\step{Rows and weights.}
Treat $X$ and $Z$ as separate coordinates in a vector $\xi$. Each row $f$ has $d_f=f\xi\ge0$ and weight $w_f\ge d_f$, $w_f>0$. Orient differences in increasing order.
\begin{itemize}
\item Include each assigned tree edge as a difference of two $Y$'s with weight $G_t$ at assignment.
\item For every $k,h,t$, restrict the sorted list to vertices active by $t$. Include consecutive differences in this subsequence with weight $\max(G_t,d_f)$.
\item The global coordinates are all $Z$ and the sampled $X$'s. Keep the sampled $X$'s and root $Z$'s free. All other $X$'s are local, separately for each $k$. Include signed unit rows on the local and free coordinates with weight their magnitude, using the smallest positive gap for a zero coordinate.
\end{itemize}
The number of rows has rate $\nu=2+p+x$. The global and free dimensions have rates $\mu_0=1+p$ and $\mu=1+q_0$. Each row has absolute coefficient sum at most four. Let $J=(J_\ell,J_0)$ denote the local and global columns of this matrix.

\subsection{Fitting at a fixed set of prefixes}
Survey all positive weights and the original positive gaps. Later additions to the survey will be positive measurements only. The rows and weights stay fixed. Write $b<M$ for the current number of separated starts whenever the algorithm has not already finished. On the increasing survey values define an auxiliary scale by
\begin{equation}\label{clip}
 S(d_1)=n^{700},\qquad
 \frac{S(d_{i+1})}{S(d_i)}=\min\{d_{i+1}/d_i,n^{2200}\},
 \qquad c(d)=S(d)/d .
\end{equation}
Thus $S$ increases, $c$ does not increase and $S\le n^{3200b}$. For the last inequality each band contributes a factor at most $n^{200}$ internally and at most $n^{2200}$ at a transition. Call a strictly clipped transition a cut.

\begin{lemma}[Fitting alternative]\label{alternative}
In rate below $2.853900$, including all restarts, we either obtain $M$ separated forms or find integral coordinates $\xi'$ of $O(b\log n)$ bits such that
\begin{equation}\label{fitbound}
             |f\xi'-c(w_f)d_f|\le n^{-500} S(w_f)
                  \qquad\text{for every row }f .
\end{equation}
\end{lemma}
\begin{proof}
We first give the construction and error argument. The resource estimates follow in the last part of the proof.

\step{Numerical targets.}
Use a dyadic mesh $2^{-1600\ceil{\log n}}$. Compare bounded integer multiples to approximate each unclipped ratio from below on this mesh. Test clipping first. Multiply successive scales with downward grid rounding to obtain $\widehat S$. Fewer than $n^4$ steps give relative error at most $n^{-1590}$. Approximate $d_f/w_f$ from below on the same mesh and multiply by $\widehat S(w_f)$ to get a target $y_f$ with error below $n^{-1580}S(w_f)$. These operations use real comparisons only for ratios in bounded ranges.

Group the \emph{fixed} weights in increasing order, starting at $a$ and including weights below $2a$. There are $\Oh(M)$ groups. At each group end $v$ use the prefix of all rows through it, with denominator $\tau$ the least power of two at least $\widehat S(v)$. Keep separate prefixes even at equal denominators. For the group of a row $f$ the denominator $D_f$ satisfies
\[
              S(w_f)/2\le D_f\le4S(w_f).
\]

\step{Eliminating variables.}
Let $E$ select free globals. The permanent trees express the global vector as $z=Tz'+R_0y$ in terms of free globals $z'$ and tree targets. Indeed each edge determines the next $Z$ from the preceding $Z$, the two sampled $X$'s and the target. In particular
\[
 ET=I,\qquad ER_0=0,\qquad TE+R_0J_0=I.
\]
The last equality reconstructs any global vector from its own tree differences. Each row substitution uses tree rows of no greater weight. For a tree row this follows from the path to its assigned edge, and for a subsequence row it follows from activation.

In each prefix the local columns form graph incidence rows on the vertices at each unsampled $k$, with a fixed zero vertex for units. Take the cycle basis constructed in Appendix~\ref{fitimpl}, and include every row with no local part as a separate equation. Write $P_\tau$ for the signed cycle and direct-row matrix, extended by zeros beyond its prefix. Here $\tau$ indexes prefix occurrences, so two equal numerical denominators retain both sets of rows. Set
\[
 U=\operatorname{stack}_\tau P_\tau J_0T/\tau,\qquad
 V=\operatorname{stack}_\tau P_\tau(I-J_0R_0)/\tau,\qquad u=Vy .
\]
Then $P_\tau J_\ell=0$, $VJ=(0,UE)$ and a row of $\tau V$ uses only the corresponding prefix. Before scaling, each row of either stack has norm at most $n^3$ in absolute sum, by the lengths of simple cycles and tree paths. The stacks have fewer than $n^4$ rows. The final prefix includes free units, so $U$ has full column rank.

\step{A small residual.}
Let $z_*=(U^{\mathsf T}U)^{-1}U^{\mathsf T}u$, $r=u-Uz_*$. Compute a dyadic $\widetilde z$ with coordinate error below $n^{-9000M}$, using Appendix~\ref{fitimpl}. Put $\widetilde r=u-U\widetilde z$. Errors in the residual and in $V^{\mathsf T}\widetilde r$ are below $n^{-8000M}$. If $\|\widetilde r\|_2\le2n^{-600}$, reconstruct the globals on the trees. For each local graph use a minimum spanning tree in weights $D_f$, connected to zero by units. In case of equal weights order by the original prefix, so the tree path for each omitted edge lies in its own prefix. Satisfy its tree equations exactly after the global substitution.

The error on an omitted edge is the signed discrepancy of a simple cycle in that prefix. The construction in Appendix~\ref{fitimpl} expresses each such cycle with coefficient sum at most $n^{90}$ in the recorded cycles. Thus the error is at most $2n^{-510}D_f$. Direct equations have the stronger bound $2n^{-600}D_f$. Units and tree paths bound every coordinate by $n^{3200b+O(1)}$. Rounding each coordinate to the nearest integer adds at most two per equation, giving \eqref{fitbound}.

\step{A large residual.}
Otherwise $\|r\|_2>n^{-600}$. Put $h=V^{\mathsf T}r$. Orthogonality and the restriction to prefixes imply
\[
 h^{\mathsf T}J=0,\qquad h^{\mathsf T}y=\|r\|_2^2>n^{-1200},
       \qquad |h_f|\le n^{16}/D_f .
\]
Indeed $\|r\|_2\le\|u\|_2\le n^6$, since each target in a prefix is at most twice its denominator. Replacing $y_f$ by $c(w_f)d_f$ changes the inner product by less than $n^{-1500}$. As $\sum h_fd_f=0$, summation by parts gives
\[
 \sum_f h_fc(w_f)d_f
   =\sum_{\text{cuts }a<a'}(c(a)-c(a'))H_a,\qquad
 H_a=\sum_{w_f\le a}h_fd_f .
\]
Some cut has $|H_a|\ge n^{-1210}/c(a)$. Only a cut ratio exceeding $n^{2200}$ changes $c$, so there are $O(M)$ cuts. We need not evaluate these real inner products.

For each cut form the integer row
\[
 W_a=\sum_{w_f\le a}
 \floor{Z_a(V^{\mathsf T}\widetilde r)_f}\,f,\qquad
 Z_a=n^{1500}\widehat S(a).
\]
Each multiplier differs from $Z_ah_f$ by at most two. Collect the coefficients on the discrete machine before using any real input. Indeed by $h^{\mathsf T}J=0$ the unrounded row is the negative of the tail row. Its absolute coefficient sum is at most $O(n^{1520})S(a)/S(a')<1$. Hence the collected row has norm at most $n^5$ for every cut. At the useful cut,
\[
 |W_a\xi-Z_aH_a|\le 2n^3a,\qquad Z_a|H_a|\ge \tfrac12 n^{290}a .
\]
Also $|W_a\xi|\le n^{1521}a$ at every cut, since $d_f\le w_f$ and $c(w_f)\ge c(a)$ on the prefix. Thus direct comparisons find a form with
$n^{200}a<|W_a\xi|<a'/n^{200}$. Insert it into the survey. Since the cut has no intervening survey value, the length of a longest separated sequence increases. There are at most $M$ trials. No new measurement becomes a coordinate of the next system.

\step{Implementation.}
Appendix~\ref{fitimpl} constructs a sparse cycle basis in five rounds, caches the unscaled Gram matrices, and solves the reduced dyadic system to the required precision. It also bounds every traversal and cut-row calculation. The largest rate is below $2.853107$; this includes all prefixes and restarts and proves the stated bound.
\end{proof}

\section{From a scale to the minimum}\label{finish}
Let $A',B',P',Q'$ be the fitted row, column and two reference arrays with the signs of the column coordinates reversed back. For an assigned cell define
\[
 V_k=P'_{ih}+Q'_{hj}-A'_{ik}-B'_{kj}.
\]
For a dyadic integer $t\ge1$ let $V_{k,t}$ be the same expression with each of its four entries divided by $t$ and rounded down separately. Thus $|V_{k,t}-V_k/t|<2$.

\begin{lemma}[Occupied scales]\label{window}
Use $p=.31801111$ and $e\le .100$. Let the final fitted coordinates have $\Oh(n^a)$ bits and suppose $\floor{n^a}$ separated forms are available, $0\le a\le e$. Test the powers of two $t\ge n^{-300}\widehat S(G)$ up to the fitted bit length plus a constant. A hit means $4\le V_{k,t}\le14$.
In rate at most $2.850000$ we can count hits for each value and scale at every cell. Every hit is a strict improvement. If the largest occupied scale is $T$, keeping just $T/n^4\le t\le T$ suffices to include a minimizer whenever the owner and direct tests have missed all minimizers.
\end{lemma}
\begin{proof}
At the later activation epoch, at most $2n$ consecutive steps in the active subsequence connect the two endpoints. Their lengths $d_f$ in increasing order sum to $|s_h-s_k|$. The fitted differences telescope to $V_k$ for an improvement and to $-V_k$ for a deterioration. Steps of length at least $G$ have positive fitted differences by \eqref{fitbound}. The total wrong-sign error from the other steps is at most $2n^{-499}S(G)$, including ties. A hit implies $V_k>2t$, so it is genuine.

If a minimum still requires reporting, its gain exceeds $n^{-205}G$ by Lemma~\ref{active}. Let $d$ be its largest step, $w=\max(G,d)$ and $b_*=c(w)d$. We have $d>n^{-207}G$ and $V_k\ge b_*/2$. As $b_*\ge n^{-207}S(w)$, some allowed power $t_*$ has $6\le V_k/t_*<12$. Every other improvement has steps $d'\le2nd$, so
\[
 c(\max(G,d'))d'\le2nb_*,
 \qquad S(\max(G,d'))\le2nS(w).
\]
This uses the monotonicity of $S$ and the reverse monotonicity of $c$. Including the fitting errors, every other positive hit has fitted value at most $n^3 V_k$. Thus if $T$ is the largest occupied scale, $T/n^4\le t_*\le T$. An empty set of scales requires no further work.

\step{Exact counts.}
For each scale and desired value the equality has four terms $L_{ik}+N_{kj}-P_{ih}-Q_{hj}=0$, with the offset included in one term. Over \emph{all} choices of $h,i,k,j$, apply two prime and multiplier stages as in Lemma~\ref{filter}, each of rate $\gamma/2$ for $\gamma=.570$. Minimize the total passing count at each choice. Apply the floor map to the four terms separately, allowing offsets $-1,0,1$ modulo the component order. A true congruence always passes, and a nonzero residual modulo the prime passes for an $O(1/g)$ fraction of multipliers by the four rounding errors. All residuals that are zero as integers pass every stage. Among the others, averaging over primes first leaves an $O(1/g)$ fraction divisible by the chosen prime. The multiplier step admits only an additional $O(1/g)$ fraction. Thus there are $\Oh(n^{3+p-\gamma})$ false passes per scale.

Each trial fixes $h,k$ and sorts the two endpoint lists by the difference of the short codes of their terms. Count matching runs for each offset. Reduce each original array entry before the $h,k$ loops. In the final sort break ties by the exact long differences. For each left entry locate the matching short run on the right and skip the entire exact subrun by two binary searches. Enumerate the remainder, debiting the false contributions at actually assigned cells. The boundary searches precede enumeration, so a visit needs only word operations. For the total short counts use complete cyclic products with the target computed from the two owner codes. Group columns by the available forms and read the actual cell coefficients before the debits.

The rates for trial sorts, reductions, long searches, false visits and grouped products are bounded respectively by
\[
 2+p+\gamma/2+2e,\quad 2+\gamma/2+4e,\quad
 2+p+2e,\quad 3+p+e-\gamma,\quad
 \gamma+a+\M(1,1,1-a).
\]
The last expression is increasing in $a$ since it equals $\gamma+2+1/(4(1-a))$. Writing inputs and decoding cost at most $2+\gamma+e$ and $2+2e$. All are below $2.850000$.
\end{proof}

\section{Deterministic real inputs}\label{realend}
\begin{proof}[Proof of the deterministic real bound]
Use $(x,y)=(.00050,.85)$ first. If the cutoff is reached, carry the separated forms into a second attempt with $(x,y)=(.095,.85453)$. At the second cutoff apply Proposition~\ref{rich}. Use all scales for the first fit and only the occupied interval for the second fit, as in Lemma~\ref{window}. In both cases flag cells with more than $8n^{1-p}$ exact hits at any one tested value and scale. Such hits are predecessors. In the first case the flagged cells can be scanned at rate $3+2p+2x-y<2.788000$.

In the second case let $n^a$ be the length of the largest retained separated list rounded down to a power of two. Then $.00045\le a\le .095$ for large $n$. Lemma~\ref{strong} uses only $\Oh(n^a)$ scales in each layer, so its exception estimate holds with $a$ in place of $x$. If $a<.036$, scan the flags at rate $3+2p+2(.036)-.85453<2.854000$. Otherwise use Proposition~\ref{rich} with the saved final list. Retain also the owners and all answers obtained by direct tests.

On every unflagged equation combine the two owner terms into a single target. Apply Lemma~\ref{filter} with two stages in the first attempt and eight in the second. At most $\Oh(n^x)$ scales use $H=\Oh(n^x)$ bits each. Lemma~\ref{filter} therefore gives total rate at most
\[
 9/4+p/(1-2^{-t})+3x\le 2.854259 .
\]
The intersection of the tests keeps all exact equalities and adds only $\Oh(n^{1-p})$ spurious hits. In the first attempt use the single-chart bound independently, for cost at most $\sigma+.00050$. In the second there are only logarithmically many selected scales per cell. Process separately the logarithmically many choices of filter class at a scale, padding with empty requests. Packing the lifts as in Section~\ref{integer} preserves the per-row limit and the degree cap. The measured assertion of Theorem~\ref{listing} applies to this collection. Its proof is in Appendix~\ref{multi}. Every hidden minimizer therefore occurs in a returned list, by Lemma~\ref{window}. Checking the original sums costs rate $3-p+.00050$ in the first attempt and $3-p$ in the second. The largest rate of the deterministic calculation is below $\bR$.
\end{proof}

\section{A common threshold tree for random prefixes}\label{rr}
\begin{proof}[Proof of the Las Vegas bound]
Randomly permute the original middle names. Start with one. Add consecutive batches of length at most the current prefix, doubling whenever possible. Freeze the achieved minima $U$ during each batch. Its negative triangles are
\[
 R=A_{ik}+B_{kj}-U_{ij}<0 .
\]
Analyze every batch in the full random permutation, assigning zero later work if an earlier cutoff has completed the product. At any output, conditional on the union of the old and new names, at least $t$ strict improvements require the first $t$ in score order to be new. The probability is at most $2^{-t}$. Thus the expected number of negatives is at most $n^2$ and, except with probability at most $n^{-38}$, every original output has at most $40\ceil{\log n}$ negatives. The algorithm covers all negatives or completes the entire product by Proposition~\ref{rich}.

\step{Three orientations.}
Use each edge as the output $e$ once, writing $R=X_{ik}+Y_{kj}-Z_e$ in local indices. On a varying axis of size $m$ use one common sample for all output pairs in this rotation. Draw without replacement $\min(m,\ceil{100n^p\log(2n)})$ names. Let $h$ be their best and $D_e=X_{ih}+Y_{hj}-Z_e$. If $D_e<0$, check all $m$ names and retire the edge. Conditional on the batch, each fixed negative is sampled with probability at most $\Oh(n^p/m)$. Summing over negatives and averaging over the batch pays $\Oh(n^{2+p})$ for all these scans. With probability at least $1-n^{-35}$ all unretired edges in all orientations satisfy
\[
 \#\{k:R<D_e\}\le K=\ceil{n^{1-p}}. \tag{R1}
\]
The probability of missing the first $K$ is at most $\exp(-100 K n^p\log(2n)/m)$. Sampling the whole axis gives the bound directly.

In each rotation apply activation and fitting once to $F=R-D_e$ with $x=.100$. The lists have at most $2n$ endpoints. The sample is common, so there are at most $\Oh(n^p)$ possible owners in that rotation. A short axis reduces the work and every nonempty joint order has at least $n$ endpoints. If a rotation has no positive adjacent gap, its scores agree at each output. Sampling then finds every output containing a negative, and the direct scans complete this batch. Otherwise include the positive margins of all rotations in each survey. This adds no equations. The cut argument still telescopes since an added point has zero dual coefficient. A direct test now checks the original triangle. At the cutoff use the $n^{.100}$-form case of Proposition~\ref{rich} to solve the entire original input. Otherwise use that rotation's $S$ and $J=\widehat S$, with $S(0)=J(0)=0$. For positive survey points $d\ge b$, \eqref{clip} gives
\[
 \min(d/b,n^{2200})\le S(d)/S(b)\le d/b .
\]
The lower bound holds because either there is a clipped step or all ratios are unchanged. Use $V=-F'$ for the fitted owner gain, and $E_t=-V_{k,t}$. As before $|E_t+V/t|<2$.

\step{Large improvements.}
Test $-14\le E_t\le-4$ at all powers satisfying \[ t\ge\max(n^3J(D_e),n^{-300}J(G)).\] A hit implies $R<0$. In fact if $R\ge0$, then either $F\ge0$ or $-D_e\le F<0$. In the first case $V\le 2n^{-499}S(G)$, in the second $V\le2nS(D_e)+2n^{-499}S(\max(G,D_e))$. In either case this contradicts the necessary inequality $V>2t$.

For $w=-R\ge n^{10}D_e$ outside the direct test, the largest step $d_*$ exceeds $n^{-207}G$ and is at least $n^8D_e$. Put $W=\max(G,d_*)$. Then $c(W)d_*\ge n^{-207}S(W)$ and $c(W)d_*\ge n^8S(D_e)$. For $W=G>d_*$ use constancy of $c$ if no clipping occurs above $D_e$, and $S(G)\ge n^{2200}S(D_e)$ otherwise. The case $D_e=0$ is immediate. The total error is at most $2n^{-499}S(W)$, so a subscribed power has $6\le V/t<12$.

Compute exact counts with the two-stage all-owner construction of Lemma~\ref{window}. Retain each false pass before the debit. For the complete short count, move the three edge codes back to the original output orientation by permuting and changing signs. The assigned owner terms and the subscription are a single code and gate on their physical edge. Apply the column grouping in this orientation and subtract the saved false occurrences in the same coordinates. Any subset or ID mark on the original middle index can be put on an incident input and on the same debits. This proves the same rate for marked counts, irrespective of the number of negatives at a rotated output. For each fixed scale and value every true index uses one offset vector, so sum over the offsets.

If any original count exceeds $40\ceil{\log n}$, solve the batch directly. Otherwise randomly place the middle indices in $160\ceil{\log n}$ buckets and compute exact counts and sums of IDs separately. A count of one gives the name. A given name is isolated with probability at least $3/4$. With fresh placements repeat until the number of distinct recovered names agrees with the full corrected count, testing the actual equality on recovery. A union bound over polynomially many names gives logarithmically many trials in expectation. Even reading long integers for recovered names costs at most $2+2x$ in rate.

\step{Hash for the remaining tests.}
For a sum of three signed long integers choose $2^b$ larger than $16q$ times the sum of the maximum absolute entries of the three arrays, and choose $m$ uniformly modulo $2^b$. Set $H(x)=\floor{q(mx\bmod 2^b)/2^b}$. A nonzero residual multiplied by $m$ is uniform on a subgroup of size greater than $16q$, so the bounded rounding offsets pass with probability $O(1/q)$. This hash is used only after the next common partition has fixed the three integers. Its preparation with schoolbook arithmetic costs at most $2+2x$.
\step{Bounds for the remaining negatives.}
Every negative not yet covered has in \textbf{each} of its three rotations \[
        D>0,\qquad w<n^{10}D,\qquad w+D>n^{-205}G .
\] Consequently \(D\ge n^{-220}G\). Retire all pairs failing either positivity or this last comparison. At an unhandled negative in any rotation we have \[
     V\ge n^{-210}J(G),\qquad n^{-3} S(D)\le V\le n^{13} S(D).           \tag*{(R2)}
\] To check this, take the same largest step and \(W\) as in the large-improvement argument. Here \(d_*\ge D/(2n)\), \(d_*>n^{-207}G\), and \(d_*\le n^{11}D\). If \(W=d_*\) monotonicity of \(S,c\) gives \(S(d_*)\ge S(D)/(2n)\). If \(W=G>d_*\), the fact \(G\le n^{220}D\) gives \(c(G)\ge c(D)\), by monotonicity when \(G\le D\) and by the absence of any cut otherwise. Thus in both cases \(c(W)d_*\ge S(D)/(2n)\), and it also exceeds \(n^{-207}S(W)\) up to the weak endpoint. For an upper bound each conceptual term is at most \(n^{11}S(D)\) and the total error is at most \(2n^{1-500} n^{220} S(D)\). This proves (R2).

\step{A common threshold tree, without refitting.}
Sort the remaining positive records from all three arms by true margin \(D_e\), breaking ties by distinct physical IDs. Recursively halve the list by position. At a fixed depth every pair has at most one parent label. For a parent with at least three records write \(d\) for the largest margin on the left. Treat all six assignments of arms to small, large and third roles. The small pair belongs to the left and the large pair to the right. The third may lie anywhere in this same parent. Thus \(D_s\le d\le D_l\). A triple of three distinct records must split in such an orientation at one of the logarithmically many depths.

Use the fit of the \textbf{small rotation} on all three edge roles. In particular \(S(d)\) and \(J(d)\) use this rotation's clipping even when the record defining \(d\) belongs to another arm. We distinguish two ranges for the small margin.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(D_s\ge n^{-20}d\), \eqref{clip} and (R2) give \(n^{-23}S(d)\le V\le n^{13} S(d)\). Put \(L_n=\lceil\log_2 n\rceil\) and \(u_d=\lfloor\log_2 J(d)\rfloor\), found from the dyadic representation. For every integer \(-27L_n\le b\le16L_n\) take \(t=2^{u_d+b}\). Test \(-14\le E_t\le-4\) subject only to \(t\ge n^{-300}J(G_s)\) at the small pair. The preceding bounds and (R2) ensure inclusion at a suitable \(b\). Conversely any exact hit implies \(F<0\), by the \(F\ge0\) estimate of the large-improvement argument. Hence \(R<D_s\). Use the \textbf{small pair} as the output of the list operation.
\item
  If \(D_s<n^{-20}d\), \eqref{clip} and (R2) give \(0<V\le n^{-7}S(d)\). Take \(t=2^{u_d-5L_n}\), between \(n^{-5}S(d)/100\) and \(n^{-5}S(d)\) for sufficiently large \(n\). Use all values \(-4\le E_t\le4\). The bound \(|V|\le t\) includes the required negative in this test. Every exact hit has \(|F'|<6t\). We claim it implies \(R<D_l\). Otherwise \(F=R-D_s\ge d/2\) and the largest step satisfies \(d_*\ge d/(4n)\). If \(W=d_*\), then \(S(d_*)\ge S(d)/(4n)\) and \eqref{fitbound} gives \(F'\ge S(d_*)/2\). If \(W=G_s>d_*\), then \(G_s\le n^{220}D_s\le n^{220}d\), so \(c(G_s)\ge c(d)\) and \(c(W)d_*\ge S(d)/(4n)\). The total error in this case is at most \(2n^{1-500+220}S(d)\). Both conclusions imply \(F'\ge n^{-3}S(d)>6t\), a contradiction. Use the \textbf{large pair} as the output of the list operation.
\end{enumerate}

For a fixed depth, orientation, range, relative \(b\) when applicable, and chosen value of \(E_t\), each physical edge contributes at most one integer and one gate. At the small pair the contribution is the sum of the two owner floors with its sign and the chosen constant. The other two arrays are the corresponding individual floors. Each entry computes its own \(t\) from its unique parent. On three matching labels the scales are identical. This requires no repeated table over the different possible parents. Parent membership concerns the three actual edge roles only. The two sampled owner copies at the small output are already available from the global fit, regardless of the current parent labels of their underlying physical edges.

\step{Verified modular listing on the threshold tree.}
Reorient the three signed integers from the threshold argument to the required output pair, preserving every gate. Write their equality as \(A_0+B_0-C_0=0\) at three matching labels. All integers still have \(O(M\log n)\) bits. Apply the high-bit hash of the multiplier argument with order \(q=2^{\lceil p\log_2 n\rceil}\), bounding the length for the three-term residual. An exact equality on matching labels always has \[
                     H(A_0)+H(B_0)-H(C_0)\in\{0,-1\}\pmod q .
\] A nonzero residual passes with probability \(O(1/q)\). To enforce label matching, give each parent \(d_0\) two independent uniform residues \(\alpha_{d_0},\beta_{d_0}\). Add the first to the first input mark, the second to the second mark, and their sum to the target, in each case for the parent of that edge. On a mismatch a uniform residue has coefficient \(1\) or \(-1\). The passing probability over both offsets is then \(2/q\), even at a zero integer residual. The true input gates and the output subscription remain in force.

On event (R1), at each subscribed output there are at most \(K\) matching exact names by the threshold argument. Conditional on the complete fits and all previous work, the expected modular count in a fresh system is at most \(K+O(n/q)\) on this event. Take enough independent systems, logarithmically many, and compute all actual degrees by full cyclic products. Choose for each output a system meeting a fixed sufficiently large multiple of \(K\) as the cap. If any assignment fails, solve the batch directly. Markov's inequality and the union bound make this fallback probability at most \(n^{-30}\), including failure of (R1). We have only logarithmically many tree depths and relative powers, and a constant number of other choices. Every accepted equality is used only with its assigned system and its own offset. The cap is measured. True inclusion is deterministic even on an exceptional random tape.

Call the single-chart part of Theorem~\ref{listing} on each assigned system and offset. Restore the three original endpoints and check $R$ directly. After all rotations of the batch, update each original $(i,j)$ and its witness from the recovered sums. The common labels ensure inclusion of every remaining negative. Only logarithmically many depths, orientations and relative powers are needed. Sampling failure changes the cost only, since every degree used for listing was counted and every returned score is checked. The exceptional direct scans have negligible expected cost. Apart from the single-chart calls, the largest rates are at most $2.853107$ for fitting, $2.850000$ for counting and $2.853000$ for the separated case. The logarithmic number of batches is absorbed by the strict slack in $\sigma$.
\end{proof}
\begin{corollary}[Shortest paths]\label{apsp}
All-pairs shortest-path distances in a directed graph without negative cycles satisfy the three bounds of Theorem~\ref{main} in their respective models.
\end{corollary}
\begin{proof}
Add zero loops. If every weight is zero, repeated Boolean squaring by Lemma~\ref{impl} decides reachability. Otherwise put $W$ equal to the largest absolute edge weight. Replace each missing edge by $8nW$. Repeatedly square until the covered length is the first power of two at least $n$. A walk of this length uses fewer than $2n$ edges, so one replacement makes its weight larger than $nW$. A finite shortest path has a simple representative of at most $n-1$ edges. Thus a value above $nW$ identifies an unreachable pair. Signed pairs implement the comparison and the replacement weight, and integer path sums remain polynomially bounded. The logarithmic number of products is absorbed by the strict rate margins proved above.
\end{proof}

\clearpage\appendix\small

\section{Construction of the modular lists}\label{construction}
\subsection{Sharing product rows}\label{frames}
Fix one seed and one batch in Lemma~\ref{bucket}. A point consists of a target row and a source bucket, also called a pool. The pool has a list of at most $n^p$ names up to rounding. Retain the slot of each name and its original ID. The construction below also works with a slot containing a list of equal numerical keys. Each key carries the sum of the marks of its occurrences. Retain every preimage for recovery.

\step{The cancellation identity.}
In each product row put every assigned donor $D=(i',P')$ on the left, with coefficient at $X_{i'k}+\lambda_D$ and marks $1,k+1,(k+1)^2$ for $k\in P'$. Put the monomial of $Y_{kj}$ on the right. Gates set entries to zero. At receiver $R=(i,P)$ read the coefficient at $Z_{ij}+\lambda_R$. For $D=R$ this is exactly the desired test. Every other contribution has
\begin{equation}\label{debit}
 Y_{kj}-Z_{ij}=-X_{i'k}+\lambda_R-\lambda_D\pmod q .
\end{equation}
We list these contributions and subtract their marks. A donor without a request of its own still contributes. The bucket decoder runs only after the subtraction. Thus all signs in the subtraction concern original records, and the moments handed to the decoder are nonnegative.

\subsubsection{Physical addresses}
Separate a source label $a$ of rate $v$ and a target label $b'$ of rate $s$. Pad labels to the next power of the prime in use. This changes sizes by constant factors. Of the other positions, some are invariant and the rest are in two sections. We call them fixed and omitted because the bin key records the first and omits the second. Denote source and target lengths by $P_f,M_f$ and $P_o,M_o$ respectively. Write $f$ for the rate of a space $X$ of translations on the fixed section and $z$ for the rate of a space $K$ acting only on the omitted section. Thus $\kappa=v+s+f+z$. For the first product $z=\kappa_0$.

A site of type $i$ uses a mask of $r_i$ positions in $\mathbb F_{13}$ for the source and its complement for the target. Its mass $m_i$ prescribes $m_i\log n$ copies up to block rounding. The table \code{root} in the accompanying source lists the 13 masks, their masses and the dimensions of the maps below. Thus $P_f=\sum_{i\in f}m_i r_i$ and $M_f=\sum_{i\in f}m_i(13-r_i)$, with the same convention for the omitted section.

Use a large constant block size $m$ in units of bits. There are $\floor{\log n/m}$ blocks. Round site and field dimensions down in each, leaving spare positions invariant. All ensuing losses are $O(\log m/m)+o_n(1)$ in rate. At a site of prime length $q_*$ the canonical positions are $\F_{q_*}$. A frame orders the prescribed multiset of masks uniformly and gives each site an independent affine orientation $t\mapsto ut+v_0$ with $u\ne0$. The source occupies the oriented mask. Place the source and target strings in their respective positions in increasing order. Every frame is a permutation of the same number of bits. Field dimensions specified by rates use $\log q_*$ bits per coordinate.

On the fixed section use simultaneous translations by independent linear functions of $x\in X$, one per site. Use a separate fixed frame for each full $a$. On omitted block $j$ take linear maps $U_j,J_j,H_j,L_j,V_j$ and independent tables $b_j,d_j,e_j$. With local dimensions measured in units of $m$, the arguments
\[
 U_ja,\quad J_jx+H_ja,\quad b_j(b'),\quad L_jk_0+V_jx+d_j(a)+e_j(b')
\]
have rates $p_a,x_f,p_b,\rho$, respectively, for $k_0\in K$. The first and third arguments select an independent frame $O_j$. Write $S_j(l,r)$ for simultaneous translations by independent linear functions of the second and fourth arguments. In canonical coordinates the hidden action on this block is $S_j(J_jx,L_jk_0+V_jx)$. To pass from canonical to physical coordinates apply
\[
 O_j(U_ja,b_j(b'))\, S_j(H_ja,d_j(a)+e_j(b')) .
\]
Products of actions are composed right to left. A common exclusive-or translation of the physical bits is applied last. We use its inverse also when reading the numerical source. All tables and maps just described are initially independent and uniform, subject to the local orbit test below.

\begin{lemma}[Address identity]\label{address}
The complete products have bins, rows and middle indices of rates
\[
 B=M_f+1-p-P_o-\kappa+z+s,\quad
 L=1-s-M_f+P_o-z,\quad W=p+P_o+v+f .
\]
The column rate is one. For each block the only nontrivial local restriction, besides independent indices, is the tensor
\begin{equation}\label{inc}
 \sum_{r,g,u} X_{r,g,u}Y_{g,\pi(r,g,u)}Z_r .
\end{equation}
Here the four indices $r,g,u,\pi$ have rates $R=M_o+P_o-\rho$, $F=p_a+x_f$, $K_1=\rho+p_b$, $P=P_o$. The addresses include all coefficients even for unrequested rows.
\end{lemma}
\begin{proof}
Undo the physical frame. On a usable word the fixed action is free, so its lexicographically first representative determines a unique transporter $x$ from the representative. Undo this transporter on the omitted section and record the orbit of the remaining word under the true $K$. The bin comprises the invariant source and the fixed representative. Its rate is $(1-p-v-P_f-P_o)+(M_f+P_f-f)$. The row comprises the invariant target and the true omitted orbit. The latter has rate $M_o+P_o-z$ because the word is required to be free under $K$. These keys identify exactly the classes obtained by varying both labels and the hidden translations. A run in which a word is unassigned installs zero there. The inverse lists retain the run.

For each block enumerate the orbits of the full local $S_j(0,\cdot)$ and choose canonical representatives $r$. The number is at most $2^{mR+O(1)}$ by the orbit test. Within a product of local orbits, the true orbit ordinal needs at most $\rho-z$ additional bits in rate. Indeed every coset of the image of $L=(L_j)_j$ maps into one true orbit and all true orbits occur. Local stabilizers can only decrease their number. The remaining invariant row bits and this ordinal give $L-R$ independent row bits. The first two projected arguments give $g$. Complete the rows of $(a,x)\mapsto(Ua,Jx+Ha)$ to a basis. The complement and the slot give the independent middle bits $W-P-F$. With $u$ the full last argument and projected target, $\pi$ is the source projection of the oriented translate of $r$. For this description one may start from the local representative and include in the last argument the displacement from it to the chosen true orbit. Thus the bin and middle key recover $a,x$, all fixed and invariant source bits, the actual omitted source bits and the slot, without a row lookup. They determine the numerical right entry. Sum coincident left entries, keeping their multiplicities. No coincidence requires duplicating a right entry. Substitution in \eqref{inc} proves the identity.
\end{proof}

\step{Orbit and rank tests.}
For a uniform shift on a prime cycle the mean fixed fraction of binary words is $(1+(q_*-1)2^{1-q_*})/q_*$. Write $I_f,I_o$ for the negative logarithm times the respective total site masses. For the fixed section $I_f>f$. On the omitted section $I_o>\rho>z$. The number of local orbits equals the sum of fixed counts divided by the group size, by counting pairs of a word and a stabilizer element. Reject a local table with more than twice the identity contribution. The mean of the nonidentity part relative to that contribution is at most $2^{m(\rho-I_o)+O(1)}$, so this conditioning costs at most two per block. For a nonzero true kernel element the expected fixed fraction is at most the product of $2(2^{-m\rho+O(1)}+2^{-mI_o+O(1)})$. Summing over nonzero elements on each section shows that the unusable fraction tends to zero. Here freeness of the fixed part rules out every stabilizer with nonzero $x$.

The expected number of nonzero kernel vectors of $L$ is at most $n^{z-\rho+o(1)}$. For the joint middle projection, nonzero annihilators with zero second component have expected count at most $n^{p_a-v+o(1)}$. Those with nonzero second component impose independent equations on both $a$ and $x$, hence have expected count at most $n^{p_a+x_f-v-f+o(1)}$. Both exponents are negative. This proves the rank requirements without assuming that $J$ alone is onto. With unusable fraction below $1/2$, a common shift covering at least half the remaining words exists by averaging. Find successive such shifts by the binary correlation of the remaining and usable indicator arrays, and assign each point to its first usable shift. The transform uses sums and differences on pairs differing in one bit at a time. Orthogonality of the resulting signs gives the correlation after one inverse transform. Thus only logarithmically many runs and nearly linear work in the full word space are needed.

\subsubsection{A smaller tensor for the same addresses}
For fixed $(g,P_0)$, at most $2^{m(M_o+p_b)+O(1)}$ representatives can have $\pi=P_0$. Fix the projected target and choose one successful displacement per representative. Before the common permutation, these words belong to disjoint local orbits, and after it only the target bits vary. Now sum over the projected targets. Put $D=P-K_1$, so $M_o+p_b=R-D$. Give every padded row name a prefix of rate $R-D$ and suffix of rate $D$. Permute all names so each prefix contains at most $m$ of the above neighbors, simultaneously for all $(g,P_0)$. For a random permutation the probability of a violation at any one test is at most $1/m!$ by sampling without replacement, rounding the prefix length up to the logarithm of the degree bound. There are $2^{O(m)}$ tests. Exhaustive search works at fixed $m$.

For prefix $\alpha$ and suffix $\beta$, store $(g,P_0,\alpha,e)\mapsto\beta$ with $e$ the ordinal of a neighbor in that prefix. Sum all left entries giving this neighbor and this $P_0$. The transformed tensor is the sum of $X'_{\alpha,g,P_0,e}Y_{g,P_0}Z_{\alpha,\beta}$ over this table. In particular $e$ costs $o_m(1)$ in rate. At spectral sites $A,B,C$ for the three legs and an auxiliary point $U$, make $\alpha$ common to $A,C,U$, $(g,P_0)$ common to $A,B,U$ and $\beta$ common to $C,U$. At $U$ contract by the validity indicator of this table. Writing $s$ for the three opposite sides and $r$ for the distances from the three vertices to $U$, the half-perimeter inequality of Appendix~\ref{geo} gives the price
\begin{equation}\label{price}
 \min\{(1,W,L)\cdot s,\ (1,W-P',L-Q')\cdot s+(T,Q',P')\cdot r\},
\end{equation}
where $2T=R+F+K_1$, $2P'=P+F$, $2Q'=R+D$. The first term uses $U=A$. For a general column length replace the first coordinate $1$ by its rate.

A spectral upper bound for each fixed rational tensor gives, by asymptotic rank, a finite power with a rational bilinear identity within any prescribed rate allowance. Search over powers and rational coefficients and test the coefficient identities exactly. Distribute the independent wires among blocks in the prescribed proportions, rounding a bounded number of bits per block. Each block has the same price bound up to the fixed-block allowance. Group equal local tables before taking powers. There are only finitely many types for fixed $m$, so leftover factors cost a constant. Alternatively group a full fixed mixture into one superblock before taking powers. Apply the cleared maps of Lemma~\ref{impl} to the independent wires and all coefficient channels. The leg sizes are bounded by the same price, or explicitly charged below. This produces a uniform rational implementation of each fixed local tensor.

Substituting the masses and projection dimensions from \code{root} into Lemma~\ref{address} gives
\[
 (B,L,W)=(.344290455244096,\ 1.165662450799475,\ .752406835914770).
\]
Appendix~\ref{geo} certifies the primary price $2.191983434755904$. Including bins and cyclic coefficients gives $B+p+2.191983434755904=2.854285<\sigma$.

\subsection{Counting the corrections}\label{pop}
We measure an exchange by the number of source positions sent to the target. It equals the number sent in the other direction. A tuple specifies both labels at both ends and the hidden difference, not two independent hidden elements. On full words the induced map undoes the donor frame, applies the difference, then applies the receiver frame. Own terms are the diagonal. Every remaining map is a partial permutation without fixed points on the assigned words. A pair sharing a row has exactly one such description by freeness.

Put $b=.0031$, $c=1-b$, $N=n^c$, $J=b/c$, $\nu=(v-b)/c$. An actual permutation exchanging $e$ source and target bits forces $e$ compatible bits. With $x=e/\log_2 N$, cut $b-s$ stable target bits in rate units. Each cut gives $N^x$ matched rectangles with axis rates $(1-x,1-\nu-x,1+J)$ in base $N$. A local schedule saves $x/2+\beta(x)$ against $3+J-\nu$. Since $(b-s)+c(3+J-\nu)=3-v-s$, a population with penalty $a$ and moment $\sum 2^{-te}\le n^{v+s+a-\chi(t)+o(1)}$ saves at least
\[
                  c\beta(x)+\chi(t)-a+c(1/2-t)x .                 \tag{P}
\]
Here and below fixed block errors can be made arbitrarily small. The sum is over all ordered physical tuples, before flags. One can group by the $O(\log n)$ possible values of $e$.

\step{Moment calculation.} Let $\theta_{ij}$ be the average of $2^{-t|gS_j\setminus S_i|}$ for masks $S_i,S_j$. For an unchanged frame average over the 13 shifts and put $O=-\sum_i m_i\log_2\theta_{ii}$. For distinct frames average over the 156 affine permutations and use positive tilts $Y_i$ to give
\[
 D=-\sum_i m_i\log_2\frac{\sum_jm_j\theta_{ij}Y_j}{Y_i\sum_jm_j}.
\]
These bounds apply section by section with prescribed type counts. Put $Z=\min(O_o,\rho+x_f)$ and $h=f+z=\kappa-v-s$. The following pairing uses the same power for equal and distinct targets. K has the same source and zero fixed difference, N has the same source and nonzero fixed difference, and the last row has distinct sources. Omit the identity in every case.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Equal / distinct & Penalties & Equal-target $\chi$ & Distinct-target $\chi$\\ \midrule
SK / DK & $\kappa_0,\kappa_0+s$ & $\min(O_o,\rho)$ & $\min(D_o,p_b+O_o,p_b+\rho)$\\
SN / DN & $h,h+s$ & $O_f+Z$ & $O_f+\min(D_o,Z+p_b)$\\
DS / DD & $\kappa-s,\kappa$ & $D_f+\min(D_o,Z+p_a)$ & $D_f+\min(D_o,Z+p_a+p_b)$\\
\bottomrule
\end{tabular*}
\end{center}

\step{Proof of the population bounds.}
For independent frames use independent mask types with probabilities $\pi_i=m_i/\sum m_i$ and condition on their prescribed counts. Those counts have probability at least inverse polynomial in the block size, by the multinomial formula. Hold the receiving types fixed, multiply every donor factor by $Y_j/Y_i$ and average independently. The product of tilts equals one on the prescribed counts. This proves the displayed cross bound. At one common frame the shifts are independent before the local orbit test, giving the own bound. For distinct full sources their fixed frames are independent. For equal sources and a nonzero fixed difference the fixed shifts are uniform. For a local omitted frame the joint shift is
\[
 (J_j\Delta x+H_j\Delta a,\ 
 L_j\Delta k_0+V_j\Delta x+\Delta d_j+\Delta e_j).
\]
The second coordinate is uniform for every nonidentity tuple. Outside the K classes the first is independently uniform too. Thus a zero local shift costs rate $\rho+x_f$ outside K. A frame collision additionally costs $p_a$ for different sources and $p_b$ for different targets. Separating the zero shift from the nonzero shifts gives the stated minima. These arguments charge every tuple before any flags.

For K, condition on the projected shift being zero. In a block of size $m$ its probability is $2^{-m\rho+O(1)}$; otherwise the common-frame contribution is at most $2^{-mO_o+o(m)}$. Multiplication over the blocks gives the minimum of these two rates. A distinct target has the same frame only when its projected tag collides, at cost $p_b$. Thus the K scores are exactly the two minima in the table. The ordinary expectation of $2^{-tX}$ suffices for each class, with the two powers specified below.

\step{One deterministic choice.}
Use the sum of the nonnegative objectives divided by their respective mean upper bounds. Include the counts of annihilators and kernel vectors and the fixed fractions summed over nonzero elements. Fix one field entry or finite frame at a time to minimize the conditional expectation. Each tuple probes only a bounded number of images per block. Given the exposed entries, enumerate their joint values in that block and solve the remaining linear equations, counting solutions by dimension. Distinct arguments of a random table use independent entries, repeated arguments use the same entry. All local orbit tests involve constant tables. For the fixed fraction objective a shift with $c$ cycles on $d$ bits contributes $2^{c-d}$. This makes the computation a product of local expectations even for that objective. Annihilator counts are sums of indicators of linear systems. Round local positive factors upwards within a constant factor, at cost $O(1/m)$ in rate. Conditional expectations of these rounded factors are rational with logarithmic or polylogarithmic bit cost. A constant multiple of a vanishing expected count is below one, so the required ranks and cover follow. The same argument applies to simultaneous finite powers at every level. In using the hypergeometric estimates below, the finite loss in replacing a full permutation by block permutations is $O(\log m/m)$. In a whole-section permutation calculation one can expose images successively and sum the remaining hypergeometric counts, or use independent blocks with the prescribed proportions.

\step{Combining the six classes.}
Use power $121/250$ for K and $351/500$ for the other classes. In each equal/distinct-target pair use the weaker member. Formula (P) is affine on each interval of the local schedule. Its two endpoints therefore certify the whole interval. The certificate recomputes both moments from the masks and rounds each score down.

\subsection{From one exchange to smaller products}\label{recursive}
The following construction specifies how to evaluate every correction charged by the six population bounds. In this section all rates are in base $N$. Write $H=3+J-\nu$ and $\Phi(l,w,c)=\M(l,w,c)-l-c$ when $w\le\min(l,c)$. We charge repetitions, bins and the full cyclic order separately.

\subsubsection{Degrees and phases}
Fix the two outer labels and the difference. Fix $b-s$ target positions supplied by donor target positions and lying outside the target tag. There are $1-s-cx$ such positions in rate units, and the certificate checks $1-b-cx>0$. For each choice of the $e$ bits of the donor pool entering the target, the receiving row has $1-x$ free bits in rate. The compatible pool and slot give a numerical index $i$ of rate $1-\nu-x$. For each pair of these indices there are at most $N^x$ completions, obtained by filling the outgoing target bits. Inverting the permutation determines both points and hence the receiving pool. Keep all completions as separate records. This proves the rectangle description in Section~\ref{pop}. Dummy slots have zero gates.

Write $T_{ij}$ for the numerical entry in the new ordering and $B_{uj}$ for the receiving target. At order $r=2^{\lfloor w\log_2N\rfloor}$ test $T_{ij}-B_{uj}\equiv d\pmod r$, where $d$ is the right side of \eqref{debit}. Every smaller order divides $q$. Hence all full-order matches survive, and a uniform phase difference remains uniform. Retain the original addresses and check the congruence modulo $q$ on return.

Before choosing phases compute for each $u,i$ all frequencies of $T_{ij}-B_{uj}$, with the numerical and query masks, by complete cyclic products. Group keys of degree at most $N^{1+J-w}$ in band zero and larger degrees by successive factors two, writing $1+J-w+\eta$ for the upper rate. The fraction of keys in that band is $O(N^{-\eta})$, $0\le\eta\le w$. At full order this count also pays for the subtractions.

\step{Simultaneous phases on actual partial permutations.}
For a fixed ordered tuple the directed graph on full physical points is a partial bijection. Its nonidentity edges have distinct endpoints. Split its edges, including the parallel edges of an opposite two-cycle, into at most three matchings. In any one matching, independent uniform phases at the points make the differences on the edges independent and uniform. The same conclusion applies to any prescribed subset of those edges, in particular all edges in a specified combined rectangle.

Here is a deterministic version with an explicit cost bound. Suppose there are at most \(M\) padded edges in one test and at most \(R_0\) actual terms at each edge. Divide the count of terms passing the tested band at an edge by a common integer cap \(R_0\). This gives a variable \(X_e\in[0,1]\) of expectation at most \(p\) if each term passes at most a fraction \(p\) of the differences. Upper bounds may be rounded to powers of two. Assume \(Mp\ge N^c\) with fixed \(c>0\), using the \emph{padded upper bound} on the number of edges. Empty edges have zero variable. For fixed integer \(d\) the centered moment of order \(2d\) of their sum is \(O_d((Mp)^d)\). In its expansion, a singleton index has zero mean, and every index of higher multiplicity contributes absolute expectation at most \(2p\). Choose \(d\) so the sum over all polynomially many tests of these moments divided by \((Mp)^{2d}\) is below one. The conditional expectation method gives a single phase assignment with each sum at most \(2Mp\), up to the common caps and rounding~factors.

Store the truncated degree-\(2d\) product of the exponential generating functions of the centered variables for each test. The coefficient of degree \(2d\) times \((2d)!\) is the moment. An edge remains uniform while one of its two phases is unexposed. When the second endpoint is exposed, replace its factor by that of the fixed value. Product trees update the changed leaves in polylogarithmic time per trial. The edge count tables for all differences cost one pass over the differences and actual terms, with a polylogarithmic factor for bands and tests. Trying all phases at a point has the same bound after summation over the incident edges. A fixed number of factors supplies any coefficient, so common rational denominators and all numerators have polynomial magnitude or polylogarithmic bit cost, including the sum of the normalized tests with dyadic bounds. No full-length high-degree product is stored. This implementation only needs polynomially many tests, each edge participating in a constant number of rectangle choices and polylogarithmically many bands per directed tuple.

\step{Rotating groups while retaining distinct requests.}
In a fixed rectangle suppose a group \(U\) of rows has a cyclic degree table \(D_A(G,i,c)\) and selected demands of degree at most \(K\). Suppose for each \(G,i\) the total over \(c\), divided by \(r\), is at most \(K/|U|\) up to the allowed factors. Rotate each row independently by \(\beta_G\). Each selected demand has expected interference from the other rows at most the same allowed multiple of \(K\). Minimize the sum of this interference over the still unregistered demands. When fixing one rotation, the new interactions with already fixed rows are two cyclic correlations between the degree and demand arrays accumulated in the two directions. All interactions with at least one unfixed rotation have constant conditional expectation. For each $i$, let $D,H$ be the current row's degree and demand arrays, and $D',H'$ their sums over fixed rows in shifted coordinates. Translation $s$ contributes $\sum_c(D(c)H'(c+s)+H(c)D'(c+s))$. Two cyclic convolutions, reversing the current arrays, evaluate all translations in $O(r^{1+\eps})$ operations by Lemma~\ref{impl}. Add these costs over $i$ before choosing one translation for the row. Updating the accumulated arrays has the same bound. Register all demands with interference at most twice the uniform bound. At least half of the remaining demands are registered on each trial, so logarithmically many repetitions suffice. Each demand uses its first valid trial. Every trial still inserts the entire underlying donor data. This bound controls interference even from an inactive row or from a large, unselected coefficient.

For each target $u$ the padded edge count times the number of slots has rate $1-\nu$. Slots per edge cost at most $.34$ and the highest frequency loss is $w$. Thus $1-\nu-.34-w>0$ suffices in the moment argument. This bounds even the repeated subscriptions at $u$ by $\Oh(N^{1-\nu-\eta})$. Multiplying by their degree and summing gives $H-w$ per tuple, including all completions. At the original order the corresponding total over all tuples has rate $3+\kappa-p$ in base $n$. These bounds also pay for walking every inverse list. One may use the full-order count itself as a normalized first-moment objective when only the aggregate is needed.

Group up to $N^\eta$ targets per rectangle and add the chosen rotation $\alpha_u$ to $B_{uj}$, subtracting it from the demand $d$ in $T_{ij}-B_{uj}=d$. At a group $G$ write $D(G,i)$ for the distinct rotated demands, with pointers to all registrations. Then $\sum_i|D(G,i)|\lesssim N^{1-\nu}$, where $\lesssim$ suppresses logarithms and the fixed implementation allowance. A registered demand has at most $\Oh(N^{1+J-w+\eta})$ successful $j$'s. The next product recovers these $j$'s, checking each against the individual row behind the demand by a dictionary of the rotated $B$ values. Only matching subscribers are traversed, by indexing the dictionary also by the required residue. One can instead traverse the successful $j$'s for each original subscription using its registered degree cap. The product of this cap and the number of subscriptions has rate $H-w$.

\subsubsection{The second product}
Make lossless pools of $j$'s with address rate $1+J-w+\eta$ and slot rate $w-\eta$. Each slot may have up to $N^\eta$ left terms. Install $-B_{uj}-\alpha_u$ with marks on $j$, multiply by the masked $T_{ij}$, and read the rotated demand, adding the same point phase to each installation and read at a point. Use Lemma~\ref{address} with source and target tags $y,t$, fixed part $f_0$, pure part $z$, total $k=y+t+f_0+z$. With $T=1-x-t$, $a=1-\eta/T$, use fixed lengths $a(m,f)$ and omitted lengths $a(T-m,o)$. The letters $m,f,o$ denote section lengths locally. The axes and bin rate are
\[
\begin{aligned}
 B_2&=1+J-w+\eta-k+z+t+a(m-o),\\
 L_2&=T-\eta+a(o-m)-z,\quad W_2=w-\eta+ao+k-z-t,\quad C=1-\nu-x .
\end{aligned}
\]
Thus $x+B_2+w+L_2+C=H-x-k$. Dense products save $x+k-\Phi$ from $H$. Sparse products use \eqref{price} with these exact outside wires. A projection label is never used as a substitute for a true tag.

The next degree table is formed before the point phases. For each $G,j$ it counts $d-T_{ij}$ over the genuine $i$ and $d\in D(G,i)$. Total mass has rate $1-\nu$, a single coefficient at most $1-\nu-x$. Hence the band with upper degree $1-\nu-w+\lambda$ has frequency at most $O(N^{-\lambda})$, $0\le\lambda\le w-x$. Each physical edge carries at most $N^w$ terms. Applying the matching test to a fixed ordered second tuple gives request rate $2+J-y-t-\lambda$ and signed return rate $H-y-t-w$. Indeed the edge count has rate $2+J-y-t-w$ and the highest frequency loss is at most $w$. The sum over tuples costs $H-w+k$. A true exchange $\sigma$ fixes $\sigma$ additional compatible source bits. Write $g=\eta+\sigma$. Direct lookup now saves $g$ from $H-y-t$, since the demand mass per group is at most $N^{1-\nu}$ and compatible $j$'s have rate $1+J-y-\sigma$. The target tag is fixed at both ends. For the transposed computation below use $1-x-g-t$ for the row rate, $1+J-y-\sigma$ for the numerical column and $H-y-t$ as baseline.

\subsubsection{A shared description of the last two products}
First suppose $t=0$. We give formulas allowing a group of receiving tags, as used for large exchanges. Let $U$ be the accumulated reduction in the source, $r_0$ the rate of receiving tags per problem, and $D_0$ the extra source bits cut to accommodate that group. For separate tags take $(U,r_0,D_0)=(y,0,0)$. Write
\[
 F_0=H-U+r_0,\qquad X=x+r_0 .
\]
The repetitions, rows, numerical $i$ and compatible $j$ have rates
\[
 x+D_0+\sigma,\quad 1-x-g,\quad 1-\nu-x,\quad 1+J-U-D_0-\sigma .
\]
At row $V$ and $j$ put in $L(V,j)$ the keys $B_{uj}+\alpha_u-\xi_D$ of all compatible donor completions, $\xi_D$ the second phase. At $(V,i)$ put in $E(V,i)$ every demand $d+\xi_R$ of the corresponding receivers. The equation is $T_{ij}-d_*=l$ with $d_*\in E$, $l\in L$. The $L$ lists have length at most $N^g$ and $\sum_i|E(V,i)|\lesssim N^{1-\nu+r_0}$. With separate full-point phases the receiver phase can depend on the completed donor pool. In the transposed branch store it instead in the donor key as $+\xi_R$, determined by the permutation before querying. In the same-direction branch the receiving phase must be independent of the free $j$ bits. The tag construction below enforces this, and in a common-tag pure displacement the phase difference is included in $l$ separately for each completion. These conventions give the same equation. The direct saving from $F_0$ is $g$.

\step{Same direction.}
Form the complete histogram of $T_{ij}-l$ over $j,l\in L(V,j)$ at each $V,i$. Band the demand degrees at $1+J-U-D_0-w+\eta+\zeta$, $0\le\zeta\le w-g$. The total mass gives the frequency bound, and the single-coefficient bound follows since $L$ is distinct. In one rectangle the number of demands has rate at most $2-\nu+r_0-\eta-\zeta-x-\sigma$ by dividing its signed bound by the lower degree of the band. At zero use the original mass. Pack rows sequentially up to $N^\zeta$ rows and total demand mass $O(N^{1-\nu+r_0})$ in each group. The number of groups has rate $1-x-g-\zeta$ since every completed group is full in one of the two measures up to a factor two, pairing consecutive groups if needed. Use the rotation argument with all donor rows installed. For rotation $\beta_V$ install distinct $-l+\beta_V$ and read $d_*+\beta_V$. The slots and addresses for $j$ have rates $w-g-\zeta$ and $1+J-U-D_0-w+\eta+\zeta$.

Use one visible label of rate $k_3$, two independent permutation sections and no hidden translations. Set $T_3=1-x-g$, $a_3=1-\zeta/T_3$. The axes are
\[
\begin{aligned}
 B_3&=1+J-U-D_0-w+\eta+\zeta-k_3+a_3(m_3-o_3),\\
 L_3&=T_3-\zeta+a_3(o_3-m_3),\qquad
 W_3=w-g-\zeta+a_3o_3+k_3,\qquad C=1-\nu-x .
\end{aligned}
\]
Use full point phases and the complete histogram of the rotated distinct demands minus $T_{ij}$, with the same frequency argument. For a foreign pair update $U$ by $k_3$, $\eta$ by $\zeta$, $\sigma$ by the third exchange, then recompute $g$. These increments are additions. An incoming mask and every original address stay attached to the old row. The inverse subtraction uses the new donor phase with a minus sign and the receiver phase with a plus sign in the key.

\step{Transposition.}
For each $V,j$ form the histogram of $d_*-T_{ij}$ over $i,d_*\in E(V,i)$. Its total has rate $1-\nu+r_0$, and each coefficient at most $1-\nu-x$. At band $1-\nu+r_0-w+\lambda$ the frequency loss is $\lambda\le w-X$. The preceding phase test bounds the number of requests by rate $2+J-U-\lambda$ in total. Use separate receiver histograms for the preceding signed bound. Before choosing the next independent phases, take the distinct union at every $i$, retaining all preimages in the inverse lists. The phase estimates for a family are detailed below. Group up to $N^\lambda$ rows and rotate. Insert the demand residues on the left with marks on $i$, and use $-T_{ij}$ on the right, reading the shifted $-l$. All equal residues retain their original occurrences. Use address rate $1-\nu+r_0-w+\lambda$, slot rate $w-X-\lambda$. Set $T_4=1-x-g$, $a_4=1-\lambda/T_4$. Then
\[
\begin{aligned}
 B_4&=1-\nu+r_0-w+\lambda-k_4+a_4(m_4-o_4),\\
 L_4&=T_4-\lambda+a_4(o_4-m_4),\qquad
 W_4=w-X-\lambda+a_4o_4+k_4,\\ C_4&=1+J-U-D_0-\sigma .
\end{aligned}
\]
For separate target tags subtract $t$ from $T_4$ and from the baseline, as above. The complete saving is $g+k_4-\Phi(L_4,W_4,C_4)$. Use direct lookup beyond the tabulated range.

\step{Terminal inverse.}
For each ordered pair of different visible labels scan the compatible $i$'s for each request. If the exchange is $e$ bits, there are at most $N^{1-\nu-x-k_4}2^{-e}$ such slots, using all padded pools. The outgoing group bits range over $2^e$ alternatives. Store the terms by their common unchanged target bits, the numerical name and the required unphased residue. Once the full donor point is known it determines its unique receiving pool. Keep the request key independent of that pool until this lookup. Equivalently, for each compatible $i$ enumerate matching donor groups by a keyed dictionary. With full-point phases one must build the dictionary on the donor side, putting $\xi_D-\xi_R$ in its key after computing the unique receiving point. This includes every genuine donor once per ordered pair. The lookup then returns only signed successes.

Translate all pool addresses by a common binary exclusive-or before installing. For each request at most $2^e$ donor groups can contribute. Each has total mass at most $N^{1-\nu+r_0+\lambda}$. A particular name meets the imposed pool bits with probability $2^{-e}N^{-k_4}$ up to rounding. Including both visible labels the total potential before phases is at most $N^{F_0+k_4}$ up to allowed factors. Expose the shift one bit at a time. At each test accumulate donor mass by the unchanged target bits and the already exposed prescribed address bits. Count requests under the matching key. The dot product times two to the negative number of unexposed prescribed bits gives the conditional mean. This costs a sort of the donor and request lists per pair and bit.

To reduce this potential by the cyclic order choose the phases from low bits upwards. At bit $t$ try the signs $(-1)^{\alpha\cdot P_u(z)}$ for each full point $u$, where $P_u$ has the binary ID as coefficients over a binary field of size at least $\log^3(2n)$. Try all $\alpha,z$. For distinct points the correlation is at most $O(\log^{-2} n)$ by root counting and character orthogonality. Each surviving foreign congruence therefore survives the next bit with probability at most $(1+O(\log^{-2}n))/2$. Minimize the actual unit-mark count by the same full product modulo $2^t$. Own contributions do not depend on the trial. This gives signed saving $w-k_4$. 

Undo all rotations on a returned name before checking its original residue. Where occurrences were merged, query the list of matching occurrences and use the saved permutation for each preimage. Each such visit is a signed success at the preceding level. In particular the passage from an $i$ back to a $j$ uses the earlier row's own demand set. At each level perform the subtractions before the three moments are peeled. Induction from the terminal dictionary now proves exact recovery at the initial buckets.

\subsection{Pricing the ordered maps}\label{close}
The data use three kinds of permutations. We give the averaging rules and the exact inequalities for passing from a single correction to the whole family. In the following formulas a power or tilt is a parameter of a finite sum. It never changes the test at a physical point.

\step{Two elementary scores.}
Put $E(m,f)=(m+f)\log(m+f)-m\log m-f\log f$. For distinct uniform permutations with target and source rates $m,f$, the negative logarithmic score at power $t$ is at least
\[
 \chi_t(m,f;u)=E(m,f)-m\log(1+2^{-t}u)-f\log(1+1/u)
\]
for any $u>0$. Indeed bound the coefficient of degree $f$ in $(1+2^{-t}X)^m(1+X)^f$ by evaluation at $u$ divided by $u^f$, with the integer bit lengths in place of the rates. Divide by the binomial denominator. That denominator is within a polynomial factor of $2^{E(m,f)}$ in integer lengths, by the modal term of the binomial expansion. Add scores on separate sections. At power zero take zero.

For a common uniform permutation and independent cyclic shifts of prime length $q_*$ the corresponding score is
\[
 \psi_t(m,f;u)=E(m,f)-(m+f)\log P_t(u)/q_*+f\log u .
\]
The endpoint coefficients of $P_t$ at degrees zero and $q_*$ are one. At $0<i<q_*$ the coefficient is
\[
 \frac{1}{q_*}\left[\binom{q_*}i+(q_*-1)
 \sum_{j=1}^{\min(i,q_*-i)}
 \frac{q_*}{j}\binom{i-1}{j-1}\binom{q_*-i-1}{j-1}2^{-tj}\right].
\]
A nonzero shift orders the positions in one cycle. A subset of size $i$ with $j$ runs has $j$ crossings. Mark a run start and compose both lengths into $j$ positive parts, then divide by $j$. Independent sites give the coefficient of the corresponding power of $P_t$. The same evaluation argument proves the formula.

\step{Small exchanges.}
In the tables \code{low0}, \code{upper0} use the six classes of Section~\ref{pop} at prime 13 with the degree-specific section lengths. All the scores are ordinary moments. On a fixed mask average over its 13 shifts. For independent 13-site frames use the tilted affine-mask score $D$ of Section~\ref{pop}, with the local quotas. Use $\chi_t$ for the uniform permutation sections of the terminal. A hidden shift with projected dimension $\rho$ replaces a common-frame score $S$ by $\min(\rho,S)$. With a separate projected fixed component replace $\rho$ by $\rho+x_f$ unless that component vanishes identically. A projected tag of rate $v'$ gives $\min(D,v'+S)$, with $D$ the independent-frame score. These rules follow by conditioning on equality of the two projections as in Section~\ref{pop}. When two projected tags must coincide, add their rates. The table \code{bary_low} uses its own projections, a larger $\rho$ at the positive degree endpoint and a terminal cut $g_*\le w$ with $2b<g_*$. Beyond the cut direct lookup suffices. The full fixed and omitted labels always use the joint basis from Lemma~\ref{address}.

For example, with terminal saving at least $b+g/2$ for $g\le w$ and direct saving $g$, every $1/2\le t\le1$ gives saving at least $2(1-t)b+tg$ by interpolation, also for $g>w$ when $2b\le w$. In a class of penalty $A$ and unscaled score $S_t$ the resulting test is
\[
 2(1-t)b+t\eta+(1-\eta/T)S_t-A\ \ge\ x/2+\beta .
\]
For a piecewise affine lower bound take a supporting affine minorant on the relevant interval, testing the direct branch separately. For a short direct range split the moment at its actual endpoint. A sum with power $v$ on $e/\log N\le d$ is bounded by the moment of power $t\ge v$ times $N^{(t-v)d}$. Reverse both inequalities on the other side. These rules account for all the finite cuts.

\step{Numerical tiling.}
In any table tested at a larger $\nu$ than required, partition the numerical axis into slabs at that tested width. The extra repetition rate is exactly the increase of $\nu$, paid by the corresponding decrease in $H$. Degree caps over slabs use the current slab of the name list, with the same phase estimates on each. For the first grouping fix the slabs by arbitrary free donor pool positions after the exchange, before counting subscriptions. At a fixed target these select disjoint edges and the atom bound still uses the full port width. All the used upper endpoints for this reduction are at least the required value of $\nu$.

\step{Intermediate exchanges.}
Use source label $y$, pure rate $z$ and a cyclic action of order 23 on the omitted sites. Different projected labels receive independent uniform full-block permutations; the 23-cycles specify translations within a common frame. With $T=1-x$, fixed lengths $(m,f)$ and omitted lengths $(T-m,o)$ the same-label score is $S_t=\min(\rho,\psi_t(T-m,o))$. For different labels the score is
\[
 P_t=\chi_t(m,f)+\min\{\chi_t(T-m,o),v'+\min(\rho,\psi_t(T-m,o))\}.
\]
Positive evaluation arguments are suppressed. Use the transposed product for different labels and the same-direction product followed by transposition for equal labels. A terminal target $(w+g)/2-\ell_4$ follows by comparing the complete, signed and raw savings
\[
 g+k_4-\Phi,\qquad w-k_4,\qquad X+\lambda+a_4\chi_1-k_4 .
\]
The last term follows by multiplying the request count by the compatible width, summing over both visible labels and using the first-power score. The half-power on the third exchange yields
\[
 X+k_3-\Phi,\qquad w-k_3,\qquad
 (w+g+\zeta)/2-\ell_4+a_3\chi_{1/2}-k_3 .
\]
The same-label target is $f_0-t(h-g)_+$, $f_0=(w+x)/2-\ell$. Since $2^{\max(0,u)}\le1+2^u$, the two same-label tests and the different-label test are
\[
 f_0-z,\qquad f_0-th+t\eta+aS_t-z,\qquad w/2-\ell_4+\eta/2+aP_{1/2}-y-z .
\]
Each is compared with $x/2+\beta$, together with the second product and the signed term $w-k$. For the same-direction case the rectangular phase test has padded margin $2+J-y-2w-\sigma>0$, obtained by restricting to the prescribed incoming source bits. Only $g\le(w+x)/2$ needs this estimate. Above it use direct lookup.

\step{Large exchanges.}
A visible tag of rate $k$ consists of family and individual labels of rates $k-h,h$. In a word of $m$ targets and $S+f$ sources, first permute the targets and $S$ designated sources by the individual permutation, then the entire word by the family permutation. All other bits are invariant. The product has $L_2=1-x-\eta-m$, $W_2=w-\eta+k$ and $B_2=1+J-w+\eta-k+m$. Use a common phase for a group and tag. Within a family use separate ordered pairs. Between different families fix the donor tag and the receiving family, keeping all its individual labels together. The numbers of problems have rates $k+h,2k-h$ respectively. In the first case take $r_0=D_0=0$, in the second $r_0=h,D_0=S$, and $U=k$ in both.

Let $P$ denote the receiving target positions or, for a family, their common containing set of size $m+S$. If $\sigma$ donor target positions lie outside $P$, fix the $\sigma+D_0$ donor source positions inside $P$. Delete the outgoing $\sigma$ donor target bits from the common row, leaving them free in each donor list. Now for each receiving tag the group is determined by the retained row and fixed bits. It need not determine them back. This is precisely the rectangle description of Section~\ref{recursive}.

For a fixed pair let $s'$ be its full individual exchange, $\sigma\le s'\le m$. Split phase tests further by the values of all $s'$ departing donor bits. The remaining group map is injective, so distinct tags give a matching of phase variables. There are at most $N^{1-x-\eta-s'}$ edges in this slice. Each carries at most $N^{1+J-k-\sigma-D_0+\eta}$ terms. The highest frequency loss $w-x$ leaves margin at least $1-2w-m>0$. Summing slices and receiving labels gives signed rate $F_0-w-x-\sigma-D_0$ per rectangle. For the terminal reached after the same-direction product the histogram is computed with the full distinct union of the already fixed demands, and the new point phases are independent of this histogram. This gives the terminal bounds with $X=x+r_0$. 

Within a family use $\chi_t(m,S)$. Between families the score is at least
\[
 E(f,m+S)-m\log(1+2^{-t}u)-(f+S)\log(1+u)+f\log u .
\]
Indeed, conditional on all individual permutations, the forbidden receiving set of size $f$ and the donor target set are independent uniform sets. Extract the coefficient of degree $f$. Thus the inner permutations can be fixed first and the outer ones second. The tables without a family use one permutation per tag and $\chi_t(m,f)$. The prescribed saving is $(w+x+r_0)/2-\max_j(c_j-t_jg)$. For summation use
\[
 N^{\max_j(c_j-t_jg)}\le\sum_j N^{c_j-t_j\eta}2^{-t_j\sigma\log N}.
\]
Multiply each term by its actual problem count and its baseline $N^{H-k+r_0}$. In particular the penalties after summing are $h$ and $k$, respectively. This proves the averaging rule for large exchanges.

\step{Continuous parameters.}
Every vertex specifies actual dimensions. First interpolate the two degree endpoints by placing the prescribed number of blocks of each kind on the same true labels. Local projections from those labels are independent in the different blocks. The rank and orbit tests apply to the concatenated maps. In particular the external ordinal rate is the sum of the local projection rates minus the one true kernel rate. A dense endpoint implements its incidence tensor by zero filling. A product of the two endpoint tensors computes the intermediate tensor with the weighted sum of the two prices. The same argument works across exchange vertices. The degree fractions are conditional fractions of the corresponding endpoint intervals. At an intermediate value split the actual bit length among the corners with these weights. Independent middle and output wires concatenate. Linear tests then extend by averaging. For a dense product one may equally use convexity of its upper price under tensor products, or directly check the interpolated formula. Where a maximum of lines is used, subdivide at their intersections. In these tables one line dominates at both ends of each subinterval and hence throughout it. The data include the terminal grids and the endpoints for the degree tests.

\subsubsection{One schedule for every population}
Use the fifteen families in the certificate, each on its specified exchange interval. Split at every retained knot of that family and interpolate adjacent endpoints. The saving is $x/2+\beta(x)$. Each order satisfies $cw<p$. The endpoint checks include the complete products, all reads and the inverse lists. For $x\ge.3116$, index all completions at each $(u,i)$ by their full residual $d$. For each compatible $(u,i,j)$, query $T_{ij}-B_{uj}$ once. Across the $N^x$ rectangles this has rate
\[
 x+(1-x)+(1-\nu-x)+(1+J)=H-x,
\]
including index preparation. Returned records are charged separately to $3+\kappa-p$. Thus $\beta=x/2$ on this tail, and the two moment powers make the saving nondecreasing.

Among these costs the primary product is largest. Its rate $2.854285$ is strictly below $\sigma=\sigI$. Appendix~\ref{arith} gives the numerical checks.

\begin{proof}[Conclusion of Theorem~\ref{listing}]
Sum over the logarithmically many exchange lengths and the six populations. All correction levels have constant depth. Complete coefficient arrays, deterministic choices and inverse lists satisfy the preceding bounds. The cancellation identity and Lemma~\ref{bucket} therefore recover every name in a single chart at rate $\sigma$. For simultaneous charts Appendix~\ref{multi} provides the measured placement and inverse, with all costs strictly below $\tau=\sigR$. The same cancellation and recovery argument proves its correctness.
\end{proof}

\section{Spectral estimates for the incidence tensor}\label{geo}
We prove the price bounds used in \eqref{price}. For the primary product we bound the variance of a weighted barycenter by a polynomial inequality. The same polynomial test certifies the smaller products. Equation tags in each calculation are local.

\subsection{Prices in tangent cones}
We use spectral duality and the metric realization in \cite[Theorems 2.15 and 3.15(1), Lemmas 3.1, 3.2, 3.5--3.7 and 3.9]{Zhou}. The logarithm of asymptotic rank is the maximum of additive logarithmic prices monotone under tensor restriction. At a normalized price the three legs correspond to sites $A,B,C$ in a complete CAT(0) space. A bit shared by sites $S$ costs $h(S)$, with $h(A,B,C)=1$. This cost vanishes at a singleton, equals distance on pairs and is at most half the perimeter on triples. It is monotone, submodular on intersecting sets and convex under simultaneous geodesic interpolation. We can choose an auxiliary site separately at each price and contract its leg by a linear functional, by restriction. For the distance matrix $D$ of a placement, normalization at its own price gives copositivity
\[
  h(S)\,\mathbf J-2D\in\mathrm{COP},\qquad
  h(S)\ge2\sum_{i,j}\pi_i\pi_j D_{ij}
  \quad(\pi_i\ge0,\ \textstyle\sum_i\pi_i=1).
\]
Here $\mathbf J$ has all entries one. At zero diameter the assertion is immediate.

We use first variation and the completed space of directions as in \cite[Proposition II.2.4, Corollary II.3.6 and Theorem II.3.19]{BH}. Moving one site changes the price by at most the distance moved, by submodularity with the old and new pair. Adjoining a point of the closed convex hull preserves price since the sublevel set for that site is closed, convex and contains the original sites. At a common origin, geodesic germs $X_i(t)$ inherit the price
\[
 h_0(v_1,\ldots,v_k)=\lim_{t\downarrow0} t^{-1}h(X_1(t),\ldots,X_k(t)).
\]
Convexity gives the limit and the Lipschitz bound extends it to the completed tangent cone. Pair costs are cone distances, and the set inequalities and copositivity pass to the limit, using the same germs for shared points. In particular taking logarithms cannot increase price.

For simultaneous convexity, approximate a fraction-$\lambda$ interpolant of tangent vectors by a germ $Z$. Its squared distance at time $t$ from the interpolant between $X(t)$ and $Y(t)$, divided by $t^2$, is at most
\[
 \frac{(1-\lambda)d(Z(t),X(t))^2+\lambda d(Z(t),Y(t))^2-
 \lambda(1-\lambda)d(X(t),Y(t))^2}{t^2}.
\]
The limiting bound tends to zero as the tangent approximation improves. Apply the Lipschitz estimate to each site. This argument can be iterated. Two tangent rays lie in a convex Euclidean sector or a line, by coning the shortest arc in the completed direction space when the angle is less than $\pi$.

\step{Flat triangles.}
For a polytope write $h$ for the price of its vertices. A triangle in a convex Euclidean region has price at least half its perimeter. Take logarithms at a relative interior point of its convex hull. The tangent contains its affine span as a Euclidean flat, with distances preserved and price no larger. In this flat the homogeneous price depends only on the convex hull. It is translation invariant: interpolate the set dilated by $1/(1-t)$ with the singleton $v/t$, then reverse the translation. Indexing two vertex lists by all pairs proves subadditivity under Minkowski addition.

Adding a segment $[0,v]$ increases the price by exactly $|v|$. Subadditivity gives the upper bound. For the reverse bound let $K_j=K+[0,jv]$. The two sets $K_j$ and $K+[jv,(j+1)v]$ have a common translate of $K$. Adjoin the vertices of the common translate to both finite vertex sets. Intersecting submodularity then bounds $h(K_{j+1})-h(K_j)$ by $h(K+[0,v])-h(K)$. Since $K_j$ contains points at distance $j|v|$, division by $j$ and passage to the limit give the lower bound. The difference body of a triangle is the sum of its three directed edge segments. Its price is therefore the perimeter. Subadditivity and the half-perimeter upper bounds for the triangle and its reflection force equality. Returning to the original region proves the claim.

\subsection{The two-dimensional domain}
Write $X_0=A,X_1=C,X_2=B$ so that the side order is the one in \eqref{price}. At every spectral point put $a=d(A,C)$, $b=d(A,B)$, $c=d(B,C)$. If $a+b\le1$, the dense bound is at most $1+\max(L,W)$. Otherwise copositivity gives
\[
 c\le a+b-2ab+2\sqrt{ab(1-a)(1-b)} .
\]
At equality $\mathbf J-2D$ is the Gram matrix of $(1,0)$ and $(1-2u,\pm2\sqrt{u(1-u)})$ for $u=a,b$ with opposite signs. In the interior they have a nonnegative dependence since $a+b\ge1$. Testing that dependence excludes every larger $c$. At $a=1$ or $b=1$ perturb the equal masses on the antipodal pair by a small third mass. The other two sides then sum to at most one. The boundary follows from the pair-area bounds. Use the enlarged upper sides on the open triangle,
\[
 z_i>0,\quad \sum_i z_i=1,\qquad s_i=\frac{z_i(1-z_i)}{\prod_j(1-z_j)} .
\]
Indeed the upper sides are $\sin^2\theta_i$ with $\sum\theta_i=\pi$ and $\theta_i\in(0,\pi/2)$. Put $z_i=1-2\sin(2\theta_i)/\sum_j\sin(2\theta_j)$. The triangle of angles $\pi-2\theta_i$ proves positivity and the cosine rule gives the formula. Every price test below uses upper sides only where monotonicity has been proved or where the actual distance deficit is retained explicitly.

For target price $P_*$ use $b_*=(1,W-P',L-Q')$, $g_*=(T,Q',P')$ from \eqref{price}. Given positive barycentric weights $m_i$ of sum one, let $R^2$ be the weighted sum of squared distances to their barycenter and $F_*=\sum g_{*i}^2/m_i$. The second option of \eqref{price} is at most $b_*\cdot s+\sqrt{F_*R^2}$. Thus for any bound $V$ on $R^2$ the permitted loss in the search for a violation is $V-(P_*-b_*\cdot s)^2/F_*$. Symbols $P,b,g$ below can denote these three price inputs. The variance bound below supplies a polynomial upper test, with an independently chosen positive mass vector on each region.

\subsection{One projection for all chord estimates}\label{chord}
Write $\langle v,z\rangle=(|v|^2+|z|^2-d(v,z)^2)/2$ in a tangent cone. In a flat sector this is the usual inner~product.

Take positive masses \(m_i\) summing to one and let \(O\) minimize \(\sum m_i d(O,X_i)^2\). Existence and uniqueness follow by completeness and the CAT(0) midpoint inequality. Projection gives membership in the closed convex hull. In the tangent cone at \(O\) denote the origin by \(o\) and the three logarithms by \(v_i\). Thus \(h(\{o,v_0,v_1,v_2\})\le1\). Use complementary indices \(\{i,j,k\}=\{0,1,2\}\), let \(r_i=|v_i|\), \(d_k=d(v_i,v_j)\), and define the array \[
 G_{ij}=\frac12(r_i^2+r_j^2-d_k^2),\quad G_{ii}=r_i^2,\qquad D_i=-(Gm)_i.
\] No positive semidefiniteness of this first Gram array is assumed. First variation gives \(\sum m_i\langle v_i,z\rangle\le0\) for every cone vector \(z\), with the usual metric inner product, and \(D_i\ge0\).

Fix $w_i,w_j>0$. There exist $0\le p\le d_j$ and $0\le q\le d_i$ with $p+q+d_k\le2$ and
\[
 w_i p^2+w_j q^2\ge w_i(d_j^2-2D_i/m_k)+w_j(d_i^2-2D_j/m_k).\tag*{(B.1)}
\]
Let $P$ be the weighted mean of $v_i,v_j$ in their Euclidean sector. First take an interior differentiability point of $d(P,v_k)^2$ along a nonconstant chord. In the tangent cone at $P$ the endpoint logarithms are opposite. First variation makes their unit inner products with the third logarithm opposite as well. The third direction therefore makes supplementary angles with them. The two shortest direction arcs through it form a minimizing arc of length $\pi$; coning this arc gives a flat half-plane containing the three logarithms. The collinear and zero cases use a line. Their triangle has price at most one, hence perimeter at most two. Its base remains $d_k$ and its other sides can only shorten.

Put $W=w_i+w_j$. The endpoint logarithms have weighted mean zero, so the variance identity gives
\[
\begin{aligned}
w_i p^2+w_j q^2
 &=w_i d(P,v_i)^2+w_j d(P,v_j)^2+W d(P,v_k)^2\\
 &=w_i r_i^2+w_j r_j^2+W r_k^2-2W\langle v_k,P\rangle.
\end{aligned}
\]
First variation at $O$ bounds $m_k\langle v_k,P\rangle$ above by $-\sum_{a=i,j}m_a\langle v_a,P\rangle$. Expanding these two inner products inside their sector proves (B.1). Differentiability holds almost everywhere on the chord; approximate any prescribed weight ratio and take a convergent subsequence of $(p,q)$. For a constant chord take $p=d_j,q=d_i$; these equal lengths are at most one. The lower bound follows from $D_i,D_j\ge0$.

\step{The variance bound.}

Use upper sides \(s_k\) for the original distances, \(0<s_k\le1\), and write \[
 \epsilon=\sum s_i-2>0,\quad t_i=2s_i-\epsilon,\quad
 E_i=s_i^2-d_i^2,\quad
 c_i=m_i/t_i,\quad \beta_i=\tfrac12\sum c_l-c_i.
\] In particular \(\epsilon\le\min s_i\) and \(E_i\ge0\). Put \[
 \Psi=\tfrac14 t_0t_1t_2((\textstyle\sum c_l)^2-2\textstyle\sum c_l^2),
 \qquad V=\sum_{\rm cyc}m_i m_j s_k^2-\epsilon\Psi.
\] For \(w_i=t_i,w_j=t_j\) the usual chord inequality (B.1) gives \[
 \lambda_k=t_iD_i+t_jD_j-\tfrac12 m_k t_i t_j
             (\epsilon-\textstyle\sum_l E_l/t_l)\ \ge\ 0.        \tag*{(B.2)}
\] Indeed \(p\le s_j,q\le s_i,p+q\le2-d_k\). Set \(\ell=s_k-d_k\). For \(\ell\le\epsilon\), the maximum of \(t_ip^2+t_jq^2\) on this polygon occurs at a corner where one of \(s_j,s_i\) has been cut by \(\epsilon-\ell\). The deficit from \(t_is_j^2+t_js_i^2\) is at least \(t_it_j(\epsilon-E_k/t_k)\) since \(E_k=\ell(2s_k-\ell)\ge t_k\ell\). For \(\ell\ge\epsilon\) this last deficit bound is nonpositive by monotonicity of \(E_k\) in \(\ell\). Substitution in (B.1) proves (B.2).

Write \(R^2=\sum m_i r_i^2\). Expansion gives \(R^2=\sum_{\rm cyc}m_i m_j(s_k^2-E_k)-\sum m_iD_i\). Using \(\beta_i+\beta_j=c_k\) and \(m_i m_j t_k-\Psi=t_0t_1t_2\beta_k^2\) gives the exact identity \[
 \Lambda=V-R^2=\sum_{k=0}^2(a_kE_k+\beta_k\lambda_k),\qquad a_k=t_i t_j\beta_k^2. \tag*{(B.3)}
\] In particular \(R^2\le V\) for \(\beta\ge0\). It also holds if \(c_k>c_i+c_j\). Use multipliers \(0,c_j,c_i\) on (B.2) indexed by \(k,i,j\) respectively. Their left sum is at most \(\sum m_iD_i\) before subtracting the common term. The coefficient on that term is \(m_i m_j t_k\), least of the three products and at least \(\Psi\). Expand in the \(E_l\) first, so the three \(E_l\) coefficients in the resulting upper bound for \(R^2\) are all nonpositive. This proves the bound in every case. 

\step{One polynomial test for every product.}
The preceding variance bound gives $w\cdot r\le\sqrt{V\sum_iw_i^2/m_i}$ for all nonnegative $w$. For the price in \eqref{price} use $b=b_*$, $w=g_*$ and require $b_i\ge0$. If the column rate is $C>0$, first divide all axis and incidence rates and the proposed price by $C$, and multiply the resulting bound back by $C$.

Use homogeneous coordinates $z_i\ge0$, and put
\[
\begin{gathered}
Z=z_0+z_1+z_2,\quad \Delta=\prod_i(Z-z_i),\quad
S_i=Zz_i(Z-z_i),\quad E=2z_0z_1z_2,\\
R_i=Z(Z-z_i)-z_jz_k,\quad R=R_0R_1R_2,\quad
T_i=2S_i-E=2z_iR_i .
\end{gathered}
\]
Thus $s_i=S_i/\Delta$. The expression for $V$ simplifies to
\[
4R\Delta^2V=
 R\sum_{\{i,j,k\}}m_jm_k(T_i^2+E^2)
 +\sum_i m_i^2z_jz_kT_jT_kR_jR_k=:Q_m.\tag*{(B.4)}
\]
In each sum $j,k$ are the other indices. This identity follows by substituting $t_i=T_i/\Delta$ and $\epsilon=E/\Delta$ in the variance formula. For a proposed price $P$, set $J=P\Delta-b\cdot S$ and $F=\sum_iw_i^2/m_i$. It suffices to certify, on each region, either the dense bound or the following pair of polynomial inequalities:
\[
P\Delta-S_0-WS_1-LS_2\ge0,
\qquad\text{or}\qquad
J\ge0\ \text{ and }\ 4RJ^2-FQ_m\ge0 .\tag*{(B.5)}
\]
The last polynomial has degree twelve. All cleared factors are positive in the open simplex; boundary values follow by continuity and the pair-area bounds.

Normalize each supplied mass triple to sum one. Substitute the affine coordinates of a subtriangle into these homogeneous polynomials. Nonnegative coefficients prove the inequality throughout that triangle. Start with the whole simplex; when no supplied positive rational mass vector succeeds, bisect a longest edge and retain both closed children. This one test certifies the primary and every restricted product. The primary bound uses 399 leaves of depth at most 21. All arithmetic is rational.

\clearpage

\section{Reporting ordered intersections with separated forms}\label{marks}

\begin{center}\footnotesize
\begin{tabular}{@{}lrrrrrrrl@{}}
\toprule
Use & $E$ & $r$ & $u$ & $s$ & $B$ & $\ell$ & $G$ & $(R_1,h_1,R_2,h_2)$\\\midrule
Full & .100 & .203 & 0 & .055 & 1 & .406 & .064 & 8501,1193,6581,2716\\
Full & .095 & .203 & 0 & .057 & .993 & .403 & .0605 & 8440,1200,6636,2710\\
$.036$--$.060$ & .036 & .201 & .048 & .072 & .960 & .390 & .016 & 8235,1241,6897,2683\\
$.060$--$.080$ & .060 & .201 & .028 & .068 & .960 & .390 & .038 & 8235,1241,6897,2683\\
$.080$--$.095$ & .080 & .201 & .0138 & .065 & .974 & .394 & .050 & 8297,1231,6788,2696\\
\bottomrule
\end{tabular}
\end{center}

Here $E$ is the rate of the measurements used, $r$ the reference rate, $u$ the reduction in the number of pieces, and $G$ the stopping threshold. Write $\Delta(l,w,c)=\M(l,w,c)-l-c$ for the rectangular excess.
For the two masks put $m_i=12000-R_i$, $\chi_1=h_1/m_1$, $\chi_2=\ell h_2/m_2$. Their tests are
\[
 \sum_{j=0}^{m_i}\binom{R_i}j\binom{m_i}j 2^{-t_i j}<
 2^{-h_i}\binom{12000}{R_i},\qquad(t_1,t_2)=(1/2,1).
\]
For odd $j$ use $\ceil{\sqrt{2^{79}}}/2^{40}$ for $1/\sqrt2$ from above. The principal rates after the initial pilot are
\[
\begin{gathered}
 3-s-E-u+\max\{\Delta(1,2r+E,1),\Delta(B,2r+s+E,1)\},\\
 3-r+s-u,\qquad 3-r/2+s-u-(1+r-B)\chi_1-G/2,\qquad 3-r-G .
\end{gathered}
\]
The setup and decoding terms are derived below. Taking the maximum with $1+r+\M(1,3r,3r-E)$ in the full rows, or $2+y$ in the other rows, proves the stated bounds.

\subsection{Centering each bit of a comparison}
Use local parameters $x=r$, $y=3x$, $e=E$, $g_0=G$ from Proposition~\ref{rich}. Write $F$ for $\M$ and $\Delta$ for its excess over the two outer axes. In the full rows put $M=\floor{n^e}$. For the exceptional rows start with the reference set constructed in that proposition. We first prove the full-row pilot bound.

\step{Tagged comparisons.}
Use the total order of the \(n\) genuine scores \((A_{ig}+B_{gj},g)\) at cell \(o=(i,j)\). A group has \(d=2h\) names, where \(h=\lceil n^y\rceil\). Temporary distinct end sentinels are permitted. For a fixed threshold name \(p\) of this group and each label \(g\), let \(C_g(o)\) indicate that \(g\) is at or before \(p\) in the group's native order at \(o\). A sentinel comparison or \(g=p\) is a constant. For other genuine pairs, jointly sort the \(n\) tagged differences \(A_{ig}-A_{ip}\) and the \(n\) differences \(B_{pj}-B_{gj}\). A source ties ahead of a destination exactly when \(g<p\). Compare differences by cross-addition. The distinct joined positions have \(m=O(\log n)\) bits.

At depth \(s\), the directions of the two bits give gates \(I_{gs}(i),J_{gs}(j)\) for source zero and destination one. Let \(x_{gs}(i),y_{gs}(j)\) be the two strict prefixes padded on the right with zeros to a common binary length \(m\). At the first differing bit exactly one such gated equality contributes to a true comparison. Thus \[
 C_g(o)=\sum_s I_{gs}(i)J_{gs}(j)[x_{gs}(i)=y_{gs}(j)] .
\] An always true constant uses one term with both gates one and both prefixes zero. Define the unfiltered mismatch weight at a depth by \[
 D^0_{gs}(o)= I_{gs}(i)J_{gs}(j)\sum_{\lambda=1}^m
      [x_{gs,\lambda}(i)\ne y_{gs,\lambda}(j)].
\] It is nonnegative, is zero on matched prefixes, and dominates the contribution of any gated unequal prefix erroneously retained. It is a sum of \(2m\) endpoint products by separating the two mismatched orientations. Put \(L=(m+1)^2\), so \(\sum_s D^0_{gs}(o)\le L\).

\step{Finite bit choices with computable means.}
A label \(g\) will have a binary linear map \(H_{g,t}\) with \(t\) output bits, initially none. The same map is used at all depths in this fixed label and threshold. Put \[
 D_t(o)=\sum_{g,s}D^0_{gs}(o)[H_{g,t}x_{gs}(i)=H_{g,t}y_{gs}(j)].
\] Set \(T=\lceil\log_2(n^x(\log(2n))^6)\rceil\) and \(B=2^T\). We construct all \(T\) bits. For small inputs use direct search.

Take a power-of-two field of size \(Q\) between \(2m(T+1)\) and \(4m(T+1)\). For each \(v=(z,a)\) in its Cartesian square use the binary linear form \[
  \ell_v(x)=\operatorname{Tr}\left(a\sum_{r=0}^{m-1} x_{r+1} z^r\right)
\] with the trace to the binary field. The multiset \(\mathcal V\) has polylogarithmic size. For \(x\ne y\), the average~over~\(v\)~of \[
  \chi_v(x,y)=(-1)^{\ell_v(x)}(-1)^{\ell_v(y)}
\] is the proportion of roots of a nonzero polynomial of degree at most \(m-1\). This follows by summing the additive character over \(a\) first. Denote that exact average by \(\mu(x,y)\), so \(0\le\mu(x,y)\le\delta=1/(T+1)\) on unequal inputs. For equal inputs \(\mu=1\), which never matters for a mismatch witness. The field can be built by exhaustive irreducibility testing at this small size.

Center the sign by setting \[
   Z_v(x,y)=\chi_v(x,y)-\mu(x,y).
\] Its mean over this exact multiset is zero pointwise, its magnitude is at most two, and it is a sum of \(1+|\mathcal V|\) separable signed endpoint products. The computation uses this explicit expansion of \(\mu\). It need not evaluate \(\mu\) on all physical cells.

\step{One simultaneous bit with controlled centered error.}
Freeze all prior bits. Temporarily choose \(v_g\) independently and uniformly from \(\mathcal V\), separately for each label. Append \(\ell_{v_g}\) to that label's hash. The equality test at this bit is \((1+\chi_{v_g})/2\). The pointwise inequality \[
 D_{t+1}(o) \le \frac{1+\delta}{2} D_t(o)+\frac12 R_t(o),\qquad
 R_t(o)=\sum_{g,s}D^0_{gs}(o)[H_{g,t}x=H_{g,t}y] Z_{v_g}(x,y)
\] uses nonnegativity of the surviving witness weights. Here and below \(x,y\) in a summand denote its actual two padded prefixes.

For every \(u\in\mathbb F_2^t\) put \[
 F_{g,v,u}(o)=\sum_s D^0_{gs}(o)
 (-1)^{u\cdot H_{g,t}x}(-1)^{u\cdot H_{g,t}y} Z_v(x,y).
\] By binary character orthogonality \(R_t=2^{-t}\sum_u\sum_g F_{g,v_g,u}\). This identity holds for arbitrary and different old hashes at different labels. Jensen's inequality implies \[
 \sum_o R_t(o)^2\le
 Q_t((v_g)_g):=2^{-t}\sum_{u,o}\left(\sum_g F_{g,v_g,u}(o)\right)^2.
\] Conditional on every prior decision, the random variable \(F_{g,v_g,u}(o)\) has exact mean zero. For \(g\ne g'\), independence of \(v_g,v_{g'}\) therefore annihilates the entire off-diagonal expectation. Terms at different depths within one label need no independence. Since \(|F_{g,v,u}|\le 2L\), \[
   \mathbb E Q_t\le 4 n^2 d L^2 .
\]

\step{Physical deterministic choice.}
Each \(F_{g,v,u}\) has \(\operatorname{polylog}(n)\) separable terms, say \(f_{g,v,u,r}(i) f'_{g,v,u,r}(j)\). For each fixed \(u\) form the two complete endpoint matrices, with short rows indexed by all \((g,v,r)\) and physical column length \(n\). Multiply each by its transpose to obtain both complete Grams. For every \((g,v),(g',v')\), sum the entrywise products of their two Gram subblocks over \(r,r'\). The result is exactly \(\sum_o F_{g,v,u}(o)F_{g',v',u}(o)\). Accumulating all \(u\) produces the full pair-cost table defining \(Q_t\).

Now fix each label in order by minimizing the conditional expectation of \(Q_t\) over its finite options. For a proposed option use its diagonal cost, its interaction with earlier fixed choices, and its average interaction with each later unfixed label. All later interactions independent of this choice can be omitted in the comparison. A common probability denominator of \(|\mathcal V|^2\) suffices. Directly evaluating these terms for all labels costs \(\widetilde O(d^2)\) after the pair table has been built. The chosen deterministic row list gives \(Q_t\le4n^2dL^2\). There is no enumeration of the exponentially many joint choices.

\step{Final mismatch mass.}
Put \(\lambda=(1+\delta)/2\). Iterating the pointwise inequality and taking absolute values of its error terms yields \[
 D_T(o)\le \lambda^T d L + e_p(o),\qquad
 e_p(o)=\tfrac12\sum_{t=0}^{T-1}\lambda^{T-1-t}|R_t(o)|.
\] Here \(\lambda^T\le \exp(1)/B\). By the triangle inequality in the unnormalized Euclidean norm on the cells and \(\lambda\le3/4\), \[
  \sum_o e_p(o)^2\le 16n^2 d L^2.
\] The errors are analysis quantities. They are never materialized. The construction can be repeated independently at every true threshold \(p\) in every group.

\step{One signed halving.}
For the final hashes let \(A_{p,g}(o)\) count all direction-gated depth terms passing hashed prefix equality. Then \[
  0\le A_{p,g}-C_g,\qquad \sum_g(A_{p,g}-C_g)\le D_T(o).
\] For each final Walsh character \(u\), replace the hashed equality by its pair of signs in the definition of \(A\), giving \(G_{p,g,u}\). Each \(G\) has magnitude at most \(m+1\), including constant cases. Its average over \(u\) is \(A\). Compute the Gram for \[
   Q(\varepsilon)=\frac1B\sum_{p,u,o}\left(\sum_g\varepsilon_g G_{p,g,u}(o)\right)^2
\] using the same two complete endpoint products and contraction. Choose one sign per label greedily so that its off-diagonal contribution with the previously assigned signs is nonpositive. Thus \[
 Q(\varepsilon)\le \operatorname{tr}Q\le n^2d^2(m+1)^2.
\] The trace denotes that of the coefficient matrix. Retain the smaller sign class and discard the other. Each class has centered weight either \(\varepsilon_g/2\) or \(-\varepsilon_g/2\). At true threshold \(p\) of group rank \(r\), its real prefix error \(E_o(r)=X_o(r)-r/2\), where \(X\) is its retained prefix count, satisfies \[
 |E_o(r)|\le D_*+a_{p,o},\quad
 D_* = \exp(1)dL/(2B),\quad
 a_{p,o}=\frac12\left(e_p(o)+
    \sqrt{B^{-1}\sum_u(\sum_g\varepsilon_g G_{p,g,u}(o))^2}\right).
\] In particular \(\sum_{p,o}a_{p,o}^2=\widetilde O(n^2d^2)\).

Writing \(z_o=\max_{0\le r\le d}|E_o(r)|\), note that successive errors differ by exactly \(1/2\) in absolute value, and \(E_o(0)=0\). If \(z_o>4D_*\), at least \(z_o\) positive integer ranks at and immediately before a maximizing rank have absolute error at least \(z_o/2\). Each of them forces \(a_{p,o}\ge z_o/4\). Thus \[
 z_o\le4D_*+\left(16\sum_p a_{p,o}^2\right)^{1/3}.
\] This applies to all actual prefixes, including prefixes ending at a rank whose label disappears later.

\subsection{Choosing the reference set}
In the halving notation of \eqref{tel}, take $H\asymp n^y$ with $y=3x$ and $B$ of order $n^x$ in the hash calculation. The discrepancy floor per group is $\Oh(H/B)$ and the remaining term has normalized third norm $\Oh(H^{2/3})$ by the last display and the trace bound. Multiplication by $\Oh(n/H)$ in \eqref{tel} gives $\Oh(n^{1-x})$ in third norm. This also covers smaller final groups by padding.
For each halving group, each threshold is a genuine member or sentinel, and the rank comparisons are represented by tagged joined positions of the two lists of row and column differences. At each first-difference bit the higher-prefix equality is hashed. The mismatch majorant is a direction-gated Hamming weight. Center each new binary character by its exact mean over the trace-polynomial family. Independent choices per label then kill off-diagonal pair terms in the expected quadratic error. Averaging over all previous Walsh characters gives the upper bound by Jensen's inequality proved above. Its deterministic implementation takes the two complete endpoint Grams at every old character and greedily chooses each next hash form from the exact pair table. Apply the same quadratic argument to the halving signs with all thresholds. After removing the uniform \(O(n^{1-x})\) discrepancy floor, a maximum prefix discrepancy of magnitude \(z\) persists at at least \(z\) nearby ranks at half that height. The cubic error bound gives a final genuine list of \(O(n^y)\) names. At each cell the simultaneous normalized absolute error in converting list ranks to original ranks is bounded by \(O(n^{1-x})+U_{ij}\), with \[
                \sum_{i,j} U_{ij}^3=\widetilde O(n^{5-y}).
\] Here a list count is converted by multiplying by the power of two for the number of halvings. The pilot's order comparisons are made directly on the original reals. Use the markers for the Gram matrix.

Sort the final list in every output cell. Greedily hit the first \(\Theta(n^{y-x})\) names when that many survive, adding an arbitrary genuine original name as fallback. If fewer survive no hit is needed for the rank bound. A choice covering an \(\Omega(n^{-x})\) fraction of the unhit lists is available by averaging, and explicit incidences implement the covering. At each cell take a best true score via the selected labels. Its original strict predecessor count is at most \(O(n^{1-x})+U_{ij}\). Summing and applying Hölder's inequality gives \(\widetilde O(n^{3-x})\), since \(y=3x\).

The total number of endpoint Gram pairs is \(\widetilde O(n^{1+x})\). All factors of a Gram have short integer representations after the explicit common polylogarithmic denominator of the centered-bit construction is cleared. For each ordinary product with axes \((y,1,y)\), fold the right free axis in groups of \(M\) by the markers. Multiply once on the complete folded dimensions and decode \textbf{every} original integer Gram entry. For possibly signed coefficients bounded by \(n^{50}\), test by half-integer multiples of the current marker with the known positive output multiplier and clear the factor two. The smaller tail is less than half that multiplier times the current marker. Subtractions again use only the original measurements with short integer multipliers. Both endpoint Grams are decoded before the two tables are contracted. All decisions therefore reproduce the centered-bit construction exactly. With \(y=3x\) the paid terms are \[
             1+x+F(1,y,y-e),\quad
             2+x+y,\quad 1+x+2y,\quad 2+y .
\] These include all pair preparation, sorting, complete inputs and integer decisions. No dependence is required between different Walsh characters.

Assign each cell \((i,j)\) one of its best selected genuine labels \(h\). For each \(h,j\), make a column of the actual rows assigned that owner. Split the column into disjoint subsets of size at most \(\lceil n^{1-x}\rceil\). These membership lists have total size \(n^2\), and their number is \(\widetilde O(n^{1+x})\). Batch each owner's columns separately into pieces of at most \(n\) columns. The resulting number of pieces is \(\widetilde O(n^x)\), including one possible incomplete batch per owner.

For an owner \(h\) and original challenger \(k\), order all \(i\) by increasing \[
                              A_{ik}-A_{ih}.
\] In a column inherited from \(j\) ask for the strict prefix below \(B_{hj}-B_{kj}\). Ties of rows are resolved by identifier, and strict cuts are found by comparisons. These sorts and endpoint lists take \(\widetilde O(n^{2+x})\). The total number of strict hits is \(\widetilde O(n^{3-x})\).

\subsection{Balanced classes}
\step{Balanced masks and degree bands.}
We partition these genuine prefixes as follows. For precision, the original edges are sharded by owner at size \(n^{2-x}\) and their endpoint stars cloned at degree \(n^{1-x}\). The preceding column lists are one implementation of the destination split. In each resulting part an order interleaves source and destination clones at their actual prefix cuts. Split the prefix predicate by the unique most significant differing position, with its source and destination bit gates. The earlier-prefix alphabet has balanced source class sizes by using distinct binary ranks.

For alphabets longer than \(x\) in rate, choose a surjective binary linear map to \(x\) bits in rate. At each row of this map the Hamming mismatch witness over the gated, previously matched pairs is computed on all ownership edges by complete products over the new class and challenger. The character family constructed at the start of this appendix has polylogarithmic size and mean collision at most \((1+1/(1+\log_2 t))/2\) for a nonzero difference, where \(t\) is the desired power-of-two alphabet. Every trial already in the row span leaves the witness unchanged. Minimizing over remaining trials achieves the mean bound. A trial outside that span exists by applying the collision estimate to a nonzero input orthogonal to the span. After all rows the original true hits persist and the total added mass is \(\widetilde O(n^{3-x})\). The surjectivity preserves the source size caps.

At this bit let the mass of an edge be its exact count of gated matches across challengers. Split each destination's edges a second time, at total mass \(2\lceil n^{1-x}\rceil^2\). Each edge contributes at most \(n\), so every completed list before the last has mass at least \(\lceil n^{1-x}\rceil^2\). Rebatch the sublists within their old part into groups of at most \(n\) ordinals, retaining the old ranks, hashes and source side. The number of ordinals is \(\widetilde O(n^{1+x})\), giving \(\widetilde O(n^x)\) pieces. Both direction degrees remain at most \(\widetilde O(n^{1-x})\).

For each ordinal \(v\) compute the full table of intersections of its ownership set with every gated source class of every challenger by ordinary products. The requested degrees have sum at most \(\widetilde O(n^{2-2x})\) over challengers. Put them in bands of upper size \(n^{1-x-z}\), \(0\le z\le x\), including the low tail at \(x\). The number at this band is at most \(\widetilde O(n^{1-x+z})\). Coarsen the class alphabet to the lesser of its own rate and \(z\), denoting that rate by \(r\). For a nontrivial coarsening the same balanced hash construction on the stored count table, with the Hamming weight against the requested old label, gives added mean \(\widetilde O(n^{1-x-z})\) on the currently unresolved requests. Keep those below a sufficiently large multiple of this bound including the fixed logarithms, and repeat on the others. Each pass accepts at least half, with a request assigned once. The complete rate of this front is bounded by \[
                          x+F(1+x,1,1).
\] It includes forward counts and all full transposed products. Each later hash trial scans just the stored table, of size \(\widetilde O(n^{2+x})\) per piece.

For each shape set \[
     0\le r\le z\le x,\quad d=z-r,\quad j=1-x+z,
     \quad q=1-x-z,\quad u=x+z.
\] There are \(\widetilde O(n^x)\) pieces at any fixed shape. A shape includes the genuine bit tests, bands and assigned hash choices.

\begin{itemize}
\tightlist
\item
  There are at most \(n^{1+r}\) targets \(a\), \(n\) source names \(i\) and \(n\) numerical ordinals \(v\). A target selects a set \(I_a\) of at most \(n^{1-r}\) sources. Any source belongs to at most \(n\) targets.
\item
  The predicates \(N_v\) have both forward and reverse degrees at most \(n^{1-x}\). Their total incidence over all pieces is at most \(\widetilde O(n^2)\). This keeps the true shard-edge mass even when copied for several bit depths, degree bands and successful rounds.
\item
  A target has an actual request list \(Y_a\). Each ordinal occurs in at most \(n^j\) such lists. For every request the intersection \(I_a\cap N_v\) has cap \(n^q\). Every genuine improving name at its canonical depth survives in the corresponding intersection.
\end{itemize}

\subsection{Pools, products and inverse lists}
Order the measurements in decreasing order $g_1,\ldots,g_M$. The following sparse decoding rule is important when most measured digits are empty.
With \(M=\lfloor n^e\rfloor\), all reporter outputs have the form \[
                  S=D\sum_{b=1}^{M} c_b g_b,
                   \qquad 0\le c_b\le n^5,
\] with nonnegative integer coefficients. A zero output is detected by comparison. The first nonzero position of a nonempty sum is the least \(b\) with \(S\ge Dg_b\), found by binary search. Indeed even the entire tail below \(b\) has magnitude less than \(Dg_b/2\). At that first position the largest \(q\le n^5\) with \(S\ge qDg_b\) is the exact coefficient. Subtract it using the original marker in a signed pair and continue. A prefix ending at \(b_*\) is finished as soon as the residual is below \(Dg_{b_*}\). Each read costs a logarithmic number of bounded comparisons and additions up to logarithms for integer scaling. Even reading and subtracting every bucket only adds the stated polynomial number of original scaled terms.
\step{Pools with a common marked index.}
Here is the shared multiplication rule, used at both levels. An individual piece has targets, source names and numerical ordinals. At target \(a\) and ordinal \(v\) a requested intersection is between the selector of that target and the predicate of that ordinal. A seedwise expander supplies pools on the source names. Use batches from one seed for each repeated placement, with padding. For fixed shape and seed, split each pool's address into

$(b,c)$ where \(b\) is a coarse pool address and \(c\) is a binary subpool index of rate \(e\), with length rounded down so it has at most \(M\) values. Each genuine source belongs to its own actual pool and has a port inside it. This name, pool and port remain available in both directions. Retain the original source.

Batch distinct pieces of the same shape, one at each header. In a header reserve a pure prefix of the target address. In the remaining hidden word permute the target suffix and a designated subset of coarse pool bits. Other coarse bits are unchanged common offsets. The subpool \(c\) remains outside this permutation. At fixed hidden word and fixed offset, an ordinary product uses the pure prefix for rows and the numerical ordinals for columns. Its contracted index is the triple $(\text{header},c,\text{port})$. The inverse permutation at that header determines the actual coarse pool and target suffix. Thus the selected source for the port is independent of the prefix. The left matrix at a selected occurrence is \(g_c\) times the requested integer moment of that source, or zero when unselected. The right entry tests its own actual numerical predicate. All three products are formed with their full dimensions.

For an actual request, use each coarse pool of its own header and read the marked sum of this physical row and numerical ordinal. Its coefficient at \(g_c\) is the desired subpool moment plus exactly the foreign moments of the other headers at that same hidden word, row prefix, offset, numerical ordinal and subpool. That subpool index is common even if a header uses a different actual source. No contribution moves between two numerical columns or two subpool indices. Use the positive identifier $k+1$ in the three moments. Under the known positive output multiplier their nonzero positions then agree. Read just those positions by the centered comparison calculation, using zeros elsewhere. This costs at most the number of physical requests times their coarse pool count, plus the number of nonzero positions, up to logarithms. Every nonzero consumes at least one home or foreign occurrence. Even the home count with multiplicity is at most the support cap times the expander degree per request. Foreign occurrences are paid by the positive inverse bounds below. Each subtraction occurs on separate decoded short integers. Subtract from the true receiving pool \((b,c)\) by following the actual hidden address and retaining \(c\). This recovers all original slots before peeling.

The mask rule is the following. Use a uniform subset with \(R\) pool positions among 12000 per motif and the remaining positions for the target suffix. A header reads its positions and complements in a fixed order. At each motif the law of the number of donor pool bits forced by the other header's suffix is \[
            \binom{R}{k}\binom{12000-R}{k}/\binom{12000}{R}.
\] Use independent masks at each header and motif before deterministic fixation. Denote the number of forced donor pool bits over the motifs by \(t\log_2 n\). The common word then partitions the receiving targets and the donor ports into \(n^t\) matched classes, including all free bits, offsets and subpools. At a given receiving target the compatible donor pool assignments have a fraction \(n^{-t}\) of the full addresses. For a compatible donor port the \(t\log_2 n\) bits going from donor suffix to receiving pool are free, giving \(n^t\) possible donor positions. This is an upper bound with padding. Treat the partial last batch by actual masks and zeros.

\step{Cost of the primary products and their inverse.}
Use physical pools of width rate \(u\) and count rate \(q\). The total number of actual slots across the primary requests has rate at most \(x+1+j+q=3-x\). This rate covers initialization, peeling and all home marker visits up to arbitrary slack.

When \(d\ge s\), use a separate marked product at each coarse pool of each piece. The axes are \((1+r,u+e,1)\) with repetition rate \(x+q-e\). The total cost is bounded by \[
                     3-s-e+\Delta(1,2x+e,1).
\] For \(d<s\), batch \(n^\lambda\) pieces at rate \(\lambda=s-d\), including an inert padded last batch. Use target prefix rate \(B\). The designated coarse pool payload is \[
       P(r)=(1+r-B)R_1/(12000-R_1),\qquad
       P(r)\le P(x)<1-2x-e\le q-e .
\] The batch shares a prefix and hidden word, giving axes and repetition rate \[
    (B,u+\lambda+e,1)=(B,x+r+s+e,1),
        \qquad x+1+r+q-e-\lambda-B=2-s-e-B.
\] The price is at most \[
                   3-s-e+\Delta(B,2x+s+e,1).
\] Every full array is charged. Even the complete unmarked right entries can be scattered at rate at most \(3-B+2x\), and the unpacked separate products at rate at most \(2+2x\).

For the primary masks set \[
    H_1=h_1/(12000-R_1),\qquad
    I=\big((1+r-B)H_1-t/2\big)_+ .
\] The finite verifier bounds the mean of \(2^{-k/2}\) by \(2^{-h_1}\) in each motif of the specified law. In particular \(H_1<1/2\). At every exact exchange the pair count is bounded by rate \(x+\lambda-I\), and the sum weighted by actual donor predicate mass by \(2+\lambda-I\). To obtain these bounds simultaneously minimize the two weighted sums of \(n^{-t/2}\), each normalized by an upper dyadic within a factor two of its positive expectation. The trivial population bounds give the positive part. Conditional expectations over the independent unfixed masks factor over motifs. Exact arithmetic uses \(\mathbb Q(\sqrt 2)\) with polynomial logarithmic overhead. Even a fourth power of the number of headers per batch permits complete enumeration of the constant-sized choices and all ordered pairs. This fixes the masks in advance.

\step{Row balancing, deterministic translations and foreign work.}
Use disjoint parts of each \(Y_a\) of size at most \(n^{1-x+d}\), one part even if empty. The number per target is at most \(n^{x-d}\), and the total number per piece at most \(\widetilde O(n^{1+r})\) by the full request count. A projection fixing \(t\) exchanged suffix bits selects a union of entire prefix blocks of rate \(B\). Balance these blocks before choosing headers.

Prebalance the actual padded target names in blocks of size \(n^B\). Use one indicator per ordinal for membership in \(Y_a\) and the part count per target as a further nonnegative function. The first functions have density at most \(n^{-x+d}\), and the last has bounded mean and maximum \(n^{x-d}\). In detail, pair names for successive equal halvings. At a node of size \(m\), a function of weight bound \(W\), upper mean scale \(\delta\), and current total \(\le2\delta m\) has squared sum of pair differences at most \(2W\delta m\). Independent pair signs have even moment of fixed order \(2h\) bounded by \(C_h(W\delta m)^h\) by expansion. Charge the moment divided by the \(2h\)-th power of a threshold of order \(W^{1/3}(\delta m)^{2/3}\). Since \(\delta n^B/W\) is polynomially large here, a fixed large \(h\) makes the sum over functions less than one. Conditional expectations using products of the truncated exponential series fix all signs. Normalizing and summing the relative discrepancies down a path gives a geometric sum \(O((W/(\delta n^B))^{1/3})\), preserving the mean cap. All quantities have logarithmic bit length up to fixed constants after dyadic scales are used. Dense iteration costs the label count times function count up to logarithms. Assign the resulting blocks to the physical suffixes.

Give each piece an independent whole-row XOR translation initially. Every such translation preserves prefix blocks as a partition and therefore preserves the pointwise caps for every union of these blocks. For each fixed port of the donor, a fraction \(n^{-t}\) of receiver positions is compatible, with at most \(n^t\) possible donor positions for a compatible receiver position. These statements follow by filling the exchanged coordinates. Independently uniform translations make the receiver name uniform, and each different header's donor position selects that port with probability at most \(n^{-r}\), since the source belongs to at most \(n\) targets. Thus the mean selected multiplicity for a fixed receiver name and donor port is \(O(n^{-r})\). The port group is a fixed physical group during this expectation.

For each pair of headers construct the full mixed table \[
            T(a,i)=|Y_a^{\rm rec}\cap B_i^{\rm don}|,\qquad
            B_i^{\rm don}=\{v:i\in N_v^{\rm don}\}.
\] Use the actual injections of local ordinals into the numerical axis. Form the version for split parts too. The cost is at most \(x+s+F(1+x,1,1)\). Its total weight on unsplit targets is at most \(n^j\) times the donor's actual mass. The expected number of positive updates at exchange \(t\) has rate \[
                   2+j-r+\lambda-I=3-x+s-I.
\] The expected number of part copies from all selected donor occurrences there, using part count as weight, has rate \(2+x+\lambda-I\). For \(t\ge r\) use raw dictionaries as follows. For a receiver target and a donor port, append every common numerical ordinal if the target is compatible, ignoring selection. The expected number of entries has rate \(2+j-t+\lambda-I\le 3-x+s\). To locate them, first bucket the donor's predicate lists by each port's designated exchanged pool bits for every numerical ordinal and ordered pair. For each actual receiver request retrieve exactly the compatible bucket by its required bits. Append the ordinal to the dictionary keyed by receiver target and donor port. In the inverse traversal enumerate only selected donor incidences and follow each hidden address to the partner target and receiver coarse pool with the same subpool index. Every dictionary hit there subtracts an actual foreign moment. The counted empty probes and list preparation are bounded by \(2+x+s+P(x)\) and \(2+2x+s\). The first is a conservative allowance for every designated bin.

All three expectations can be attained simultaneously up to logarithms. Sum the nonnegative costs normalized separately by dyadic upper bounds on the preceding expectations at each exact exchange. A zero expectation contributes no terms. When fixing translation bits, the raw indicators use the true compatibility projection. For an inverse cost enumerate all physical donor target positions for each fixed donor port. The receiver position is determined by that port's bin and the common word. Conditional on unfinished XOR bits, the selector at the donor position and the mixed weight at the receiver position have independent remaining translations. Their means are the respective sums over the remaining binary cosets divided by coset size. Compute all these coset sums in linear time in the position domain for each port using a table of fixed-bit patterns. The part-copy objective uses the part count in place of the mixed weight. A pair needs updating only on the decisions at its two endpoints. The full pair tables and coset traversals are within \(2+2x+s\), or \(2+3x+s\) even with one additional scan of all pieces. Thus every actual cost is paid at the stated bounds. There is no requirement to select a translation uniformly subject to earlier caps.

\step{Degree groups on the remaining exchanges.}
When \(t<r\) put \(g=r-t\), \(q_2=1-2x+d\). For every actual selected donor incidence create a subscriber for every part of the receiving target. Store its donor port, original receiver pool, target, part, header pair and physical coefficient address. The requested intersection consists of the part's ordinal set and the donor port predicate \(B_i^{\rm don}\). Repeated keys may share records but retain all subscribers.

The paired projections split each interaction into \(n^t\) matched classes, with \(n^{1-t}\) donor ports per class by bin size and \(\widetilde O(n^{1+g})\) target parts by the balanced prefix blocks. The number of parts at an ordinal is at most \(\widetilde O(n^{j-t})\), also by those blocks. Thus the mixed table on parts in that class has column sums at most \(\widetilde O(n^{1-x+j-t})=\widetilde O(n^{1+g+q_2})\).

Band the actual intersection degrees. Use \(\eta=0\) up to \(n^{q_2}\) and higher bands with upper rate \(q_2+\eta\), where \(0\le\eta\le x-d\). At the base the part-copy bound applies. For every higher band divide the actual positive update bound by the band lower endpoint, since the parts on each subscriber are disjoint. Thus the number of subscribers has rate at most \[
                       2+x+\lambda-I-\eta.                 \tag*{(C.1)}
\]

In each class and band group padded parts into unions of \(n^\eta\) parts while keeping the entire degree sum at the assigned key at most \(\widetilde O(n^{q_2+\eta})\). Here is a direct deterministic implementation. Pad the part count to a power of two on scale \(n^{1+g}\) and use the additive binary group. At a stage of equally sized groups, indexed by the quotient by the current subspace, let \(b_{u,i}\) count unresolved subscriber keys at group \(u\), port \(i\), and \(d_{u,i}\) sum all degrees there. Merge group \(u\) with \(u+c\) for a common nonzero quotient vector \(c\). The total new charge is \(\sum_{u,i}b_{u,i}d_{u+c,i}\). Its mean over such vectors is at most the unresolved count times \(O(n^{q_2})\) times the current group size by the column bound. Evaluate every choice by one additive Walsh correlation per port and minimize. The mean bounds sum geometrically over all stages. Initial own degrees fit their band. At least half the unresolved keys therefore succeed under a sufficiently large fixed cap. Assign only these keys to the current unions and restart on the others, using all original degrees. Polylogarithmically many rounds suffice. Full mixed tables, Walsh computations, and building all union membership lists fit at rate \(2+2x+s\). For example summing the full membership areas in a pair gives \(t+1+g+1=2+r\). The multiplicity of a repeated key is retained on replay.

The resulting terminal piece has target rate \(b'=1+g-\eta\), numerical port rate \(1-t\), unknown ordinal rate one, cap and pool-count rate \(q'=q_2+\eta\) and port width \(u'=2x-d-\eta\). A union selects at most \(n^{1-a'}\) ordinals for \(a'=x-d-\eta\). A given ordinal occurs in at most \(n^{j-t}=n^{b'-a'}\) unions. The numerical predicate still has size at most \(n^{1-x}\). All these assertions concern the installed physical unions. A returned name of a union is later tested in each subscriber's original part.

\step{Marked terminal and return.}
For fixed shape, exchange and degree band collect all terminal pieces over all parent header pairs. Their number has rate at most \(x+\lambda-I+t\). The rate of the total number of original terminal subscribers from (C.1), multiplied by their slot cap \(n^{q'}\), is \[
                       3-x+s-I.                                     \tag*{(C.2)}
\] This pays full unmarked slot initialization for the requests that are present, as well as the home contributions. Each returned union list is tested on every original subscriber's part separately. By (C.1), even these repeated tests fit (C.2). Keep all original addresses and subscriber predicates.

\step{Full terminal products.}
Apply the shared multiplication rule at this level with unknowns the ordinals, coarse pool rate \(q'-e\), true pool width rate \(u'\) and numerical column rate \(1-t\). If \(g\le g_0\), use a single header per product with the entire target exposed. The axes are \[
                (1+g-\eta,\ 2x-d-\eta+e,\ 1-t).
\] The excess is at most \(\Delta(1,2x+e,1-x)<e-g_0\). This uses simultaneous reduction of the left and middle rates by \(\eta\), explained below. Thus the complete cost saves at least \[
                     I+x-s-g+e-(e-g_0)\ge x-s
\] from exponent three, and there are no foreign terms in this case.

For \(g>g_0\) take \[
         \lambda_2=(g-g_0)/2,\qquad
         Q_2=\ell R_2/(12000-R_2),\qquad
         C_2=\ell h_2/(12000-R_2)>x .
\] Use batches of \(n^{\lambda_2}\) distinct pieces with at most one incomplete padded batch for the whole shape. Use terminal masks with \(R_2\) pool positions per motif and a left suffix of rate \(\ell\). The payload satisfies \(Q_2<1-2x-e\le q'-e\). Fix twice the required number of frames by conditional expectations controlling the sum over distinct ordered pairs of \(2^{-k}\) multiplied over all motifs. The certificate bounds the one-motif mean by \(2^{-h_2}\). Retain the half with smallest row sums. By symmetry every retained row and column has total compatibility at most \(\widetilde O(n^{\lambda_2-C_2})\) with the other retained frames. Their assignment to actual pieces is independent of subscriber counts.

The full product dimensions and repetition rate inside each batch are \[
 L_2=1+g-\eta-\ell,\qquad
 W_2=2x-d-\eta+e+\lambda_2,\qquad C=1-t,
       \qquad b'+q'-e-L_2.
\] The middle is shortest. We have \[
 \Delta(L_2,W_2,C)\le
 \Delta(1+g_0-\ell,2x+e,1-x+g_0)< e-g_0.
\] Indeed decrease \(d\) and \(\eta\) to zero, increase \(r\) to \(x\) keeping \(g\) fixed, and then decrease \(g\) to \(g_0\). Simultaneously increasing \(L,W\) cannot decrease the excess when \(W\) is shortest, as follows by differentiating its formula. For the last step the two outer rates increase at unit speed when \(g\) increases. Their harmonic threshold \(LC/(L+C)\) then grows at speed at least \(1/2\), and \(W\) grows at speed \(1/2\). The remaining prefactor \((L+C)^2/(4LWC)\) decreases. This proves the bound along the whole interval. The earlier no-overlay inequality follows by enlarging both outer rates from \(1,1-x\) at fixed middle after reducing by \(d,\eta\).

The multiplicative batch cost saves at least \[
      I+x-s-g+e+\lambda_2-(e-g_0)
         =I+x-s-\lambda_2 .
\] Indeed add the piece count rate \(x+\lambda-I+t\), subtract \(\lambda_2\), and add \(b'+q'-e+1-t\) and the excess. A whole additional batch costs at most \(b'+q'-e+1-t+(e-g_0)\le3-x-g_0\). This includes the padded slots, even if the number of pieces is less than a full batch.

\step{Inverse and physical recovery.}
For correction use independent whole-row XOR translations for different installed pieces in the initial expectation. Build actual mixed tables between their requested unions and donor predicates. For each receiver request and each other header query the donor's predicate list bucketed by the exchanged bits, exactly as in the direct primary correction. A uniform receiver translation gives the compatibility fraction. The raw charge is bounded by the actual request count from (C.1) times \(n^{1-x+\lambda_2-C_2}\). For a positive inverse hit the donor selection fraction is at most \(n^{-a'}\) by the reverse ordinal cap. This follows by multiplying the compatibility fraction by the number of eligible donor positions and the selection probability at each position. The positive inverse charge is bounded by (C.1) times \(n^{1-x+\lambda_2-a'}\). The same mixed-table and conditional coset-sum implementation fixes these translations. The two savings are respectively \[
            I+C_2-s+d+\eta-\lambda_2,\qquad I+x-s-\lambda_2 .
\] Thus product and both corrections save at least \[
 I+x-s-g/2+g_0/2
 \ \ge\ x/2-s+(1+x-B)H_1+g_0/2 .
\] The inequality uses \(H_1<1/2\), \(t+g=r\) and \(r\le x\).

To check setup, write \(\lambda_{\max}=(x-g_0)/2\). Empty inverse traversals over selected incidences fit \(2+x+s+\lambda_{\max}\) since \(b'+1-a'=2+g-x+d\) per piece. Empty raw lookups fit that rate when directly bucketing by exchanged bits. Even the more conservative designated-bin charge \(2+x+s+Q_2-C_2+\lambda_{\max}\) fits. Full mixed products cost at most \[
   2x+s-g_0/2+F(1+x,1,1)-x/2,
\] using \(t+\lambda_2=r-g/2-g_0/2\) and that \(F(1+g,1,1)-g/2\) is increasing. Zero headers in the incomplete batch need no lists. Even dense dummy tables at rate \(2\lambda_{\max}+F(1+x,1,1)\) fit. Physical positions, predicate buckets, translation exposures and dense cross tables before multiplication are within \(2+3x+s+\lambda_{\max}\). Frame selection fits \(2x+s+4\lambda_{\max}\). Decode the occupied markers as above. The incident output reads are paid by (C.2) and the positive inverse visits just bounded. With the true subpool retained at every step, every genuine terminal receiver slot is restored by subtracting its foreign terms with its own hidden inverse. Peel each union list. At every original subscriber inspect that list separately, test actual membership in its original part and subtract the genuine primary occurrence at its saved address. All reads and visits of this form have rate at most (C.1) plus \(q'\), equal to \(3-x+s-I\). This also covers every repeated subscription, even when parents share numerical identifiers.

\subsection{Restriction to an exceptional set}
\step{Pricing both levels.}
For a restricted set of requests, take a shape \(0\le r\le z'\le x\) and use \(d=z'-r,\ j=1-x+z'\), pool count \(1-x-z'\) and width \(x+z'\). With no overlay at \(d\ge s\), full products cost \[
                       3-s-E+\Delta(1,2x+E,1)-u.
\] Otherwise batch \(\lambda=s-d\) in rates, using the same genuine marked subpool per header, hidden word and true port as in the shared multiplication rule. Since \(x-u>s\), padding the last batch preserves the rate \(x-u-\lambda\) for the number of batches. The repetition rate is \(2-s-E-B-u\). The full product price is at most \[
                       3-s-E+\Delta(B,2x+s+E,1)-u.                     \tag*{(C.3)}
\] We use the original unshortened upper bounds on all setup and scatter work.

At exact exchange \(t\) put \(I_0=((1+r-B)h_1/(12000-R_1)-t/2)_+\). In the two normalized objectives of the first product above, take the actual piece count and actual donor incidences. The bounds on header pairs and the donor-weighted count of pairs become \(x-u+\lambda-I_0\) and \(2-u+\lambda-I_0\), respectively. The row balancing and the conditional XOR translations of the preceding construction are on complete padded local axes. Their unsplit mixed-table total is bounded by \(n^j\) times donor mass. Thus actual positive visits cost \(2-u+j-r+\lambda-I_0=3-x+s-u-I_0\). For \(t\ge r\), raw visits cost \(2-u+j-t+\lambda-I_0\), at most the same. All part copies cost \(2+x-u+\lambda-I_0\) using the header-pair bound.

For \(t<r\), the registered group bound therefore gives at most \(n^{2+x-u+\lambda-I_0-\eta}\) subscribers up to logarithms in the band with cap rate \(q'=1-2x+d+\eta\). This uses the part count at the base and division of the positive count by the lower degree in a higher band. The same Walsh rotations form its actual registered unions. The full list and replay cost is bounded by this subscriber count times \(n^{q'}\), giving \(3-x+s-u-I_0\), including all different subscribers at a repeated key. The number of terminal pieces has rate \(x-u+\lambda-I_0+t\).

Use the terminal calculation with \(g=r-t\). Its unbatched terminal price for \(g\le g_0\) is at most \(3-x+s-u-I_0\). For \(g>g_0\) take \(\lambda_2=(g-g_0)/2\). Both terminal product and the raw and positive inverses cost at most \[
  3-x+s-u-I_0+\lambda_2
   \le 3-x/2+s-u-(1+x-B)h_1/(12000-R_1)-g_0/2.                         \tag*{(C.4)}
\] Indeed the full-product repetition count uses the terminal piece bound above, while both inverse counts use the subscriber bound with the same reduction \(u\). The exchange-gain and shortest-axis inequalities of the preceding construction are verified with the present constants. One additional incomplete terminal batch costs at most \(3-x-g_0\), with no saving assumed there. The terminal dummy and all local setup bounds also use the original complete axes.

\section{Listing with a restricted set of requests}\label{multi}

\subsection{Primary addresses and quota scores}
This appendix proves the measured assertion of Theorem~\ref{listing}. Use $X^c,Y^c,Z^c$ for the three arrays of chart $c$, and $\mathcal G$ for the packed power-of-two cycle. Superscripts distinguish the charts even if two numerical entries coincide. A header records the chart, labels, compatible address range and any fixed cuts of a product. A pass processes at most one direction for each receiving label. The register rule throughout is Lemma~\ref{pack}. Grouping a numerical axis by $d$ bits in rate reduces its length rate by $d$. The construction of the full input and the reading of all $n^d$ digits of every requested coefficient are charged separately.

Use \(p=.31801111\). A physical source consists of a chart within a block and a tag from its pool. Coordinates \(F,M,O,T\) denote fixed source, fixed target, omitted source and omitted target lengths respectively. A section quota \(q_r\) specifies source bits at sites of size \(r\), hence \(q_r/r\) sites in rate units. Write \(F=\sum f_r\), \(O=\sum o_r\), \(M=\sum (13-r)f_r/r\), \(T=\sum (13-r)o_r/r\). Use a uniform mask from the family of \(r\)-subsets of the prime cycle minimizing \(\sum_{\lambda}2^{-|(A+\lambda)\setminus A|}\). This is a finite definition by exhaustive enumeration. Assign sizes by a random permutation of their prescribed multiplicities, independently in each frame. The following calculation also fixes the normalization of the tilts.

\step{Exact quota score.}
Write \(\mu_r=q_r/r,\ \mu=\sum_r\mu_r,\ \pi_r=\mu_r/\mu\) in one section. Let \(b>0\) be any power used on the primary exchange. At a common mask define the per-section score \[
 S(b)=\sum_r\mu_r\left(-\log_2
           \mathbb E_{A,\lambda} 2^{-b |(A+\lambda)\setminus A|}\right),
              \quad A\in\mathcal M_r,\quad \lambda\in\mathbb F_{13}
                                                                         \tag*{(D.1)}
\] with the uniform independent law. Use the notation \(S_f,S_o\) for the two sections.

For two different entries of the frame table, set \[
            \Theta_{rs}=\mathbb E_{A,B} 2^{-b |A\triangle B|/2}
                         \qquad (A\in\mathcal M_r,\ B\in\mathcal M_s)
\] with independent masks. For any positive values \(Y_r\), a valid different-frame score for this section is \[
         D(b)=\sum_r\mu_r\left[-\log_2\left(
                   Y_r\sum_s\pi_s\,\Theta_{rs}/Y_s\right)\right].        \tag*{(D.2)}
\] The verifier picks a positive dyadic \(Y_r\) close to \(\sqrt{\Theta_{rr}}\) separately at each power. It upper-bounds the kernels and the interior of the logarithm by rational arithmetic. There is no optimality assumption on these choices.

Indeed, the two total mask sizes in the block are equal. Thus the total number of right bits exchanged into targets equals \textbf{half the sum of the symmetric differences}, even if individual sites have different sizes in the two frames. Independent masks remain independent with the same laws after fixed translations, since each family is translation invariant. Condition on the receiving assignment of sizes and draw the donor sizes first with independent law \(\pi\), conditioning finally on their exact counts. The event of those counts has inverse-polynomial probability in \(m_0\) by the multinomial formula. On that event the product, over sites of sizes \(r,s\), of \(Y_r/Y_s\) equals one. Removing the conditioning after inserting this product bounds the expected weight by \[
             \operatorname{poly}(m_0)
                 \prod_r\left(Y_r\sum_s\pi_s\Theta_{rs}/Y_s
                       \right)^{m_0\mu_r}.
\] The independent mask draws on \textbf{both} sides have been averaged here. The argument works for every assignment of receiving sizes. This proves (D.2), with an \(O(\log m_0/m_0)\) rate allowance.

\step{Projected tags and shifts.}
Take one of the 42 profiles in the table of measured rates, containing the actual \(a\) in its interval \([a_0,a_1]\). The primary vector \[
          a_0,a_1,\kappa,z,v,\rho,\phi,\nu,y,
                      f_8,f_9,f_{10},f_{11},o_2,o_3,o_4
\] uses the quotas above with fixed and transported lengths \(F,M,O,T\). Take \(s=.003095\) if \(a_0<.0076\), and \(s=0\) otherwise. From the \textbf{original target positions} reserve \(s\) in rates, disjoint from both words. Use a tag \(\tau\) for these positions. Its encoding may depend on the physical source. The ordinary invariant target positions now have rate \(1-M-T-s\). The source \(u\) encodes \(v-y\) chart bits and \(y\) genuine pool tag bits in rates. Unused source and target codes have zero gates. The table of true pairs is invertible, as proved below.

Use the spaces of Section~\ref{frames}, with rates for the source, target tag, fixed hidden displacement and pure displacement given by \[
                      v,\qquad s,\qquad g=\kappa-v-s-z,\qquad z .
\] All four spaces are over \(\mathbb F_{13}\). The zero-rate target tag is a singleton. In this section let \(x,\theta\) denote the two hidden displacements. The fixed word, including its source frame and quota, is unchanged and is \textbf{independent of \(\tau\)}. In a transported block \(j\), choose the same linear maps \(U_j,H'_j,J_j,V_j,L_j\), the same independent true-source offsets \(\beta_j(u)\), and the same cyclic action \(S_j\). In addition choose independent uniform linear maps \(Q_j,E_j\) of the target tag into a local field space of rate \(s\) and the local shift space of rate \(\rho\), respectively. Take the transported quota permutation \(\Pi_{j,d,q}\) independently at each local pair \(d,q\). Each displayed local rate uses the fixed block normalization. The actual displacement and origin offset maps are \[
 A_j(x,\theta)=S_j(J_jx,V_jx+L_j\theta),\qquad
 B_j(u,\tau)=S_j(H'_ju,\beta_j(u)+E_j\tau).
\] The combined map \((u,x)\mapsto (Uu,Jx+H'u)\) has an ordinary linear completion, exactly as in Lemma~\ref{address}, using the concatenated maps. The verified guards \(\nu<v,\ \phi+\nu<g+v\) suffice. These tests need no completion of~\(Q\).

\step{Forward and inverse coordinates.}
For a physical transported word \(w_j\), remove its true permutation, apply the common binary XOR with \(e_j\), then undo \(B_j(u,\tau)\). Use the XOR covers and first-usable rule of Section~\ref{frames}. Since all the shifts commute, the freeness test for the \(K\)-action on the unpermuted word after XOR is preserved by undoing \(B_j\). Thus the same common cover works on all sources and tags. Find \(x\) from the adjusted fixed word as in the address construction. Remove \(A_j(x,0)\) on the transported part. The true \(K\)-orbit now gives the representative \(b^*\), including its actual subdivision ordinal, and the unique \(\theta\) taking this representative to the adjusted word. Equivalently the physical forward map in this block is \[
      w_j=\Pi_{j,U_j u,Q_j\tau}
           \big(B_j(u,\tau) A_j(x,\theta)b^*_j
                                      \mathbin{\rm XOR} e_j\big).       \tag*{(D.3)}
\] Thus the XOR in (D.3) lies between the shifts and the outer permutation. A relative map from a donor to a receiver first uses the donor's inverse permutation, XOR and inverse offset. Apply the difference of the hidden displacements in receiver-minus-donor order and use the receiver offset, XOR and permutation. Restore the receiver target tag from its true source-specific table. The ordinary invariant target bits do not move. Each relative map is a bijection on the residual padded words and a partial permutation on the true points. If either visible name changes, the two physical points differ by their chart, pool tag or target tag. If neither changes, freeness excludes a fixed point for a nonzero hidden difference. The home direction has the same visible names and zero hidden difference.

Here are all the physical addresses. As in the address construction these include the current run and assignment flags.

\begin{itemize}
\tightlist
\item
  The bin contains the chart block, fixed orbit representative and invariant pool. Their rates are \(a-v+y,\ M+F-g,\ 1-p-y-F-O\).
\item
  The row contains the invariant target outside the reserved bits and the true transported \(K\)-orbit. Its latter part includes the ordinal within the tuple of local \(Z_j\)-orbits.
\item
  The middle contains the full completed address of \((u,x)\), the \textbf{actual physical} transported pool bits \(P_j=\operatorname{right}(w_j)\) from (D.3), and the port.
\end{itemize}

No product coordinate stores \(\tau\) itself. The left insertion keeps the true point, original phase, middle name, tag, gates and pointers in its occurrence list. Distinct target tags can contribute to the same left entry. Add all such terms, read separately at every actual subscriber's own phase and maintain a correction for every foreign occurrence there. To fill the right entry recover \((u,x)\) by the completed address. This gives the chart and the actual pool tag. The fixed representative, \(x\) and \(u\) give the physical fixed pool bits. The invariant pool, \(P_j\)'s and the port now give the original \(k\) and all right gates. This lookup requires neither a product row nor a target tag. In particular repeated occurrences at the same address use the same right entry. This lookup uses no XOR depending on an unknown~\(\tau\).

For local sparse support fix a representative \(b_j\) of the \(Z_j\)-orbit. Its fixed local right label is \[
                 (d,f,P)=(U_ju,J_jx+H'_ju,P_j).
\] Allow an edge if for some \(q\) in the image space of \(Q_j\) and some \(c_j\in Z_j\), \[
       P=\operatorname{right}\!\left(
                 \Pi_{j,d,q}(S_j(f,c_j)b_j\mathbin{\rm XOR} e_j)
                                  \right).                              \tag*{(D.4)}
\] The second shift absorbs the origin offset, hidden second shift and the adjustment from \(b^*_j\) to \(b_j\). For fixed \(q\) choose one complete physical witness per incident orbit. Distinct orbits give distinct witnesses since the inverse permutation, XOR and inverse first shift restore the respective orbits. The remaining target bits have rate \(T\). A union over \(q\) adds at most \(s\) in rates, even if projections of the true tag have collisions. This proves a reverse incidence upper rate \(T+s\) and hence a certified deficit \(O-\rho-s\). It is safe to include extra edges. The whole graph (D.4) is finite at fixed block size, including the extra projected frame entries. The true orbit ordinal still has rate at most \(\rho-z\).

\step{Counts, deterministic fixation and pruning.}
Use the exact quota estimates \(S_f,D_f,S_o,D_o\) from (D.1)--(D.2) at the indicated positive power \(b\), and write \(H_b=\min(S_o,\rho+\phi)\). At a fixed receiving pair \((u,\tau)\) take the following disjoint populations.

\begin{itemize}
\tightlist
\item
  In self the donor has the same \(u\), a nonzero fixed displacement difference and any target tag.
\item
  In cross the donor has a different \(u\), any target tag and arbitrary displacement differences.
\item
  In pure the donor has the same \(u\) and zero fixed displacement difference. Exclude the simultaneous equality of the target tag and vanishing pure difference.
\end{itemize}

For these families take \(K_*=\kappa,\kappa,z+s\), respectively. With \(t\log_2 n\) the actual number of donor pool positions entering the receiver's target word, the bound \(\sum n^{-bt}\lesssim n^{K_*-\chi(b)}\) holds with \[
 \begin{aligned}
  \chi_{\rm self}&=v+S_f+\min(D_o,s+H_b)-.000003,\\
  \chi_{\rm cross}&=D_f+\min(D_o,\nu+s+H_b)-.000003,\\
  \chi_{\rm pure}&=\min\big(D_o,s+\min(S_o,\rho)\big)-.000003 .
 \end{aligned}                                                            \tag*{(D.5)}
\] As in the preceding construction use zero at zero power.

To prove (D.5), first count the terms with the two target tags equal. In each population this lowers the count exponent by \(s\) relative to allowing an arbitrary tag. The remaining proof is that of Section~\ref{pop}, with transported scores \(H_b,\ \min(D_o,\nu+H_b),\ \min(S_o,\rho)\). The fixed gains are \(S_f,D_f,0\), self has the count reduction \(v\) in both tag cases. For different tags, their projected addresses under \(Q_j\) agree with probability of rate \(s\) at a block, independently of \(E_j\). In self, conditional on equal local frame addresses, the first input to the relative shift is uniform from the nonzero fixed difference and the second is independently uniform. This gives \(H_b\). In cross both \(U_j\) and \(Q_j\) must agree, with joint probability of rate \(\nu+s\). The independent map \(H'_j\) on the true source difference and the two offsets again make the relative inputs uniform. In pure, conditional on a frame collision the relative second input is uniform by \(E_j\) on the nonzero tag difference, even if the pure difference is zero. Its score is \(\min(S_o,\rho)\). In all three distinct-frame cases the true quota bound \(D_o\) applies. Multiplying the block estimates and adding the equal-tag and different-tag counts proves (D.5) in expectation, with the same finite-block allowance as in the preceding construction. The XOR changes binary values only and leaves the exchange counts unchanged.

Use the deterministic potentials of Section~\ref{pop}, including the dual-kernel tests, local orbit bounds and fixed fractions, with each receiver now the actual pair. The additional conditional terms involve images of at most two target vectors under each new map, counted by linear systems. The local table sizes remain fixed. For the combined normalized moment score averaged over pairs obtain a constant upper bound as in the preceding construction, while enforcing the rank and freeness tests. Retain at least half the \(u\)'s whose average over tags is at most twice this bound. At each such \(u\) retain at least half the tags with individual score at most four times the bound. Initially enlarge the source and target code spaces independently by the constant factors needed for these losses. For \(s=0\) retain the singleton. Assign each physical source to a different retained \(u\), and at that \(u\) assign every physical target tag injectively to retained \(\tau\)'s, storing both inverse tables. Dropping unused donors only reduces each sum. The explicitly paid construction rates include \(5(\kappa-v)+3v+a+4s\) for the phase-independent selection and \(2(M+F)+g+a,\ 2(T+O)+z+a+s\) for the covers.

\step{Full primary price.}
Group the true $j$ columns on the right in blocks of $n^a$ and use the available markers, reusing them across independent products. At each true request decode its entire grouped coefficient before doing any subtraction. The prefix and ordinal construction of Section~\ref{frames} is linear on the left and output and retains the numerical index on the right. It therefore commutes with this grouping. For the price test at the upper endpoint $a_1$, tile the remaining columns at rate $1-a_1$ and repeat at rate $a_1-a$.
The bin count has rate \(a+B_0\), where the bin and product dimensions are \[
 \begin{aligned}
  B_0&=M+z+1-p-O-\kappa+s,\qquad
  L=1-M+O-z-s,\qquad W=p+O+\kappa-z-s,\\
  C&=1-a_1,\quad
  R=T+O-\rho,\qquad M'=O+\phi+\nu,\qquad D'=O-\rho-s .
 \end{aligned}
\] In particular \(B_0+L+p=2-\kappa\). The verifier checks \(M+T+s<1\), \(p+y+F+O<1\), all kernel and degree guards, and the complete barycenter certificate of the spectral test of Appendix~\ref{geo}, with these dimensions and price \(L+C+\kappa-.145424\). The finite graph (D.4) gives its required support. Including the remaining \(a_1-a\) in actual numerical columns, the total is \(2.854576\). As in the preceding construction the unfolded right scan costs \(a+B_0+W+1+p\). Primary reads cost \(3-p+a\) since a target has one true tag at the given source. At a fixed active request the pool tags partition the physical pools. The same argument pays the full-order foreign positives and the direct tail at \(3+\kappa-p\), with all the actual labels and occurrences of (D.3) retained.

\subsection{Directed maps and their four cases}
\step{Actual passes and phases.}
Use the true primary relative maps of the address construction, including all fixed-word origins, transported-word origins, first-use flags and phases. For a receiving target \(i\), its donor target \(i'\), a donor port \(k\), actual points \(V,D_0\) and charts \(c,c'\), the foreign equality at the primary read is \[
       Z^c_{ij}-Y^{c'}_{kj}=u_*,
       \qquad u_*=X^{c'}_{i'k}+\xi_{D_0}-\xi_V .                       \tag*{(D.6)}
\] Every active \(j\) satisfying the full equation and gates requires a debit using that true \(k\), that original donor record and that original receiving position. The home term has identical points and is retained. Nonidentity partial maps have no fixed physical point on the used words, by the distinct visible tag or the actual freeness test.

The direction count at each receiving source and true target tag together, and exact \(t\) in a strip of power \(b\), is at most \(\widetilde O(n^\pi)\) with \[
                         \pi=K_*-\chi(b)+bt .                           \tag*{(D.7)}
\] The initial power and left endpoint of each schedule exclude all smaller exchanges by the bound following (D.5). Order the directions at each receiving source and true target tag together within the exact exchange and class, using at most one at each such pair in one pass. There are \(O(\log n)\) exchange lengths, and (D.7) is applied once to a per-pass charge. All setup charges called global use the full \(n^{K_*}\) allowance. At \(t\ge p\) the direct inverse of the address construction costs at most \(3+\kappa-p\). Its true tag field partitions the \(k\)-pools, with at most \(n^{1-y-t}\) compatible donor ports per target and tag.

Include the full-order primary positive count in the phase objective. A receiving chart and active pair has at most \(n\) total potential donor ports over the receiving tags in a pass, up to the placement allowance. An edge difference is uniform at order \(n^p\) before deterministic selection. Therefore the full signed return rate, over all directions and occurrences, is \(3+\kappa-p\). This charge stays in the ledger separately from all lower-order payments.

At a lower order retain the required number of low bits. A type I call uses $\lfloor w\log_2N\rfloor$ bits, which exist since $.9969\cdot.319<p$. At another rate $\omega\le p$ use $\min(\lfloor\omega\log_2n\rfloor,\log_2q)$ bits, taking the full order when needed. These projections preserve congruences and send uniform phases to uniform phases.

The tables of Section~\ref{recursive} count all degrees for the actual prescribed masks. Include all quotient orders used by the schedules in simultaneous phase selection. On each test the actual directions give edges of a partial permutation, so the three-matchings centered-moment construction of that section applies. A test with nonnegative edge weights bounded by \(A\) and an upper expectation envelope \(M\) uses the bound on the normalized sum at rate \(M/A\). The polynomial margin above 1 is checked below. The same edge can participate in tests of several orders. No independence across tests is needed. Incidence tables, test membership lists and all phase trials cost at most \(9/4+p+2a\) and \(2+\kappa+a+p\). Each original port and each actual row piece below has only a fixed or polylogarithmic number of orders and relevant tests per direction. All subscriber records carry their original positions before any grouping of distinct demanded residues.

\step{Local type I.}
For an I strip the last field in the schedule is a list of segments. Each has the right endpoint in \(t\), the input table name, a zero-based interval index and the moment power for (D.7), followed by the numerical width $d_0$. The first left endpoint is the strip's left endpoint, and each subsequent one is the preceding right endpoint. Use the selected complete matched offer of Sections~\ref{recursive}--\ref{close}, independently for each of the following cuts.

Set \(b_0=.0031,\ N=n^{1-b_0},\ J=b_0/(1-b_0)\), and \[
         y_*=\max(y,.0032),\quad \nu_*=(y_*-b_0)/(1-b_0),
         \quad x=t/(1-b_0).
\] The profile guard \(y_*\le .00955\) gives \(0<\nu_*<.0065\). Here \(x\) is an exchange rate in base \(N\). At a fixed receiving source, chart and direction, the actual relative map, including all XOR flips, is a bijection on the padded positions. The \(t\) exchanged positions of the receiving target determine that many donor pool bits. They split the true rows and compatible donor pools into \(N^x\) matched rectangles. Fix a further \(b_0-s\) in rates of the receiving target bits supplied by donor target positions and outside its already fixed tag, and \(y_*-y\) in rates of \emph{unexchanged} donor pool bits outside its true tag. The guards \(1-t-b_0>0\) and \(1-p-t-y_*>0\) give these whole-pool cuts. No port is cut.

For each such choice and each matched rectangle the receiving targets, numerical ordinals and original \(j\)'s have respective rates \[
                         1-x,\quad 1-\nu_*-x,\quad 1+J
\] in base \(N\). The actual numerical name at an ordinal is determined by the donor tag, exchanged pattern, extra donor pool cut, remaining donor pool word and port. It is independent of the remaining receiving target. In particular it carries a fixed numerical array \(Y^{c'}_{kj}\) with its actual gate and \(k\) throughout the rectangle. At a fixed receiving target and numerical ordinal there are at most \(N^x\) possible donor completions, even when some fail the true flags. Thus there are at most \(N^{1-\nu_*}\) potential demands per target. Keep all subscribers even at repeated demanded residues.

Band the actual degrees at quotient rate \(\omega=(1-b_0)w\) by \(N^{1+J-w+\eta}\), \(0\le\eta\le w\). The fraction of offsets in a higher band is \(O(N^{-\eta})\) from the total degree at most \(N^{1+J}\) per target and numerical name. The edge atom is at most \(O(n^p)\) since it fixes the real pool and target. At every receiving target in every cut the demand envelope \(\widetilde O(N^{1-\nu_*-\eta})\) holds by the primary phase calculation, with positive atom margin \(1-\nu_*-.319-p/(1-b_0)>0\). The base band is covered by the original total. Group at most \(N^\eta\) rows, rotate with the full cyclic correlations and register by first success as in Section~\ref{recursive}. Every group \(G'\) has a distinct residue list \(D(G',k)\) and \[
                   \sum_k |D(G',k)|\lesssim N^{1-\nu_*}.
\] The very same envelope holds for the original registered demands. All underlying eligible occurrences are installed. The genuine \(j\)-pools have width \(N^{w-\eta}\) and address count \(N^{1+J-w+\eta}\) to the placement allowance. In the convention of Sections~\ref{recursive}--\ref{close}, the left exponents on actual target rows are \([Z^c_{ij}]_\omega+\beta_i\) and the right numerical exponents are \(-[Y^{c'}_{kj}]_\omega\). The rotated demand is \([u_*]_\omega+\beta_i\). The D30 mass and single-coefficient bounds in the matched calls are respectively \(N^{1-\nu_*}\) and \(N^{1-\nu_*-x}\), the latter by distinctness at each numerical name.

These are the matched data of Section~\ref{recursive}. Use the complete local tables at their actual vertices. At zero extra width use the unchanged construction. The final subsections treat positive width. Interpolation always stays within one table.

On return check the original congruence (D.6) at every subscriber. The recovered-$j$ cap times its subscriber count has rate at most $3+J-\nu_*-w$ in base $N$, covered by the complete local chart. The final subtractions use the separately charged full-order count.

Outside the matched rectangles, the call count per pass has rate \[
                      a+y+s+(b_0-s)+(y_*-y)=a+y_*+b_0.
\] This includes every prescribed stable and donor cut, even for partially active charts. At the selected exchange the complete lower bound on the saving in Sections~\ref{recursive}--\ref{close} is \(x/2+\beta(x)\), with \(\beta\) affine between the two knots of the selected chart. The full per-pass \textbf{cost} is consequently at most \[
 \begin{aligned}
 a+y_*+b_0+(1-b_0)(3+J-\nu_*-x/2-\beta(x))
                         &=3+a-t/2-(1-b_0)\beta(x).                    
 \end{aligned}\tag*{(D.8)}
\] The verifier adds (D.7) at both endpoints using \(a_1\) for \(a\). These rates are affine on each listed segment. The extra cut headers, original scans, degree arrays, full phase trials and correlations are charged independently. For example multiplying the number of calls by the \(N^x\) rectangles and by the two short axes yields rate \(2+a-t\) in base \(n\). Adding all directions and the quotient gives at most \(2+\kappa+a+p\) for rotations. Every physical port is in just one cut of its direction. This also justifies the all-cut edge scans in the primary phase calculation.

\step{Row pieces for types B, T and P.}
For the other three types use the following single worst-width shape. In each chart and target row partition its active \(j\)'s into disjoint pieces of size at most \(\lceil n^{1-a}\rceil\). The total number of nonempty pieces is at most the total active size divided by this capacity plus the number of chart-rows, hence \(\widetilde O(n^{1+a})\). One original row has \(O(n^a)\) pieces in each chart. The subscriber list on a piece uses just its own part of the active set. It still uses the full right numerical array with its original gate. Pieces need only be created for these three types.

At each actual chart, receiving tag, direction and matched class, split the pieces into chunks of rate \(U=1-t-s\). Counting the last partial chunks and all receiving tags gives at most \(n^{a+t+y+s}\) chunks in one pass, to the suppressed factors. The numerical column before marker folds has rate \(1-t-y\). At a fixed quotient \(\omega=w\le p\), use degree bands of upper rate \[
              q=1-a-w+\eta,\qquad 0\le\eta\le w .                       \tag*{(D.9)}
\] A piece has total degree of rate at most \(1-a\) at a fixed numerical ordinal, so a higher band selects at most an \(O(n^{-\eta})\) fraction of the residues. The chunk cap is \[
                              U+1-y-\eta                               \tag*{(D.10)}
\] for all actual subscriber records. At the base this follows from the \(n^{1-y}\) bound per piece. In each matching test combine all copies of one given primary edge in the chunk, using the same phase difference. Its atom is bounded by \(O(n^{p+a})\). The polynomial margin follows from \(2-t-s-y-\eta-p-a>0\), also directly from \(t,\eta\le p,\ a\le.095,\ y\le.00955\). Distinct physical edges of a matching remain disjoint. Thus (D.10) follows from the same centered-moment construction. All copies share one draw.

The full piece degree tables can use all \(n^{1+a}\) pieces against the \(n^a\) donor charts. Tile rows by \(n\), with one last partial tile. This gives the \(9/4+p+2a\) charge of the primary phase calculation. For all phase updates, iterate the records of each piece once at each actual direction, giving \(2+\kappa+a+p\). These bounds include zeros where used in the full arrays. The actual piece table can be prepared before phase assignment.

Greedily group up to \(n^\eta\) pieces in a row with cap \(\widetilde O(n^{1-y})\) on its demands, giving group rate \(U-\eta\) per chunk by (D.10). Use the same rotations and logarithmically repeated first-success rule as in the address construction. Even when a physical target occurs in two pieces, their groups and subsequent phase points are identified by their actual piece records. The rotation histogram of Section~\ref{recursive} now sums over these pieces, and all weights and insertions refer to the piece gates. The shifted key is \([u_*]_w+\beta_i\), where \(i\) in this expression denotes the piece. The correlations cost \(2+K_*+a-t+w\) globally. The number of incidences in one pass before any copies at subsequent levels has rate \(a+t+y+s+U+1-a=2+y\). The number of subscribers from (D.10) has rate \(2+a-\eta\). Each recovered \(j\) is checked for membership in the subscriber's actual piece. For a given primary occurrence its active \(j\) is in exactly one such piece, so the final successful full-order visit bound in the primary phase calculation has no extra piece factor. Every preceding quotient read and replay is paid with the piece count.

For every fixed receiving source and tag, order the directions by their true displacement and take at most one per pass. The direction rate is (D.7), including the true tag and origin constraints. A receiving pair sees at most $n^{1-y-t}$ ordinals per direction with at most $n^t$ completions per ordinal. Summing over receiving tags gives the signed charge already proved. At every corner the phase and moment tests use the actual quotient orders, all placements, and the original inverse lists.

\subsection{Separate and successive visible labels}
The dimension convention from this point on is $U=1-t-s$. In counting headers, include the $s$ fixed receiving bits. They cancel the same reduction in the row length. Whenever a full setup table is charged independently of that row length we include the $s$ bits explicitly. Write $\mathcal H_b(m,f)=\sup_{z>0}\chi_b(m,f;z)$ using the uniform permutation score of Section~\ref{close}. A rational trial $z$ gives a lower bound. Each mixed strip is covered by the two closed triangles on its four corners. Concatenate the actual binary sections in the barycentric proportions on one triangle. The true label is shared across the sections and the permutations use the full label. Hence the scores add at the given powers, even when a label difference occurs in only one bit.
\step{Complete charges for B and T.}
For B, T and P a strip supplies four rate vectors in the order \((t_0,a_0),(t_0,a_1),(t_1,a_0),(t_1,a_1)\). Use the triangles cut by the diagonal from the first to the last corner with their actual corner sections. The common \(w\) at an interpolated point is the weighted sum of the specified orders in rate units. For \(0<W_0\le\min(L_0,C_0)\) write \[
      \Delta(L_0,W_0,C_0)
        =\frac{(W_0(L_0+C_0)-L_0 C_0)_+^2}{4L_0 W_0 C_0}.
\] The full ordinary product price is \(L_0+C_0+\Delta\) by Section~\ref{recursive}. The excess is convex throughout this cone. Indeed, divide by \(W\) and take \(u=L/W,\ v=C/W\). In the positive region the Hessian has diagonal entries \(v/(2u^3),u/(2v^3)\) and off-diagonal entry \((1-u^{-2}-v^{-2})/4\). It is positive semidefinite by \[
                         |1/u-1/v|\le1\le 1/u+1/v .
\] The gradient joins the zero function continuously at the boundary. The perspective proves the asserted convexity. The outer derivatives are nonpositive. On the positive region \[
 \begin{aligned}
 4\Delta_W&=2+L/C+C/L-LC/W^2\le3,\\
 4(\Delta_L+\Delta_W)&=(L+W)
       \left(\frac1C-\frac{C(L-W)^2}{L^2W^2}\right)\ge0 .
 \end{aligned}                                                           \tag*{(D.11)}
\] The first inequality uses \(L/W,C/W\ge1\). The second uses the positive-region inequality itself. Thus increasing \(L,W\) by the same amount increases the excess at a rate between zero and \(3/4\). We will repeatedly use (D.11), followed by convexity on the interpolated schedules.
 Each per-pass rate below is summed using (D.7).

\step{B.}
Use the single entry \(w\), with all \(a\) marker bits indexing genuine subpools. The bin, row, middle and numerical axes are \[
               q-a,\quad 1-t-s-\eta,\quad w+2a-\eta,\quad 1-t-y
\] with \(q\) as in (D.9). Every right lookup has the genuine subpool, port and numerical name. The product has no additional foreign terms. As in the address construction, the complete per-pass product and read plus replay rates are \[
                 3-t-a+\Delta(1-t-s,w+2a,1-t-y),\qquad 3-w .
\] The product uses the maximum excess at zero degree. The read counts \((2+a-\eta)+q\). The global unfolded right scan is charged separately.

\step{T and its actual third-level exchange.}
The rate vector at each corner is \[
           \lambda,r,a_2,a_3,m,f,Z,m_3,f_3,Z_3,w,Z_p .
\] Use the actual two successive layouts of Section~\ref{recursive}, with the changes of the address construction. Use \(U=1-t-s\), true column reduction \(y\), and the actual quotient \(w\) in \emph{both} lower products. In particular the two pool address rates and marker conventions are \[
 \begin{aligned}
 q_2&=1-a-w+\eta,\\
 q_3&=1-a+\eta-\lambda-w+\zeta,\qquad
                 C_j=1-t-y-a+a_j \quad(j=2,3).
 \end{aligned}
\] There are \(a_j\) genuine subpool bits in rates and \(a-a_j\) low numerical bits in rates on product \(j\). The low bits are those of the actual compatible \(k\)-ordinal. All \(a\) marker digits in rates are read at every requested coefficient before filtering to this ordinal.

For the secondary product the true label is a \(j\)-pool field of rate \(\lambda\). Its permutation sends \(m\) group bits and \(f\) additional pool bits in rates to a common bin word. Each actual point \(P_2\) consists of its group and coarse pool, including label and excluding the true subpool and port. The left exponent is the piece's shifted \(Z\) plus a phase \(\varphi_{P_2}\), and the right exponent is the negative \(Y\) at the actual numerical name. At a foreign label pair use the actual exchange \(\sigma\). The common word gives \(n^\sigma\) rectangles of group and compatible \(j\) rates \(U-\eta-\sigma,1-\lambda-\sigma\). Keep the origin key \[
             l=Z_{i'j}+\beta_{i'}+\varphi_{\rm donor}
                                  -\varphi_{\rm receiver}
\] and every pointer behind it. In this paragraph \(i'\) denotes the donating piece and chart superscripts are implicit. The key matches a demand \(d_*\) at \(l=d_*+Y_{kj}\).

For each common layout, assign every physical pool one prefix consisting of its label and $f$ further bits, shared by all groups and numerical ordinals. The pools choose prefixes independently. Control all group-specific tests simultaneously. For each prefix, control its pool count by a constant times $n^{q_2-\lambda-f}$, and for each exchanged pattern control the donor incidence mass by $\Oh(n^{1-a+\eta-\lambda-\sigma})$. The first mean is an upper bound even with dummy pools. The second follows from total mass $\Oh(n^{1-a+\eta})$ times $n^{-\lambda-\sigma}$. One pool has mass at most $\Oh(n^{w+a})$. Both ratios of the padded means to the maximum atoms are polynomially large by the two margins below. Apply the centered even moments of Section~\ref{recursive}, now to independent pool placements. For a group and label pair, all patterns have the same remaining load distribution. Precompute its moments through the fixed even order and maintain the sum of powers of the assigned loads over all patterns. A trial prefix changes one pattern; the binomial formula updates the total conditional moment in polylogarithmic time. This chooses one common placement for all groups. Split excess constant or logarithmic occupancy into separate batches before filling unused address and marker bits. Keep all flags, using the same placement across the numerical ordinals. Form $D_{30}$ by complete cyclic multiplication counting registered $d_*$ with $d_*+Y_{kj}=l$ at every group, $j,l$. Testing every donor origin at its phase difference gives exactly the positive visits. The prefix capacity \(1-a-w-a_2-\lambda-f>0\) and incidence margin \(1-2a-w-\lambda-m-s>0\) hold at the worst endpoints. Per receiving group an ordered label pair has origin mass of rate at most \(1-a+\eta-\lambda\). This includes the possible \(n^\sigma\) contributing donor groups. With the demand cap \(1-y\), the positive rate in each rectangle is bounded by \[
                           U-\sigma+2-y-a-\lambda-w .                   \tag*{(D.12)}
\] One edge in this test has upper rate \(1-y+a_2+w+a\) including every true subpool and port. The stronger positive margin \(1-t-s-a-m+1-3a-\lambda-2w-y>0\) is checked at every corner.

If \(\eta+\sigma\ge w+a\), probe the compatible \(j\)'s directly. Otherwise use the band parameter \(0\le\zeta\le w+a-\eta-\sigma\) in D40, with degree rate \(q_3\) on the distinct origin keys. In a rectangle the subscriber rate is at most \(U-\eta-\sigma+1-y-\zeta\), using (D.12) for each higher band. Group at most \(n^\zeta\) members with demand cap \(1-y\) and rotate the distinct keys as in Section~\ref{recursive}. Use the tertiary label \(r\) and permutation lengths \(m_3,f_3\). Its actual left exponents use the negated origin keys with the current rotations and phases. The right exponent uses \(Y_{kj}\) with the original sign reversed from the secondary product. The D50 tests and last dictionary use every actual demand and donor origin. On each successful return debit the genuine tertiary subpool and low ordinal, then peel the corrected tertiary lists. Test each recovered \(j\) at its original secondary request against its own keys. Expand the entire matching origin list and debit its own stored secondary slots. Only after that correction is finished is the secondary home list peeled. These steps keep distinct occurrences even at coincident residues and retain unsubscribed donors in all required products.

In detail, $D_{40}$ counts compatible $j$ with $d_*+Y_{kj}$ in the distinct origin list. Its mass at one group and $k$ has rate $1-a+\eta-\lambda$ and its maximum coefficient at most $1-\lambda-\sigma$. With tertiary rotation $\delta$ read at $v_*=-d_*+\delta$. At an ordered tertiary label pair store the demands by receiving group, compatible $j$ and $v_*-Y_{kj}$. A donor with key $l$ fixes one receiving point. Query $-l+\delta_{\rm donor}+\psi_D-\psi_R$, where $\psi$ is the new phase. The table $D_{50}$ counts these demands at every possible key. Fix phases by minimizing their conditional count as in Section~\ref{recursive}. Debit the actual subpool and low ordinal, peel the tertiary moments, and at each subscriber query its own origin list with $d_*+Y_{kj}$. This restores the secondary moments before peeling. Check the original congruence at every subscriber on return.
\step{Two payments from the same permutation family.}
For a power \(b>0\) use \[
 \mathcal H_b(m,f)\ge m\log_2\frac{m+f}{m}
       +f\log_2\frac{m+f}{f}
       -m\log_2(1+2^{-b}v_*)-f\log_2(1+1/v_*) .
\] Every \(v_*>0\) gives a lower bound on the corresponding negative log moment by the uniform permutation calculation of Section~\ref{close}. Use the verified rational choices there at \(b=1\). At \(b=3/4\) the verifier uses an upper dyadic \(q_b>2^{-3/4}\) and a positive rational approximation to \((f-m+\sqrt{(m-f)^2+4mf/q_b})/(2m)\). The logarithmic inequalities are checked by integer powers in both cases.

Use the secondary first moment \(Z<\mathcal H_1(m,f)\), the tertiary first moment \(Z_3<\mathcal H_1(m_3,f_3)\), and a second secondary bound \[
                          (3/4)Z_p < \mathcal H_{3/4}(m,f).
\] The same actual permutations can meet both secondary moment bounds. Minimize the sum of the two directed moments normalized by their expectation bounds and keep the better half of the receiving labels. The finite powers are implemented with upward rational weights. Each corner uses independent sections on the entire true labels, so the gains are retained at their affine interpolates. Thus for each receiver \[
      \sum_{\rm other} n^{-\sigma}\lesssim n^{\lambda-Z},\qquad
      \sum_{\rm other} n^{-3\sigma/4}\lesssim n^{\lambda-3Z_p/4}.        \tag*{(D.13)}
\] The tertiary moment has the analogous bound with \(r,Z_3\).

Write the two excesses as \[
 \begin{aligned}
 D_2&=\Delta(U-m,w+a+a_2+\lambda,C_2),\\
 D_3(v)&=\Delta(U-v-m_3,w+a-v+a_3+r,C_3).
 \end{aligned}
\] For every actual exchange requiring a third product, increasing the actual grouped degrees only reduces the excess, by the simultaneous row and middle derivative in (D.11). The upper bound at fixed exchange is \(D_3(\sigma)\). The whole interval between this \(\sigma\) and \(Z_p\) is in the shortest-middle cone. Indeed \(\sigma\le w+a\) on this branch, \(0<Z_p<w\), \(m_3<U-a-w-a_3-r\), and \(w+a+a_3+r<C_3\). Therefore \[
 D_3(\sigma)\le D_3(Z_p)+(3/4)(Z_p-\sigma)_+,\qquad
 \sum_{\rm other}n^{D_3(\sigma)}\lesssim n^{\lambda+D_3(Z_p)}            \tag*{(D.14)}
\] where the second sum concerns the third-product branch. Split at \(Z_p\) and use (D.13). For the dictionary use the first bound of (D.13) with its separate \(Z\). No numerical exchange is changed in any physical product, and there is no required minimum exchange between two labels.

\step{Complete T prices.}
The charges before (D.7) are as follows.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Operation & Upper rate \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Full secondary product & \(3-t-a-\lambda+D_2\) \\
Full tertiary products & \(3-t-a+\lambda-r+D_3(Z_p)\) \\
Secondary reads and replay & \(3-w+a-a_2\) \\
Tertiary reads and replay & \(3-w+\lambda+a-a_3\) \\
Secondary positive visits & \(3-w+\lambda\) \\
Direct branch & \(3-w+\lambda\) \\
Last raw dictionary & \(3+a+\lambda+r-Z-Z_3\) \\
Tertiary positive visits & \(3-w+\lambda+r\) \\
\end{longtable}

For the first product the actual three nonnumerical axes are \(q_2-a_2-\lambda+m,\ U-\eta-m,\ w+a-\eta+a_2+\lambda\). For the next they are \(q_3-a_3-r+m_3,\ U-\eta-\sigma-\zeta-m_3,\ w+a-\eta-\sigma-\zeta+a_3+r\). They have the indicated complete column rates \(C_j\). For each ordered secondary pair include every one of the \(n^\sigma\) rectangles and sum by (D.14). The full price includes zero filling and all coefficient arrays. Inserting one monomial per unfolded right record is covered by the product using \(W_j+a-a_j\le L_j+w\), where \(W_j,L_j\) are its actual middle and row rates. These inequalities are unchanged by the simultaneous reductions from exchange and degree.

The two read rates use the complete subscriber counts, including the \(n^{2\lambda}\) ordered pairs in the third reads. The secondary positives use (D.12) on every rectangle, pair and chunk. The direct rate follows from \(3+a-\eta+\lambda-\sigma\le3-w+\lambda\). For the last raw rate use \[
  a+t+y+s+\sigma + (U-\eta-\sigma+1-y-\zeta)
                            +(1-\lambda-\sigma+r-Z_3)
\] at an ordered secondary pair, then sum by (D.13) with the first moment and over the receiving labels. Every actual tertiary donor comes from one of the \(n^{2+y}\) secondary incidences before label copies. It has at most \(n^\lambda n^r\) copies and meets a group with demand rate \(1-y\) at probability \(O(n^{-w})\). This proves the last rate, including all copies.

The global costs of D30, D40 and D50 use \(9/4+s+a+y+\kappa+w-t/4\) for the first table and that bound plus \(\lambda\) for each of the other two. For D30 tile the $j$ axis at rate $1-t$, using $n^t$ tiles. For D40 and D50 stack all $n^\sigma$ rectangles of one ordered secondary pair in the row dimension; they use one common $Y$ table. Mask unused origin entries for D40 and ignore incompatible outputs for D50. The row and numerical axes have rates at most $1-t$, and the full $j$ axis has rate $1-\lambda$. The verifier checks $t>\lambda$, so $n^{t-\lambda}$ tiles suffice per ordered pair. The $n^{2\lambda}$ pairs therefore add $\lambda$ to the D30 rate. The remaining global checks, including prefix construction, both phase scans, all list insertions, both permutations and both rotation bounds, use the actual \(w\) and the tag allowances of the address construction.

\subsection{Pure displacements}
\step{Physical addresses and complete prices.}
Use the address construction, with the row partition above. The first seven fields at a corner are \[
                 w,h_0,m,o,f,\gamma,r_0,\qquad
           \ell=h_0-a,\quad d=1-t-s-m,\quad q=1-a-w+\eta .
\] The checked guards include \(0<w\le p,\ 0\le\gamma\le a,\ d>w,\ 
f+o+\gamma+r_0<1-a-w,\ 0\le\ell\le a+t+y+r_0\). A physical header contains its chart, source and displacement data, pool tag, matched class, piece chunk, actual placement and rotation round, and the ordered numerical arm with its genuine name and gate at each ordinal. A true label is this header together with a genuine \(j\)-pool tag of rate \(r_0\). Each subscriber reads all tags of its header. A donor belongs to its own label. Batch the labels at rate \(\ell\), with rate \(a+t+s+y+r_0-\ell\) for the number of batches, including the final partial one.

At \(\eta=0\) apply a true label permutation to rates \(m,f\) of group and pool positions and put the result in the bin. In a separate section permute rates \(d,o\) of group and pool positions into the product row. Keep the literal second-section pool positions again in the middle address, with the true label, port and \(\gamma\) genuine subpool positions in rates. The marker has those subpool bits and \(a-\gamma\) low numerical positions in rates. The three product axes are \[
                    L=d+o,\quad W=w+a+\ell+\gamma+o,\quad
                    C=1-t-a-y+\gamma.
\] At the \(\eta=w\) endpoint replace \(d,o\) in the second section by \(d-w,o_1\) with \(o_1=o(1-w/d)\). Keep the first section. The new axes are \(L_1=d-w+o_1,\ W_1=a+\ell+\gamma+o_1,\ C\). These changes use the actual port rate \(w+a-\eta\) and order rate \(w\) throughout.

With seven fields use full-length permutations of the true label at both endpoints. Take \[
            H=\Delta(L,W,C),\quad
            Y=\mathcal H_1(m,f)+\mathcal H_1(d,o).
\] With ten fields the extra ones specify \(\alpha,c,H\), where \(0<\alpha<1,\ 0<c<\ell\). In the zero-degree layout put a fraction \(\alpha\) of the second section in fixed blocks. Use independent binary linear projections of the full label with local rate \(c\), and independent permutation tables indexed by these local label addresses. All remaining sections use the full label. The projected row word and middle fields specify the finite support of the address construction. Its parameters are \[
                     R=\alpha L,\qquad M'=c+\alpha o,\qquad
                     D'=\alpha o .
\] At a fixed projected label, the required literal bits are determined by the inverse local permutation of the row. Hence the reverse deficit has precisely the claimed value. The full price \(L+C+H\) is checked against the three legs and the price test using these parameters and this price in its last coordinate. In the profile's sites dictionary, the key concatenates the class name, zero-based strip index, a dot and zero-based corner index. For both types of card the verifier checks \(\Delta(L_1,W_1,C)\le H\) directly.

A collision in a projected block has probability \(2^{-m_1 c+O(1)}\) for distinct initial labels at fixed block normalization \(m_1\). Charging zero exchange on a collision, and using the independent uniform permutation estimate on distinct addresses, gives \[
 Y=\mathcal H_1(m,f)+(1-\alpha)\mathcal H_1(d,o)
                     +\min(c,\alpha\mathcal H_1(d,o))-.000002           \tag*{(D.15)}
\] for the projected card. The allowance covers the binomial factors at sufficiently large fixed \(m_1\).

\step{One interpolated layout and its inverse.}
Let \(b_i\) denote the physical corner weights of an interpolation triangle, with unsubscripted rates their weighted values. Write \(\theta=\eta/w\). Compose the zero-degree and degree-\(w_i\) layouts at each corner with weights \(b_i(1-\theta),b_i\theta\). The second section now has actual rates \[
                      d-\eta,\qquad
                  o'=\sum_i b_i o_i(1-\theta w_i/d_i).
\] The total projected label length in rates is at most \(\sum_i b_i(1-\theta)c_i\le\ell\), taking \(c_i=0\) at ordinary cards. Use a single true binary label in all sections. The simultaneous choice in the address construction, ensures that the concatenated projections are onto, complete with ordinary wires recovering the full label, and that the directed first moments are bounded after pruning at most half the labels. This works even for arbitrarily small positive corner weights, using constant padding, the weighted dual-kernel test, the block rounding convention and ordinary residual positions of that section. All actual permutations used in ordinary sections are indexed by the true label. They only select entries within the permitted supports. The gain from the second part can drop by at most \(w_i\) at the degree-\(w_i\) endpoint. Indeed the unrestricted gain is at most \(d_i\) and scales by \(1-w_i/d_i\). Therefore at each retained receiver \[
                 \sum_{\rm other} n^{-\sigma}
                            \lesssim n^{\ell-Y+\eta},\qquad
                      Y=\sum_i b_iY_i .                               \tag*{(D.16)}
\] Here \(\sigma\) includes both actual exchange sections.

The bin, row and middle rates of the actual layout are \[
       B'=q-\gamma-r_0+m-o',\quad L'=1-t-s-\eta-m+o',\quad
                           W'=w+a-\eta+\ell+\gamma+o'.
\] At a fixed bin use the tensor product of the complete restrictions at the stated section weights. The ordinary complement wires can be assigned to the available ordinary middle positions across sections. This gives complete noncyclic price \(L'+C+H\), with \(H=\sum_i b_iH_i\), by multiplying the local tensor bounds of Appendix~\ref{geo} with no invariant row bits. The bin and middle address recover the full label and the first section's pool bits, second section's literal pool bits, invariant pool bits, tag, true subpool and port. These give the original \(j\) on the right leg independently of the product row. The header recovers the numerical name. Conversely the bin, product row and label recover the group and coarse pool. The map between the two words of distinct labels at a common bin and row is a permutation. Fixing the receiver group forces \(\sigma\log_2 n\) bits of the donor pool.

Use the phases and dictionary of Section~\ref{recursive}. At a shifted demand \(d_*\) of receiving label \(R\) and ordinal \(b\), for each compatible \(j\) of donor label \(D\) insert the key \[
                        d_*+[Y^D_{k'_D(b)j}]_w .
\] Use the true donor numerical name \(k'_D(b)\). Keep the original low ordinal, destination pointer, label pair and receiving group. Map a donor occurrence \(i',j\) to the unique receiving group and coarse pool for each different receiving label. Probe at \[
               [Z^D_{i'j}]_w+\beta_{i'}+\varphi_D-\varphi_R .
\] Debit every hit at the recovered pool with the donor's actual subpool and the unchanged low ordinal. This includes distinct labels from the same header and distinct numerical arms. The gate for the left occurrence is its own piece gate. Every physical donor, including one with no corresponding subscription, is present as required. Peel the corrected home list, replay separately to each subscriber with its actual piece gate, and retest (D.6) at full order.

\step{Complete charges.}
The four per-pass rates are \[
 \begin{array}{ll}
 \text{full product}&
       a+t+s+y+r_0-\ell+B'+w+L'+C+H=3-t-h_0+H,\\
 \text{read and replay}&
       (2+a-\eta)+(q-\gamma+a)=3-w+a-\gamma,\\
 \text{raw inverse}&
       (2+a-\eta)+r_0+1-r_0+\ell-Y+\eta=3+h_0-Y,\\
 \text{positive inverse}&
       2+y+\ell+1-y-w=3-w+\ell .
 \end{array}                                                           \tag*{(D.17)}
\] For the raw count use (D.16) and the donor's own \(j\)-tag restriction. For the last rate use the \(2+y\) incidence count before label copies, the \(1-y\) demand cap and the \(n^{-w}\) hit probability on a distinct pair. For phases at each ordered pair use the complete histogram of $u+[Y^D_{k'_D(b)j}]_w$ over ordinals $b$ and the receiving group's registered demands $u$ at $b$, with the donor gate. At an actual incidence its receiving group is known, so evaluating this histogram at every phase difference counts the visits exactly. Minimize the conditional total by exposing the label phases in order. An unfixed endpoint still makes the difference uniform. Construct it at every label pair in the actual passes of the prescribed exchange and shape. The pair rate is at most \(a+t+y+s+r_0+\ell\) per pass. Tiling at dimension \(1-t\) gives the full rate \(9/4+s+\pi+a+y+r_0+\ell+w-t/4\), including (D.7). For the other global checks the ledger uses \(K_*\) without a moment saving. Specifically, the bounds for phase scans, label lists, permutation construction, unfolded right insertions and rotations are respectively \[
\begin{gathered}
       s+2+y+K_*+\ell+w,\quad s+2+y+K_*+a+r_0+\ell,\\
       s+K_*+t+a+y+r_0+4\ell,\quad s+2+K_*+a+m,\quad s+2+K_*+a+w .
\end{gathered}
\] These include the frame choice using the full dual and pair enumerations of the address construction.

\subsection{Measuring numerical indices}
\step{Real rectangles, degree tests and markers.}
For the same matched calls, write \[
 c=.9969,\quad b_0=1-c,\quad N=n^c,\quad J=b_0/c,\quad
 y_*=\max(y,.0032),\quad \nu_*=(y_*-b_0)/c,\quad x=t/c.
\] In this subsection and the rest of this appendix all rates are in base \(N\) unless specified. Use \(\nu=\nu_*\), \(H=3+J-\nu\). The target cut already includes the receiving tag of rate \(s\) in base \(n\). Fix a further \(b_0-s\) in that base from the target positions outside the tag supplied by donor target positions. Fix \(y_*-y\) from the unexchanged donor pool outside its true tag. This is possible by \(s\le b_0,\ 1-b_0-t>0,\ 1-p-y_*-t>0\). The number of calls in a pass has base-\(n\) rate \[
                a+y+s+(b_0-s)+(y_*-y)=a+y_*+b_0 .
\] Every cut fixes whole pools. A call has \(N^x\) true matched rectangles. In each one the widths of target rows, numerical names \(i\) and last names \(j\) are \(1-x,\ 1-\nu-x,\ 1+J\), as in Section~\ref{recursive}. In particular \(i\) here denotes the compatible numerical name of the preceding construction, with its true donor ordinal. Its numerical mask \(H_{ij}\) and input \(T_{ij}\) are independent of the target within this rectangle. The actual primary \(k\) of this \(i\) is carried in the header. Visible tags at both ends, all phase points, gates and the original demand lists are preserved.

A matched segment has data \((t_{\rm right},\mathrm{chart},\mathrm{interval},b,d_0)\), where \(b\) is the direction moment power. At \(d_0=0\) use the unchanged matched algorithm in the preceding construction at \(x\). Otherwise put \[
                         d=d_0/c,\qquad x'=x+d .
\] For the latter segments the verifier checks \[
  0<d_0\le a_0,\quad d<.006,\quad .177\le x<x'\le .302 .
\] Use the chart and interval at \textbf{\(x'\)} for the same-direction products. The present construction treats bary\_high, the nested charts and the level charts, whose orders $w$ are .317 or .319. The low0 and bary\_mid cases are treated in the final subsection. Each auxiliary quotient retains low bits of the original residue.

Subdivide each true rectangle by fixing a further \(d\) bits of its row index. The layouts, labels, relative coordinate permutations and order of the row and pool fields used below are common across these subdivisions of a given original rectangle. Use the true subdivision in every physical location and phase point. Rotations, trials and analogues of first-success flags keep all actual occurrences. At any repeated trial index with different numbers of active groups or trials, pad the unused entries with zero gates. A terminal combination will only take place at matching shapes and indices.

The initial degree bands and phase assignment of the preceding construction hold per actual receiving target. Group up to \(N^\eta\) such targets \textbf{within a subdivision}, \(0\le\eta\le w\). The total demand cap per target before grouping has rate \(1-\nu-\eta\) and the single primary edge atom has base-\(n\) rate \(p\). Thus \(1-\nu-w-p/c>0\) still suffices. There are at most \(N^{1-x'-\eta}\) groups in a subdivision. The numerical width is the original \(1-\nu-x\). For the distinct demand list \(D(G,i)\) at each group \(G\) the total length over \(i\) has rate at most \(1-\nu\), also retaining all registered original demands. These assertions use the actual numerical masks, first successful rotations and true pointers. The calls of the preceding construction use the same matched activation and order prefix at the original \(x\).

Split each numerical ordinal within a true rectangle into \((i_{\rm high},i_{\rm low})\) with low rate \(d\), using a reversible table and padding. These bits are independent of the target subdivision. In each of the next two same-direction products use a separate measured digit for every low ordinal on the right. In place of one right monomial use \[
                  \sum_{\lambda} m_\lambda
                         H_{i_\lambda j}\,[T_{i_\lambda j}],
        \qquad i_\lambda=(i_{\rm high},\lambda).
\] Here brackets denote a basis element of the actual quotient group algebra and \(m_\lambda\) a separated real measurement. Keep the sign conventions for the numerical exponent in the relevant product. The left leg and all three integer marks are ordinary discrete data. At a requested coefficient decode all the digits by the descending comparisons of the degree calculation before subtracting any returned mark. Retain the one for the requested true ordinal. Its value is exactly that of the unfolded product for \(i\), by distributivity, even when different numerical ordinals use different masks and exponents. A repeated coefficient can be decoded again under its own request. The marker count \(N^d=n^{d_0}\le n^a\) is available. Previously used measurements are reusable and no product value is used as a measurement.

\step{Physical axes and true demands.}
Write \(G_2(x')=x'/2+\beta(x')\) for the chart saving. Here and below \(\beta\) is the certified affine interpolation of the selected adjacent knots. Use the original secondary layout at \(x'\). Its repetitions have rate \(x'\), its group row rate before label actions is \(1-x'-\eta\), and the product column rate is \(C=1-\nu-x'\). For a nested or level chart use its secondary tag of rate \(k\) and fixed section \(m\), with \[
    B_2=1+J-w+\eta+m-k,\qquad L_2=1-x'-\eta-m,\qquad W_2=w-\eta+k .
\] For bary\_high write \(u,z\) for the rates called \(y,z\) in its second records and \(k=u+z\). Put \(T=1-x'\) and use the scaled section lengths of Section~\ref{recursive}. The three axes are \[
 B_2=1+J-w+\eta-u+\alpha(m-p_2),\quad
 L_2=T-\eta+\alpha(p_2-m)-z,\quad
 W_2=w-\eta+\alpha p_2+u .
\] Here \(p_2\) denotes the omitted source length, and \(\alpha=1-\eta/T\) at the individual corners, concatenating the scaled sections as in the original chart. In either case \[
                 x'+B_2+w+L_2+C=H-x'-k .
\] The computed full leg and rank costs at \(x'\) are exactly the tabulated ones, including the finite barycentric restriction in bary\_high. A right scatter over actual nonzero monomials before folding has rate at most \(x'+B_2+W_2+C+d\). The inequality \(W_2+d\le L_2+w\) covers it by the full products, since the certificate has \(W_2\le L_2\) throughout. The reads including replay have rate at most \(H-w+d\) by the demand cap, all \(j\)-addresses and the \(d\) decoded digits. Each selected segment satisfies \(d<w-G_2(x')\).

For a fixed second directed problem use the following quantities in the chart conventions. Take \(u=k\) outside bary\_high. For a nested family write \(r=h,D=S\) on the grouped population and \(r=D=0\) on the within-family population. In level and bary\_high both are zero. Put \[
 H_*=H-u+r,\qquad X'=x'+r,\qquad g=\eta+\sigma ,
\] where \(\sigma\) is the actual outgoing row rate, using the common superset for a grouped family. Take \(D\) additional source bits as in Section~\ref{recursive}. The new repetition, row and compatible \(j\) rates are \[
          x'+D+\sigma,\qquad 1-x'-g,\qquad 1+J-u-D-\sigma .
\] Throughout all actual dictionaries, \(i\) has width \(1-\nu-x\). Each row has total demand rate \(1-\nu+r\), and at most \(N^g\) distinct donor keys at a given \(j\). Every occurrence behind a repeated key, and each originating label behind a repeated demand, is retained. These follow directly from the same physical permutations and group sizes, since a subdivision never mixes its original rows with the rows of any other subdivision in these products. A direct compatible-\(j\) dictionary scan therefore costs at most \(H_*-g\) per directed problem, exactly as in Sections~\ref{recursive}--\ref{close}. It covers \(g>(w+X')/2\) when the third product would otherwise be used. For different labels in bary\_high, called DP there, use the transposed return of Section~\ref{recursive} directly, or the dictionary if \(g>w\).

\step{Phase counts at the real widths.}
The complete table \(D_{30}(G,j,c_0)\) counts the true \(i,d_*\) with \(H_{ij}=1,\ d_*\in D(G,i),\ d_*-T_{ij}=c_0\). Its total at \((G,j)\) has rate at most \(1-\nu\), and one coefficient at most \(1-\nu-x\), by distinctness at each \(i\). Its frequency bound at scale \(1-\nu-w+\lambda\) has rate \(-\lambda\) over the entire range \(0\le\lambda\le w-x\).

For nested and level charts fix an ordered tag pair, a rectangle and a slice of rate \(s_1\le m\) of outgoing target bits as in Section~\ref{recursive}. On a slice the phase edges form a matching and have common padded cap \(1+J-u-\sigma-D+\eta\). The padded matching length has rate \(1-x'-\eta-s_1\). Its product with the smallest frequency allowance has exponent at least \(1-2w-m-d>0\). Sum the centered bounds over the \(s_1\)-slices and the receiving labels. In each band the signed hits in a rectangle number at most \[
 \begin{aligned}
   &(1-x'-\eta-s_1)-\lambda+(1+J-u-\sigma-D+\eta)\\
   &\hspace{19mm}+(1-\nu-w+\lambda)+s_1+r
                            =H_*-w-x'-D-\sigma .
 \end{aligned}
\] Repeated demand labels in this calculation refer to their genuine \(D(G,i)\) and each individual label is charged. For bary\_high use the full points of Section~\ref{recursive}. The corresponding padded count has rate \(2+J-u-w-x'-\sigma\) with at most \(N^w\) terms per edge. Even after the largest \(\lambda\) its rate is at least \(2+J-u-2w-\sigma-d>0\). The displayed rectangle bound follows for the requested SK tests. The whole-tuple tests give the summed bound for DP and the other SK maps. Thus in all cases the true signed return per directed problem is at most \(H_*-w\). The population tests cover this cost.

In the same-direction third cases use the actual distinct-key lists of Sections~\ref{recursive}--\ref{close}. Form \(D_{40}\) with each genuine \(i\) and all compatible \(j\)'s. Its total per row and \(i\) has rate \(1+J-u-D+\eta\), and one entry has rate at most \(1+J-u-D-\sigma\). Use the degree scale \(1+J-u-D-w+\eta+\zeta\), \(0\le\zeta\le w-g\). Dividing the signed rectangle bound by the higher-band threshold gives a request cap of rate \[
                      2-\nu+r-\eta-\zeta-x'-\sigma
\] per rectangle. The base band follows from the original per-row demand cap. Across rectangles the resulting rate \(2-\nu+r+D-\eta-\zeta\) plus the degree rate equals \(H_*-w\). Bundle at most \(N^\zeta\) base rows in each rectangle while keeping the demand cap \(1-\nu+r\) per bundle. The two-capacity rule gives at most \(N^{1-x'-g-\zeta}\) bundles. Use the original full rotations and first-usable assignments.

Use the third tags of rate \(k_3\) and the chart's ordinary permutations at \(x'\). With \(T_3=1-x'-g\), and \(\alpha_3=1-\zeta/T_3\) at the individual corners, its axes are \[
 \begin{aligned}
 R_3 &=x'+D+\sigma,\qquad
 B_3=1+J-u-D-w+\eta+\zeta+\alpha_3(m_3-p_3)-k_3,\\
 L_3 &=T_3-\zeta+\alpha_3(p_3-m_3),\qquad
 W_3=w-g-\zeta+\alpha_3p_3+k_3,\quad C=1-\nu-x' .
 \end{aligned}
\] Thus \(R_3+B_3+w+L_3+C=H_*-X'-k_3\). Full products use the chart's actual dimensions. The separate right insertions are covered by \(W_3+d\le L_3+w\). The complete read and replay bound is \(H_*-w+d\) using the preceding request-times-degree bound. The verifier checks \(d<(w-X')/2\) for all used populations, which covers this cost even at saving \((w+X')/2\).

Use the actual registered demands for \(D_{50}\) as in Section~\ref{recursive}. Its total rate per bundle and \(j\) is at most \(1-\nu+r\). Each coefficient has rate at most \(1-\nu-x\). The band scale \(1-\nu+r-w+\lambda\) uses \(0\le\lambda\le w-x-r\). Third-edge counts of rate \(2+J-u-k_3-w\) per ordered pair are unchanged, since the increase of repetitions cancels the row reduction and the additional \(D\) cancels the source cut. Each edge has at most \(N^w\) terms. The margin after frequency is at least \(2+J-u-k_3-2w+x'+r-d>0\). The full-point matching tests therefore give request rate \(2+J-u-k_3-\lambda\) and true visits at most \(H_*-k_3-w\) per pair. All phase scans and selection use the original incidences including unused subscribers' donors. Retain all numerical ordinals and true widths for the transposed return.

\step{Restoring the rows before transposition.}
Fix the entire directed problem including labels, fixed subdivisions of compatible source bits by earlier exchanges, degree classes and trial indices. After the third product write \(e_3\) for its true exchange, and take \[
      u'=u+k_3,\qquad \eta'=\eta+\zeta,\qquad
      \sigma'=\sigma+e_3,\qquad g'=\eta'+\sigma' .
\] For a bary\_high DP return directly from the secondary product take \(u'=u,\eta'=\eta,\sigma'=\sigma,g'=g\). The transposed equation for a genuine request at a row \(A\), column \(j\), residue \(c_0\) is \[
             d_*-T_{ij}=c_0,\qquad H_{ij}=1,\qquad d_*\in D_*(A,i) ,
\] with the registered distinct list of that actual row. It is enough to recover the true numerical \(i\)'s, then determine \(d_*\) by membership.

For each original matched rectangle put its \(N^d\) target subdivisions back into a \textbf{single row axis}, using the subdivision index as genuine extra row positions. This is concatenation of disjoint sets of rows. There is no identification of either requests or terms across rows. The numerical names, \(H_{ij},T_{ij}\) and compatible \(j\)-axes agree across the subdivisions by construction. In particular the previous tag permutations and exchange cuts fix the same compatible \(j\)-coordinates there. The group contents, demand sets, rotations and previous phases can all be different, since these now belong to the individual rows. Every request carries its actual origin and saved earlier slot. This restoration is performed only within the same original rectangle, never between different numerical headers.

For these restored rows write \[
                  H'=H-u'+r,\qquad X=x+r .
\] The repetition rate becomes \(x+D+\sigma'\). The row, numerical \(i\) and compatible \(j\) widths are \[
             1-x-g',\qquad 1-\nu-x,\qquad 1+J-u'-D-\sigma' .
\] In particular \(x\) occurs on \textbf{both} of the first two axes. By the phase bound for numerical indices the band request population is at most \(2+J-u'-\lambda\) in rates at threshold \(1-\nu+r-w+\lambda\), \(0\le\lambda\le w-X\). The true \(i\) width determines this range. There are at most \(N^{g'}\) compatible donor keys per row and \(j\) in the earlier problem. For \(g'>w\) probe the direct dictionary with saving \(g'\) below \(H'\), which suffices since \(g'>(w+g')/2\). For \(0\le g'\le w\) use the following common transposed layout.

\step{One terminal for all folded charts.}
Group at most \(N^\lambda\) restored rows and rotate them by the complete actual degree table as in Section~\ref{recursive}. The mass of the true \(i\)-list in each group, including multiplicities across rows, has rate \(1-\nu+r+\lambda\). The degree cap is \(1-\nu+r-w+\lambda\). Use this cap as the address rate of the lossless placement on \(i\), with slot rate \(w-X-\lambda\). They add to \(1-\nu-x\).

Choose the terminal parameters \[
 \epsilon_4=.0000001,\qquad k_4=(w-g')/2+\epsilon_4,\qquad
             m_4=.235,\qquad f_4=.50 .
\] Take a genuine visible terminal label of rate \(k_4\), and independent full-label permutations of a single fixed section of \(m_4\) row and \(f_4\) address positions in rates. Leave all other positions invariant. There is room even at the largest band and group rates. No numerical markers are used on this product. The actual dimensions are \[
 \begin{aligned}
 R_4 &=x+D+\sigma',& B_4&=1-\nu+r-w+\lambda-k_4+m_4,\\
 L_4 &=1-x-g'-\lambda-m_4,& W_4&=w-X-\lambda+k_4,\qquad
 C_4=1+J-u'-D-\sigma' .
 \end{aligned}
\] The bin and label recover the source address, using the inverse permutation of the fixed section, independently of the remaining row. Install the distinct demands of each actual row with their rotations and the full-point phase, maintaining multiplicities across rows. Use the original integer marks \(1,i,i^2\), the masked negative numerical exponent and the corresponding rotated phase on the read.

The identity \(R_4+B_4+w+L_4+C_4=H'-g'-k_4\) is exact. For \(x\in[.177,.302]\), \(w\in[.317,.319]\), \(D\le .176,\ u'\le .118,\ 0\le r\le .021\) the verifier checks at \(\lambda=r=0\) that \[
              W_4<\min(L_4,C_4),\qquad W_4(L_4+C_4)<L_4 C_4 .
\] These follow throughout the box by the corner test and concavity of \(L_4C_4/(L_4+C_4)\) in the two outer lengths, using \(0\le\sigma'\le g'\le w\). Increasing \(r\) decreases the middle length. Increasing \(\lambda\) reduces both the row and middle by the same amount, preserving zero excess by Section~\ref{recursive}. The actual middle stays positive since \(X<w\) and \(\lambda\le w-X\). The other capacity and setup inequalities are affine in the same box and checked at all corners, using \(0\le\nu\le .0065\). Thus the complete product has saving \(g'+k_4\).

The fixed-section first moment gives \(\mathcal H_1(.235,.50)>.14754\) by the rational test. For each ordered pair of distinct labels the raw compatible-\(i\) dictionary uses at most \(N^{1-\nu-x-k_4}\) names before the exchange reduction. The band request bound and the full \(2k_4\) ordered population therefore save at least \[
                        X+\lambda+\mathcal H_1(.235,.50)-k_4 .
\] For the true signed work retain the weight of every original row demand at its numerical \(i\). Use the weighted address XOR and conditional dot products of Section~\ref{recursive}. A pair with exchange \(e_4\) admits at most \(N^{e_4}\) donor rows per receiving row, and the forced address and tag have probability at most \(N^{-e_4-k_4}\) up to placement factors under the common translation. The band request count times the grouped mass times the net tag factor is at most \[
                       N^{2+J-u'-\lambda+1-\nu+r+\lambda+k_4}
                           =N^{H'+k_4}.
\] Use the same low-bit full-product trials for the terminal phases. At each step a surviving foreign contribution prescribes one parity. The small-bias family gives survival probability at most $(1+O(\log^{-2}n))/2$, using the actual count to select a trial. The total true foreign rate is at most \(H'+k_4-w\). The band request count times the degree cap has rate \(H'-w\). Repeated readings and replay of the actual memberships use this cap.

Combining the product, raw and signed charges yields saving at least \[
 \min\{g'+k_4,\ X+\lambda+\mathcal H_1(.235,.50)-k_4,\ w-k_4\}
                 \ \ge\ (w+g')/2-\epsilon_4 .                           \tag*{(D.18)}
\] Here \(X\ge .177\) and \(w\le .319\). This meets the transposed loss in every selected chart. The terminal order, permutations and weights are real choices of this algorithm. 
\subsection{Cost of restoring the rows}
\step{Setup and costs at all orders.}
Three further checks cover the new local shape.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
The terminal test uses the full setup list of Section~\ref{recursive} on the restored axes.
\item
The two forward tests use the setup lists for the second and third products, adding $.006$ when one unfolded axis is longer.
\item
  The last test uses each actual segment endpoint to check the two marker-read margins and the true \(X\)-range. These inequalities interpolate affinely. In particular the smaller terminal frequencies and the extra digit scans cannot be omitted when passing to \(x'\).
\end{enumerate}

For the second check, the reason a single additive .006 suffices is that restoring the true numerical addresses before each setup expands at most one axis by \(d\). For instance \(D_{30},D_{40},D_{50}\) are ordinary products involving the actual \(i\)-axis only once. One may tile that axis back into \(N^d\) slabs of its \(x'\)-width, summing counts or keeping distinct numerical outputs as prescribed. The row rate for the last two tables before expansion is at most \(1-x'-g\), the column capacities use \(x'+J-K-D>0,\ D<x'\) in the nested and level charts. The resulting tiled bound \(2+J+w+(1-x'-g)/4+d\) covers both full tables. The rotation work on actual \(i\)'s is covered by \(2-\nu-x'+D+2w+d\). Placement, full-incidence and matching scans enumerate the true lists already bounded in the phase bound for numerical indices. In particular the shared tag slice scans see each term at just one value of the outgoing bits within a directed tag pair. The extra order, label and fixed-section preparation terms do not require a product of two numerical copies. Degree coefficients are summed over the slabs before banding. The arithmetical checks use \(\nu=.0065\) for these upper lists. For smaller \(\nu\) the extra width is covered by the equal increase of \(H\), as in Sections~\ref{recursive}--\ref{close}. Likewise smaller actual \(u\) restores the corresponding invariant positions or numerical tiles, with the same increase of \(H_*\).

The same-direction populations now have precisely the tabulated local saving guarantees at \(x'\). To spell this out, let \(\chi_3\) be the unscaled half-power exchange score in a third product and \(\ell_4\) its archived transposed loss. It exceeds \(\epsilon_4\). Summing the whole transposed cost using the actual third exchange, its \(2k_3\) ordered population and (D.18) gives the following three savings below \(H_*\), \[
 X'+k_3-\Delta(L_3,W_3,C),\qquad w-k_3,\qquad
                 (w+g+\zeta)/2-\ell_4+\alpha_3\chi_3-k_3 .
\] All three are at least the certified same-direction saving on the relevant chart strip. The additional reads and setup have already been covered at this rate. For DP use (D.18) at \(g'=g\) directly. The second populations have the original multiplicities. These are \(u+z,2u+z\) for SK and DP in bary\_high, \(k+h,2k-h\) for the two nested cases, and \(2k\) for level. Their true first and half-power or piecewise tilted estimates use the unchanged sections at \(x'\). Copies of the same permutation on target subdivisions have identical exchange counts and their entire multiplicity has been included in \(x'\). The archived line tests, complete primary-to-secondary calls and affine interpolation in the local chart thus give total rate \(H-G_2(x')\) in the matched call.

Return terminal answers by first subtracting the true foreign occurrences on their actual placement slots and peeling the weighted \(i\) marks. Check each name at its own unrotated row and mask with its original subdivision. Repair the earlier third \(j\)-marks, or the second marks for DP. After correcting the third marks, peel the original third \(j\)'s and use every registered demand at its own mask and donor-key dictionary. Restore the actual receiving slot by the physical inverse for every saved receiving label separately. This expansion is charged to the true signed counts of the phase bound for numerical indices. All earlier mark subtractions are at the retained digit of the \textbf{true} numerical ordinal. Finish secondary corrections, peel the secondary \(j\)'s and use each original subscriber. Its membership and full-order checks use the actual contributing chart and its original \(k\). The pre-check work is covered by \(H-w\), the genuine final full-order visits are also paid globally in the primary phase bound.

In the original base, the matched charge per pass for both kinds of segment is \[
 \begin{aligned}
 a+y_*+b_0+c(3+J-\nu_*-x'/2-\beta(x'))
                     &=3+a-(t+d_0)/2-c\beta((t+d_0)/c).                
 \end{aligned}\tag*{(D.19)}
\] Use \(x'=x\) on the ordinary segments. Add (D.7) at the original \(t\) to (D.19). Every term is affine on the chosen segment when using \(a_1\) for \(a\). The cut headers, extra primary phase tables, all true source positions and rotations are covered individually as in the preceding construction. For the initial rotation tables, multiplying the call count, \(N^{x'}\) subdivisions and both true short axes gives base-\(n\) rate \(2+a-t\), since the rows lose \(d\) and numerical names retain their width. Every true primary subscriber is in a single target cut of its direction. The per-pass and global charges thus require no extra multiplicity.

\subsection{The two terminal shapes}
Here $x=t/c$, $d=d_0/c$, $x^{\prime}=x+d$. In this calculation the local rates are base-\(N\) exponents. The true source cut and target tag in the numerical grouping above have already been paid in the caller. Each marked segment obeys \(0<d<.006,\ d_0\le a_0\). In a true rectangle the numerical name \(i\) has rate \(1-\nu-x\). Every one of its target subdivisions uses the same numerical array \(T_{ij}\), mask and inverse index table. When \(d_0>0\), use the low \(d\) bits in rates of \(i\) as independent right markers in the same-direction products exactly as in the numerical grouping above. Each requested digit is decoded before the debit, with a separate correction object for every genuine receiving address.

For bary\_mid we allow \(.162\le x<x'\le .190\). Use the numerical grouping above, in its bary case at \(w=.314\). The local caps on the second visible rate and the visible rate after the next tag are .080 and .176, respectively. Sharing and the additional source cut are zero. In the restored terminal of the numerical grouping above, keep its \(k_4,\epsilon_4\) and use the single permutation section \(m_4=.26,\ f_4=.50\). The certified first moment is above .15749 and \(x\ge .162\), so \(x+\mathcal H_1(.26,.50)>w\). The zero-excess, capacity and complete setup checks for this box are in terminal(True) in the verifier. The function fold\_overhead includes the secondary and third same-direction lists with the full extra .006 and actual smaller orders, also for this chart. The local moment interpolation and two return branches consequently apply without changing the chart saving at \(x'\).

For \code{low0} we allow $.015\le x<x^{\prime}\le .072$. Its six-class physical construction uses $w=.295$. The same-direction product realizes the full saving at $x^{\prime}$ while its inverse uses the actual width $x$. The terminal calculation below accounts for the difference.

\step{Six-class same-direction product of low0.}
Use \(y,t,k,z,\rho,x_f,v_y,v_t,b\) for the local secondary parameters at \(x'\). In particular \(t\) now denotes the local target tag rate, not the primary exchange. At incoming degree \(\eta\) use the rotations, genuine placements, target subdivisions and distinct registrations of the numerical grouping above, with \(0\le\eta\le w\). The number of repetitions is \(N^{x'}\). Each subdivision has at most \(N^{1-x'-\eta}\) groups. At a group \(G\) the real distinct demands \(D(G,i)\) have total rate \(1-\nu\) over the full names \(i\). Repeated original records retain all their pointers. Write \(T=1-x'-t,\ f=k-y-t-z\). At each chart corner the fixed and omitted target and source lengths \(M_f,P_f,M_o,P_o\) are the sums of the true 13-bit quota lengths in the tabulated witness. At the two degree endpoints use \(\alpha=1-\eta/T\), taking each section at its own endpoint and concatenating before interpolation. The physical axes are \[
 \begin{aligned}
 B&=1+J-w+\eta-f-y+\alpha(M_f-P_o),\\
 L&=T-\eta+\alpha(P_o-M_f)-z,\qquad
 W=w-\eta+\alpha P_o+f+y,\qquad C=1-\nu-x' .
 \end{aligned}
\] Consequently \(x'+B+w+L+C=H-x'-k\). The complete products, legs and six classes have exactly the physical lengths of the \code{low0} calculations at \(x'\), including its sparse restriction. The unfolded right scatter is covered by \(W+d\le L+w\). Every genuine subscriber reads all \(N^d\) digits, giving rate at most \(H-w+d\). The initial order and true demand guards of the numerical grouping above still hold.

As in the numerical grouping above, compute the complete \(D_{30}\) on actual \(i\). At a given group and \(j\) its total has rate \(1-\nu\), with single-coefficient rate at most \(1-\nu-x\). The frequency exponent in a band of scale \(1-\nu-w+\lambda\) is at most \(-\lambda\), with \(0\le\lambda\le w-x\). For a genuine ordered secondary tuple of exchange \(\sigma\), put \[
                  g=\eta+\sigma,\qquad F=H-y-t .
\] Use the six-class full points, so a nonidentity tuple always has distinct phase endpoints after the first-usable freeness tests. The number of physical edges per tuple is bounded in rates by \(2+J-y-t-w\), obtained by multiplying the \(N^{x'}\) repetitions, target rate \(1-x'-t-\eta\) and pool rate \(1+J-w+\eta-y\). Each edge carries at most \(N^w\) terms. The prescribed enlarged frequency range only loses \(d\) in the padded matching margin. The verifier checks both conservative gaps \[
                  2+J-y-t-2w-d>0,\qquad 1-t-2w-d>0 .
\] Thus the actual band request rate per tuple is at most \(2+J-y-t-\lambda\), and the actual signed returns per tuple cost at most \(F-w\). The aggregate signed charge has saving \(w-k\) as in the tabulated replay. The direct compatible-\(j\) dictionary still has saving \(g\) from \(F\), by the true per-group demand cap and width \(1+J-y-\sigma\).

All same-direction setup charges are checked again in low\_overhead, using the complete \code{low0} setup charges plus .006. This includes the table of all phases and the full coefficient product \(D_{30}\) with the true \(i\)-axis. Tiling that axis costs at most this single extra factor, since no such operation has two copies of it. Combine all true degrees across slabs before banding. Each label, exposed table, ordinal and complete coefficient remains present. Use the same coordinate permutations, runs, placements and true order of fields across target subdivisions. The original rows of each group and all earlier phases and rotations remain separate.

\step{Restored terminal with a folded right column.}
Take the true terminal at the specified secondary tuple. Concatenate the \(N^d\) subdivisions of each original rectangle along its row axis as in the numerical grouping above. This keeps \(x+\sigma\) repetitions and actual axis rates \[
                   1-x-t-g,\quad 1-\nu-x,\quad 1+J-y-\sigma .
\] Use the direct branch when \(g>w\), with its actual signed returns. Otherwise group up to \(N^\lambda\) restored rows and use their real rotations and demand lists. The placement on \(i\) has address \(A=1-\nu-w+\lambda\) and slot \(w-x-\lambda\). The full row mass is bounded by \(1-\nu+\lambda\). The transposed question is \(d_*-T_{ij}=c_0\), with \(d_*\) at its own actual row. The degree cap rate is \(A\), and the request rate plus \(A\) is \(F-w\).

Define \(\lambda'=\min(\lambda,w-x')\) and \(\delta=\lambda-\lambda'\), so \(0\le\delta\le d\). Consider the tabulated terminal at \(x',g,\lambda'\) with label rate \(K\), fixed section \(m,f_3\), omitted section \(\widehat m,p_3\), and first-power score \(\chi\). These are the \textbf{scaled, concatenated} lengths and score. More precisely, use the chart end weights for \(x'\), the fraction \(g/w\) to mix \(0,w\), the actual ratio \(\eta:\sigma\) to apportion \(g\), and the fraction \(\lambda'/(w-x')\) of each resulting vertex's own band range. The per-vertex sections are scaled by \(1-\lambda_{\rm vertex}/T_{\rm vertex}\) with \(T_{\rm vertex}=1-x'_{\rm vertex}-t_{\rm vertex}-g_{\rm vertex}\). The score is obtained by the same weighted combination. Use the full actual new labels as permutation indices on each section. This is the physical interpolation in the pinned proof. Write \[
 \begin{aligned}
  B'&=1-\nu-w+\lambda'-K+m-p_3,\qquad
  L'=1-x'-t-g-\lambda'-m+p_3,\\
  W'&=w-x'-\lambda'+p_3+K,\qquad C'=1+J-y-\sigma,\qquad Q=b+g/2 .
 \end{aligned}
\] The archived inequalities give \[
 \min\{g+K-\Delta(L',W',C'),\quad
                  x'+\lambda'+\chi-K,\quad w-K\}>Q .                    \tag*{(D.20)}
\] In particular \(K<w-Q\). The verifier checks the additional margin \(C'-L'>.006\) at the unscaled endpoints and the smallest compatible column \(1+J-y-g\). The row only decreases under scaling. The same inequality therefore holds for every physical interpolation.

\step{The case \(K>d\).}
Use a new genuine terminal label of rate \(K-d\). Keep the two scaled sections and leave \(d-\delta\) additional restored target positions invariant. The actual address includes \(\delta+d\) extra invariant bits relative to the old bin. Fold the numerical \textbf{column \(j\)} in this product at rate \(d\), taking its reversible low ordinal in the \emph{current compatible list}. Reserve one measured digit per such ordinal on the right. The left still has ordinary integer marks on the true \(i\), including multiplicities across the grouped rows. The right uses every true masked \(-T_{ij}\) at its own low ordinal. This is a fresh linear product. The same measurements used earlier for \(i\) may be used again. No earlier marked coefficient is an operand.

The new repetition rate is \(x+\sigma\), and the new axes are \[
            B=B'+\delta+d,\quad L=L'+d-\delta,\quad
                         W=W'-\delta,\quad C=C'-d .
\] In fact \(W=w-x-\lambda+p_3+K-d\). The unknown and port widths fit. The new product satisfies \[
                      x+\sigma+B+w+L+C=F-g-K .
\] The excess cannot increase. First transfer \(d\) from \(C'\) to \(L'\). Their sum stays constant and their product grows by \(d(C'-L'-d)\ge0\). At constant sum and middle width the excess formula is nonincreasing in the outer product. The smallest-middle guards hold since \(C'-d>W'\). Then decrease the row and middle by \(\delta\) together, using the monotonicity in the numerical grouping above. This proves \(\Delta(L,W,C)\le\Delta(L',W',C')\). The unfolded scatter fits \(W+d\le L+w\). Use the true \(j\) digit at each subscribed column and decode all digits first. Equation (D.20) covers the read and replay rate \(F-w+d\).

For the ordered terminal labels the usual raw dictionary saving is \[
                       x+\lambda+\chi-(K-d)
                         =x'+\lambda'+\chi-K+\delta .
\] Indeed the compatible \(i\)-width before the exchange reduction at a fixed tag is \(1-\nu-x-(K-d)\), and the full band population and ordered pair count are used. Invariant target positions do not affect the true exchanges. Keep the actual label tables, even if the label is very short. Rounding down to a singleton causes no foreign pairs and the stated widths only change by a constant factor. The weighted address translation uses the preceding row mass and the actual label rate, giving total potential \(F+K-d\) before the order reduction. The phase trials use full products with this same numerical column folding. For each request, read and decode its actual \(j\) even if the same physical coefficient was used by other requests. This preserves the exact conditional counts and gives true signed saving \(w-K+d\). All three savings dominate \(Q\).

\step{The case \(0\le K\le d\).}
Use a single terminal label with no permutations. Fold \(K\) bits in rates of the true compatible \(j\)-ordinal on the right. Use the actual placement and rotations just as above. The dimensions are now \[
       B=A,\qquad L=1-x-t-g-\lambda,\qquad
            W=w-x-\lambda,\qquad C=1+J-y-\sigma-K .
\] There are no foreign terminal terms. The verifier checks at \(\lambda=0\), \(C=1+J-y-g-.006\) and the box endpoints in \(x,g\) and each \(y,t\) record that \(L,C>W,\ LC>W(L+C)\). The same holds throughout by concavity of the parallel sum \(LC/(L+C)\), and then at increasing \(\lambda\) by the simultaneous row and middle decrease. At \(W=0\) a bounded number of outer products suffice. The complete product cost is \(F-g-K\), including scatter. The read rate is \(F-w+K\), covered by (D.20). Thus this branch also attains \(Q\), even if \(K\) approaches zero at a terminal endpoint.

\step{Remaining costs, interpolation and inverse.}
The verifier covers every transposed setup term in the complete lists plus .006 at both \(g\)-endpoints. In both branches the realized tag is no larger than \(K\) and the data before folding are the actual arrays at \(x\). The \(N^d\) true-row restoration occurs in place of that many repetitions. Scans involving the additional numerical \(i\)-width are paid for once by the .006 allowance. The complete product and read bounds were proved separately. In particular the weighted XOR, low-bit conditional products, band count arithmetic, labels, cyclic shifts, complete placements and original inverse flags are included in this calculation. The terminal comparison uses the actual interpolated \(K\). It does not require that all contributing chart endpoints fall in the same branch. The old interpolation and (D.20) hold before the new case split. Smaller \(\nu\) is handled by the original extra numerical tiling and extra invariant unknown bits, increasing the baseline by the same amount.

Peel only corrected weighted \(i\)'s at the retained true \(j\) digit and check the original unrotated membership, including the true target subdivision. Each recovered origin restores its own earlier \(j\)-mark at the true secondary slot and true \(i\) digit. Distinct subscriptions sharing a common numerical coefficient have separate debits. Expand all original subscribers only after completing the secondary corrections. Every physical return is paid by the actual signed counts above or the global primary full-order charge.

For each tabulated power \(p_1\in[1/2,1]\), combine the savings \(Q=b+g/2\) and \(g\) to obtain \[
             \max\{Q,g\}\ge (2-2p_1)b+p_1g .
\] For \(g>w\) the direct saving alone suffices since \(2b<w\). Apply this estimate with each genuine secondary population, exchange score and penalty of the \code{low0} six-class bounds at \(x'\). The first folded product and the restored terminal therefore give the full rate \(H-x'/2-\beta(x')\) for low0. In particular both new matched families use exactly (D.19) of the numerical grouping above for the caller, with the genuine primary \(t_{\rm primary}\) in the direction charge and \(t_{\rm primary}+d_0\) in the local offer.

\section{Implementing the weighted fit}\label{fitimpl}
\step{Five rounds of graph reduction.}
For every fixed prefix, use the following five rates in order,
\[
                          .16,\quad .24,\quad .36,\quad .54,\quad .64 .
\]
At rate $a$ grow a breadth-first ball in the remaining graph until its outgoing edge count is at most its volume divided by $\ceil{n^a}$. Volume is the sum of current degrees. Before stopping, adding the next layer increases volume by a factor greater than $1+1/\ceil{n^a}$. Thus the radius is $\Oh(n^a)$. Remove the ball and repeat, taking isolated vertices separately. Maintain boundary counts during adjacency scans. The total volume charged in this partition is at most twice the edge count before the round.

Keep a breadth-first tree in each ball and all cut edges. Each discarded internal edge gives one recorded simple cycle with its tree path. The remaining cycle dimension is at most the number of cut edges, since the internal trees form a forest. After five rounds use a final spanning forest and its fundamental cycles. Replacing eliminated edges of a circulation by their retained paths leaves a circulation on the next graph. This proves spanning, and the eliminated edge coordinates give independence. Starting from a simple cycle, each round multiplies the sum of absolute coefficients by at most $2n+2$, proving the stated $n^{90}$ bound with ample slack.

\step{Cached matrices.}
Write $r_0=\nu$ and $r_i=\max(2,r_{i-1})-a_i$ at round $i$. At most $\Oh(n^{r_{i-1}})$ cycles are discarded at that round, since the preceding graph has at most its cycle dimension plus $O(n^2)$ edges over all local graphs. Form the unscaled Gram of the rows of $P_\tau J_0$ by adding their sparse outer products. This costs rate $r_{i-1}+2a_i$ for that round, with direct equations charged at $\nu$. Transform the Gram on both sides by $T$ using tree summations on its rows and columns, at rate $2\mu_0$. For the last $n^{r_5}$ cycles up to logarithms, $r_5=1.36$. Build their dense reduced rows by tree summation and use \eqref{mm} for their Gram. All these entries are short integers. Cache one unscaled reduced Gram matrix per prefix.

For applying $P_\tau$ to a vector, compute path potentials in each forest and subtract endpoint potentials at each discarded edge. For its transpose, send the two endpoint charges up the trees, adding the coefficient on the discarded edge itself. The same traversals apply $T,R_0$ and their transposes. Thus each application per prefix costs $\Oh(n^\nu)$ arithmetic operations, even when some paths are long. Reweight cached Grams by dyadic shifts, and use these traversals for right sides, residuals and transpose products.

\step{Precision of the solve.}
Put $A_0=U^{\mathsf T}U$ and $b_0=U^{\mathsf T}u$. They are dyadic, with norms at most $n^{20}$. The least eigenvalue of $A_0$ is at least $n^{-6500M}$ by the final free units. Pad with an identity to dimension $2^H$. Use a grid of mesh
$\eta=2^{-1000000(H+2)M\ceil{\log n}}$.
The input is exactly on the grid. Split a matrix into blocks $D,E,E^{\mathsf T},F$. Recursively invert $D$ to get $P$, then symmetrically round $F-E^{\mathsf T}PE$ and recursively invert it to get $Q$. Return the symmetric grid rounding of
\[
 \begin{pmatrix}
 P+PEQE^{\mathsf T}P&-PEQ\\
 -QE^{\mathsf T}P&Q
 \end{pmatrix}.
\]
Use exact products between roundings, copying one triangle. For a scalar, round the reciprocal by integer division.

For completeness let $B=n^{7000M}$. At depth $j$ allow eigenvalues in
$[2^{-j}n^{-6500M},2^j n^{20}]$. Principal blocks and exact Schur complements stay within the parent's interval, the latter by minimizing the quadratic form over the first variables. On this domain both matrix and inverse norms are at most $B$. By induction a call of remaining height $h$ has inverse error at most $e_h=B^{20(h+1)}\eta<n^{-40000M}$. This holds at a scalar. At a larger node the rounded complement differs by at most $B^2e_{h-1}+2^H\eta$, which keeps the second call in its allowed interval. By the inverse difference identity, $Q$ differs from the exact complementary inverse by at most $e_{h-1}+B^2(B^2e_{h-1}+2^H\eta)$. Telescoping the products of at most five factors of norm at most $2B$ in the displayed formula gives the claimed induction bound, including grid rounding. Multiplying by $b_0$ and rounding once gives the promised accuracy for $\widetilde z$.

\step{Total work.}
The dyadic calculations use $\Oh(M)$ bits per entry. The two recursive inversions on half-sized blocks and a constant number of full products cost rate $(9/4)\mu+x$ per trial by Lemma~\ref{impl}. Scalar divisions can use quadratic time in the word length. The following bounds include the prefix count and all trials where applicable.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Operation & Rate bound & Ceiling\\ \midrule
Short Grams & $\max_i(r_{i-1}+2a_i)+x$ & 2.840000\\
Long Grams & $\M(\mu,1.36,\mu)+x$ & 2.853107\\
Paths and tree transforms & $\max(2\mu_0,1.36+\mu_0)+x$ & 2.778012\\
Reweighted sums & $2\mu+3x$ & 2.600000\\
Inversions & $(9/4)\mu+2x$ & 2.787500\\
Traversals and cut rows & $\nu+4x$ & 2.818012\\
\bottomrule
\end{tabular}
\end{center}
For the last row, prefixes or cuts and trials each contribute one factor $M$ up to logarithms. Even schoolbook operations on their row data fit the other two factors. The inverse recursion uses fast multiplication, on the indicated dyadic grid. These bounds prove the lemma.

\section{Reproducing the rate bounds}\label{arith}
Run \texttt{python3 anc/verify.py} from the directory containing \texttt{main.tex}, using Python 3.10 or later with assertions enabled. The program runs offline with the standard library. It prints the largest costs for Theorems~\ref{listing} and~\ref{main} and ends with \texttt{PASS}.

The four tables in \texttt{anc/parameters.json} specify the construction. The \texttt{root} table lists the masks, masses and projections. The \texttt{single} table selects a local construction for each exchange interval from \texttt{families}. The \texttt{profiles} table supplies the simultaneous charts. All parameter decimals denote exact rationals. The verifier reconstructs the costs from the dimensions and masks. It also tests the packing, prefix, bucket, cancellation and rotation identities on finite examples.

\step{Directed arithmetic.}
For $t=b/d>0$ the verifier certifies the least upper grid point $u/Q$ for $2^{-t}$ by checking
$2^b(u-1)^d<Q^d\le 2^bu^d$.
Integer squares give the corresponding test for square roots. To enclose logarithms, reduce to $1\le v\le2$ and put $z=(v-1)/(v+1)$. Integrating the finite geometric series gives
\[
 0\le\ln v-2\sum_{j=0}^{h-1}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{2h+1}}{(2h+1)(1-z^2)}.
\]
The verifier rounds costs up and savings down. It certifies each closed triangle by coefficient signs and checks both children at every subdivision.

\step{Single chart.}
The primary cover has 399 leaves. The fifteen families have 102 knots in total. Splitting the chosen intervals at their internal knots gives 56 affine pieces. Testing both endpoints for all six populations gives $56\cdot2\cdot6=672$ comparisons. The largest cost, including bins and cyclic coefficients, is $570857/200000=2.854285<\sigma$. The program reports separate bounds for signed visits, corrections, direct enumeration and setup.

\step{Real inputs.}
The 42 profiles cover $[.00045,.095]$. Each uses the lower endpoint for available measurements and the upper endpoint for the number of charts. Check each type I segment at both ends and each of the two triangles of every other strip at its vertices. The largest of the $17\,916$ charges is below $2.854827<\tau$. The first deterministic attempt costs at most $\sigma+.00050=2.85479$. The Las Vegas costs outside single-chart listing are at most $155209/54400<2.853107$. These strict margins absorb the logarithmic factors and fixed-block allowances.

\clearpage
\section{The real computation model}\label{model}

\step{Registers and cost.}
The machine has indexed memory, a discrete processor with $\Theta(\log(2n))$-bit words and exact real registers. Copying a real, adding two reals and comparing two reals each cost one operation. A comparison returns a Boolean value to the discrete processor. A real register cannot be used as an address, converted to an integer or inspected for bits. Indexed access, control, array initialization, randomness and all operations on auxiliary integers are charged. Charging bit costs for individual word operations and addresses introduces at most logarithmic factors. The fixed exponents absorb them.

\step{Signs and output.}
Store a signed quantity as a pair $(u,v)$ representing $u-v$. A zero register may be used, or supplied by a cancelling pair. Add componentwise, negate by swapping and compare $u-v$ with $s-t$ by comparing $u+t$ with $s+v$. Absolute values use one comparison and a possible swap. For a returned index compute the actual sum $A_{ik}+B_{kj}$ directly. Multiplication by an integer of magnitude $n^{O(1)}$ takes $O(\log n)$ additions by doubling and selection.

\step{Size invariant.}
Expand one physical register formally as a sum of input registers, counting repetitions. Its mass is the number of occurrences. For a signed pair count both registers, before any cancellations. There is one polynomial in $n$ bounding the mass of every physical real register at every execution prefix. The polynomial is independent of the magnitudes and spacings of the input values. To check this invariant, the following are all the uses of real arithmetic beyond comparison of individual scores.
\begin{itemize}
\item Joined lists use differences of input entries. Tagged lists are rebuilt from original entries and one original gap at each layer. Scale doubling chains have length $O(\log n)$. Interval sums, prefixes and tree comparisons combine polynomially many terms of polynomial mass.
\item To determine $\floor{C u/v}$ for $v>0$ with polynomially bounded positive integer $C$ and a known polynomial range, binary search on $m$ by comparing $mv$ with $Cu$. Every trial starts from the same pair of operands. All ratio searches in the kernel and in \eqref{clip} have such bounds. The possibly long products of successive approximate ratios are discrete dyadic computations.
\item Failed fits form $W_a$ on the discrete machine. Only the collected coefficients, of total absolute value at most $n^5$, act on the original coordinates. New measurements enter the sorted survey only. A later trial still uses original coordinates in its matrix. Thus repeated failures do not compound the mass.
\item Matrices involving separated forms are linear in a single real operand. The cleared maps of Lemma~\ref{impl} have constant absolute row sum per recursion level, hence polynomial growth. Each decoding step of Lemma~\ref{pack} subtracts one fresh bounded multiple of a form. The running remainder is never itself multiplied to form the next remainder. Comparisons with doubled remainders use temporary copies.
\item For repeated squaring, keep only the selected sums of the previous distances. A selected sum expands to at most $2n$ edges including possible replacements. Temporary comparison registers never become input distances.
\end{itemize}
The ordinary product theorem enters through rational identities. All real arithmetic reduces to copying, addition and comparison; the discrete processor pays for integer operations and bounded-ratio searches.

\step{Randomness.}
Only the Las Vegas algorithm of Section~\ref{rr} uses random bits. Uniform sampling from a discrete interval uses rejection from the next power of two, with expected fewer than two trials. An exceptional sample can increase work. Every answer is certified by the exact tests or by a direct scan. Samples and isolation assignments use fresh independent bits conditional on the frozen data.

\clearpage
\section*{Acknowledgment}

The author used OpenAI's GPT-6.3 Astra to develop and review the proofs.

\end{document}